\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[tt=false, type1=true]{libertine}
\usepackage[varqu]{zi4}
\usepackage[libertine]{newtxmath}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,parskip}

\usepackage{xcolor}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt}

\usepackage[ruled,vlined]{algorithm2e}
\SetKwInput{KwIn}{Input}
\SetKwInput{KwOut}{Output}
\SetKw{Return}{return}
\SetAlgoNoLine
\DontPrintSemicolon
\LinesNumbered

\definecolor{ForestGreen}{rgb}{0.1333,0.5451,0.1333}
\definecolor{DarkRed}{rgb}{0.65,0,0}
\usepackage[bookmarks]{hyperref}
\hypersetup{
    colorlinks=true,
    linkcolor=DarkRed,
    filecolor=magenta,
    urlcolor=cyan,
    citecolor=ForestGreen,
    linktocpage=true,
    bookmarksopen=true,
    bookmarksnumbered=true,
    pdftitle={A Simpler Randomized Near-Linear Time Algorithm for Minimum-Cost Flow},
    pdfauthor={MohammadTaghi Hajiaghayi, Mahdi JafariRaviz}
}
\usepackage[nameinlink]{cleveref}
\usepackage{csquotes}
\usepackage[style=alphabetic,natbib=true,maxalphanames=3,minalphanames=3,maxbibnames=99,maxcitenames=3]{biblatex}
\usepackage{needspace,xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\allowdisplaybreaks[1]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\AddToHook{cmd/appendix/before}{\crefalias{section}{appendix}\crefalias{subsection}{appendix}}
\crefname{algocf}{Algorithm}{Algorithms}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{appendix}{Appendix}{Appendices}
\crefname{table}{Table}{Tables}
\crefname{figure}{Figure}{Figures}

\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\clip}{clip}
\DeclareMathOperator{\E}{\mathbb{E}}
\DeclareMathOperator{\dist}{dist}
\newcommand{\eps}{\varepsilon}
\newcommand{\tO}{\widetilde{O}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\up}[1]{\lceil #1\rceil_2}
\newcommand{\pos}[1]{[#1]_+}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}
\newcommand{\Bs}{\mathcal{B}}
\newcommand{\Vhi}{V_{\mathrm{hi}}}
\newcommand{\Vlo}{V_{\mathrm{lo}}}
\newcommand{\zhi}{z_{\mathrm{hi}}}
\newcommand{\dnew}{d^{\mathrm{new}}}

\title{A Simpler Randomized Near-Linear Time\\ Algorithm for Minimum-Cost Flow}
\author{
MohammadTaghi Hajiaghayi\thanks{University of Maryland. Email: \texttt{hajiaghayi@gmail.com}.}
\qquad
Mahdi JafariRaviz\thanks{University of Maryland. Email: \texttt{mahdijafariraviz@gmail.com}.}
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study exact minimum-cost flow in directed graphs with integral capacities, costs, and demands. Wice~\cite{Wice2026} recently gave a randomized algorithm that solves this problem in near-linear expected time, improving on the almost-linear time $m^{1+o(1)}$ of earlier work. We give a simpler randomized algorithm and a simpler analysis for the guarantee of Wice's algorithm. On $n$ vertices and $m$ arcs with capacities, costs, and demands of magnitude at most $U$, $C$, and $D$, our algorithm finds an integral minimum-cost flow with certifying integral prices, or a certificate that no feasible flow exists, in $O((n+m)\log^{10}(n+U+C+D))$ expected time. By a standard reduction, it consequently finds an integral maximum flow and a minimum cut in $O(m\log^{10}(nU))$ expected time. Wice's bounds have the same form with an unspecified constant in place of the exponent $10$. Every reported answer is verified, so the algorithm never errs.

Our main idea is to compare all trial prices to one fixed optimum. We add a small quadratic term to the cost, which gives a single optimal flow that does not change during the algorithm. We store only vertex prices and double a price scale $O(\log(n+m+U+C+D))$ times. A convex error measures how far the prices are from the fixed optimum. Doubling the scale raises this error by a factor of at most four, and one price change per scale brings it back down. At the last scale the prices alone determine an integral optimal flow by rounding. This replaces the logarithmic barrier, the repeated refinement steps at each scale, and the stochastic gradient method with variance control in Wice's algorithm. Our price change is deterministic once a family of cuts is given. Randomness is used only to build these cuts, and they need to work only in expectation for one fixed price vector, not for all demands at once.
\end{abstract}

\newpage
\tableofcontents
\newpage

\section{Introduction}\label{sec:intro}

In the minimum-cost flow problem we are given a directed graph in which every arc has a capacity and a cost per unit of flow, and every vertex has a prescribed net inflow. We want the cheapest flow that meets these demands. This is a basic problem in algorithms and optimization. It models transportation and assignment, and many other problems reduce to it. See the book of Ahuja, Magnanti, and Orlin~\cite{AMO1993} for a broad account.

Flow problems have been studied since the 1950s, and for a long time the best running times stayed far from the input size. This changed when Chen, Kyng, Liu, Peng, Probst Gutenberg, and Sachdeva~\cite[Theorem~1.1]{CKLPPS2025} solved minimum-cost flow exactly in almost-linear time $m^{1+o(1)}$ for integral data of polynomial size. In December 2026, Wice removed the $m^{o(1)}$ factor. He gave randomized algorithms that solve maximum flow~\cite[Theorem~2.1]{Wice2026} and minimum-cost flow~\cite[Theorem~7.1]{Wice2026} exactly in near-linear expected time, that is, in $m$ times a fixed power of $\log n$ on graphs without isolated vertices and with integral data of size $n^{O(1)}$.

This paper gives a simpler randomized algorithm and a simpler analysis for minimum-cost flow, with the guarantee of Wice's theorem. We started from his algorithm and asked which parts are needed. Several of his ideas remain, and we name them below. Others can be replaced by a single comparison with one fixed optimum. The result is an algorithm that changes the vertex prices once for each of logarithmically many scales and then reads the optimal flow off the final prices.

\subsection{Our result}\label{sec:result}

We work on a sequential word RAM with unbiased random bits. The exact model is in \Cref{sec:model}. In running times $\log x$ means $\log_2\max(2,x)$. The input graph is a directed multigraph, given as a list of arcs, and we allow any number of parallel arcs. The \emph{net inflow} of a flow at a vertex is the flow entering the vertex minus the flow leaving it. An algorithm is \emph{Las Vegas} if every answer that it reports is correct and only its running time is random.

A minimum-cost flow comes with \emph{certifying prices}. These are vertex prices such that no arc with room for more flow, in either direction, has negative cost after the price difference of its ends is subtracted. If no feasible flow exists, the algorithm reports an \emph{infeasibility certificate}, which is either the fact that the prescribed net inflows do not sum to zero, or a vertex set that must lose more flow than its leaving arcs can carry. \Cref{def:instance,def:certificates} state both notions formally, and \Cref{lem:certificates} proves that they do certify the answer.

\begin{theorem}[Minimum-cost flow]\label{thm:main}
Let $U_0,C_0,D_0\ge0$. Given a directed multigraph with $n\ge1$ vertices and $m$ arcs, integral capacities $0\le u_i\le U_0$, integral costs $\abs{c_i}\le C_0$, and integral net inflows $\abs{b_v}\le D_0$, there is a Las Vegas algorithm that finds an integral minimum-cost feasible flow and integral certifying prices, or an infeasibility certificate, in expected $O((n+m)\log^{10}(n+U_0+C_0+D_0))$ time. Let $B_1=2+n+m+U_0+C_0+D_0$. The algorithm runs on a word RAM with words of $\Theta(\log B_1)$ bits, and it uses $O(\log^4B_1)$ random bits in expectation.
\end{theorem}

This is the guarantee of Wice's theorem for minimum-cost flow~\cite[Theorem~7.1]{Wice2026}. His bound is $O((n+m)\log^{O(1)}(n+U_0+C_0+D_0))$. The only difference in the statement is that we work out the exponent and the number of random bits. We made no attempt to lower the exponent $10$.

Maximum flow follows as the standard special case. Let $m\ge1$ arcs with integral capacities in $[0,U_0]$ and distinct vertices $s,t$ be given. We keep only $s$, $t$, and the vertices that are the end of some arc, identify $s$ with $t$, charge $+1$ on arcs that enter $s$ and $-1$ on arcs that leave $s$, and find a minimum-cost circulation. This gives an integral maximum flow, and a minimum cut can be read off the residual graph. The expected time is $O(m\log^{10}(nU_0))$, which is the guarantee of Wice's theorem for maximum flow~\cite[Theorem~2.1]{Wice2026} with the exponent worked out. \Cref{sec:others} gives the short argument.

\subsection{Wice's algorithm and what we change}\label{sec:comparison}

\paragraph{Wice's algorithm.}
Wice stores a flow through vertex potentials. Each arc is split into two edges, one for the flow and one for the unused capacity, and the flow on an edge is the inverse of a potential difference plus an offset. Potentials that meet the demands are then the optimum of a logarithmic objective. His algorithm follows a path of such optima, on which it doubles the weight on the cost and doubles the potentials with it~\cite[Section~7]{Wice2026}. We describe his algorithm for minimum-cost flow. He first gives a separate one for maximum flow, which halves a target imbalance instead~\cite[Section~2]{Wice2026}.

The optimum moves whenever the target changes, and a subroutine called \emph{potential refinement} brings the potentials back~\cite[Theorem~5.1]{Wice2026}. One call reduces a bound on the flow error by a constant factor. It builds a static congestion approximator, which is a small family of cuts that nearly decides which demands can be routed, and uses these cuts as coordinates for a convex problem over potentials. The convex problem is solved by a new form of linear coupling~\cite{AllenZhuOrecchia2017}. Partial derivatives are estimated by sampling edges, and a second objective keeps the variance of the estimates small. If $N=2^h$ bounds the input data, one run uses $O(h^2)$ calls~\cite[Section~7.6]{Wice2026}.

\paragraph{What we keep.}
The following ideas are Wice's, and we use them with small changes: storing only vertex potentials, splitting every arc into a flow edge and a slack edge, adding expensive arcs to a new root so that half capacity is feasible, using cuts as coordinates for the price change, rounding all prices by one common shift, and grouping parallel arcs so that $\log m$ does not enter the bound.

\paragraph{What we replace.}
\begin{itemize}
\item \emph{One fixed optimum.} We add a small quadratic term to the cost instead of a logarithmic barrier. The optimum of the new objective is the same at every scale. The analysis compares all prices to this one optimum, so there is no moving target.
\item \emph{One price change per scale.} We double a price scale $O(h)$ times and change the prices once after each doubling. There is no inner loop that refines the prices at a fixed scale.
\item \emph{A deterministic price change.} Given the cuts, we find the price change by a deterministic calculation with two sums per position. There is no sampling, no acceleration, and no variance to control.
\item \emph{Weaker cuts.} A congestion approximator must work for all demands at once. Our cuts need to represent one fixed and unknown price vector at small expected cost. We build them by the bottom-up approach of Li, Rao, and Wang~\cite{LRW2025} and Fleischmann, Li, and Li~\cite{FLL2026}, which Wice also uses~\cite[Appendix~B]{Wice2026}. The weaker goal lets us drop the random projections, the pruning step, and the dynamic trees~\cite{SleatorTarjan1983} of his construction.
\end{itemize}

\Cref{tab:comparison} summarizes the comparison. We compare with version~1 of Wice's paper because our work started from it. Version~2 appeared on December 25, 2026~\cite{Wice2026v2}. It states the same bounds and simplifies the analysis of potential refinement. It still follows a logarithmic path with $O(h^2)$ refinement calls per run~\cite[Lemma~2.3]{Wice2026v2} and still solves each call by linear coupling with sampled derivatives~\cite[Section~4]{Wice2026v2}. The differences listed above therefore remain.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{0.21\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
 & Wice~\cite{Wice2026} & This paper\\
\midrule
Objective & Logarithmic, optimum moves with the scale & Quadratic, optimum is fixed\\
Price updates in one run & $O(h^2)$ refinement calls & $18h+1$ price changes\\
One price update & Stochastic linear coupling with a second objective for the variance & Deterministic calculation\\
Family of cuts & Good for all demands at once & Good in expectation for one fixed price vector\\
Exponent of the logarithm & Unspecified constant & $10$\\
\bottomrule
\end{tabularx}
\caption{Comparison with the minimum-cost flow algorithm in version~1 of Wice's paper. Here $2^h$ is a power of two that is polynomial in the input size and the input numbers.}
\label{tab:comparison}
\end{table}

\paragraph{Stronger statements in the appendix.}
Wice's paper also proves statements that our main theorem does not need. For readers who want to use them, \Cref{sec:all} shows that a longer version of our cut construction gives a congestion approximator for all demands at once~\cite[Theorem~A.1 and Lemma~3.2]{Wice2026}. \Cref{sec:inter} shows that our deterministic calculation also solves Wice's potential refinement problem~\cite[Theorems~3.1, 4.1, and~5.1]{Wice2026}.

\subsection{Related work}\label{sec:related}

\paragraph{Combinatorial algorithms.}
Ford and Fulkerson~\cite{FordFulkerson1956} proved the max-flow min-cut theorem and introduced augmenting paths. Dinic~\cite{Dinic1970} and Edmonds and Karp~\cite{EdmondsKarp1972} gave the first polynomial bounds, and the latter also introduced scaling for minimum-cost flow. Goldberg and Tarjan introduced the push-relabel method for maximum flow~\cite{GoldbergTarjan1988} and cost scaling by successive approximation for minimum-cost flow~\cite{GoldbergTarjan1990}. Ahuja, Goldberg, Orlin, and Tarjan~\cite{AGOT1992} combined the scaling of capacities and costs. Tardos~\cite{Tardos1985} gave the first strongly polynomial algorithm for minimum-cost flow, and Orlin~\cite{Orlin1993} gave a faster one. For maximum flow, Goldberg and Rao~\cite{GoldbergRao1998} reached $\tO(m\min(\sqrt m,n^{2/3})\log U)$ time, where $U$ bounds the capacities and $\tO$ hides powers of $\log n$. The strongly polynomial bound $O(nm)$ follows from the work of King, Rao, and Tarjan~\cite{KRT1994} and Orlin~\cite{Orlin2013}. Recent combinatorial algorithms run in $n^{2+o(1)}$ time for bipartite matching~\cite{ChuzhoyKhanna2024} and for maximum flow~\cite{BBST2024}, and in $\tO(n^2\log U)$ time for maximum flow~\cite{BBLST2025}.

\paragraph{Interior point methods and almost-linear time.}
Daitch and Spielman~\cite{DaitchSpielman2008} showed that interior point methods with fast Laplacian solvers solve minimum-cost flow in about $m^{3/2}$ time. Christiano, Kelner, M{\k{a}}dry, Spielman, and Teng~\cite{CKMST2011} used electrical flows for approximate undirected maximum flow. A long line of work then improved the exact bounds. It gave faster algorithms for unit capacities~\cite{Madry2013,Madry2016,CMSV2017,AMV2020,KLS2020}, reduced the number of iterations to about $\sqrt n$~\cite{LeeSidford2014}, and gave faster algorithms for dense graphs~\cite{BLNPSSSW2020,BLLSSSW2021} and for sparse graphs~\cite{GLP2021,BGJLLPS2022}. Chen et al.~\cite{CKLPPS2025} reached $m^{1+o(1)}$ time by an interior point method whose steps are found by a dynamic data structure for approximate minimum-ratio cycles. This algorithm was made deterministic~\cite{BCKLPPSS2023}, extended to graphs with arc insertions~\cite{CKLMP2024}, and given a dual version based on minimum-ratio cuts that handles arc deletions~\cite{BCKLMPS2024}. Li and Wice~\cite{LiWice2026} removed the outer interior point method for maximum flow and kept the dynamic cut data structure. Wice~\cite{Wice2026} removed the dynamic data structure as well.

\paragraph{Congestion approximators and approximate flow.}
R{\"a}cke~\cite{Racke2002,Racke2008} introduced hierarchical decompositions that approximate the cuts of a graph by the cuts of a tree or of a few trees. Sherman~\cite{Sherman2013} and Kelner, Lee, Orecchia, and Sidford~\cite{KLOS2014} used such objects as preconditioners in gradient methods for approximate undirected maximum flow. Sherman also forms vertex potentials from the transpose of the approximator~\cite[Lemma~2.4]{Sherman2013}, which is close to how cuts act as coordinates here. Peng~\cite{Peng2016} combined this approach with the decompositions of R{\"a}cke, Shah, and T{\"a}ubig~\cite{RST2014} and obtained near-linear time for the approximate undirected problem. Later work improved and parallelized these tools~\cite{Sherman2017,SidfordTian2018,GRST2021,LNPS2023,AKLPWWZ2024}. Li, Rao, and Wang~\cite{LRW2025} built congestion approximators from the bottom up and without recursion, and Fleischmann, Li, and Li~\cite{FLL2026} simplified and sped up this approach. Our cuts follow the bottom-up approach. The step in which vertices pass names along flow paths is inspired by the cut-matching game of Khandekar, Rao, and Vazirani~\cite{KRV2009}, where vertices mix probability mass along matchings.

\paragraph{Numerical tools.}
Our price calculation evaluates an operator twice per step, once to propose values and once to measure the error at the proposed values. In this it resembles the prox method of Nemirovski~\cite{Nemirovski2004} for saddle point problems. We use a second numerical routine to build the cuts. Its potential function combines weights on tests with a weighted square, as in the area-convex regularizer of Sherman~\cite{Sherman2017} and in later work on box-simplex games~\cite{CST2021,JJST2022,JambulapatiTian2023}, and its weights follow the multiplicative weights method~\cite{AHK2012}. We prove what we need about both routines directly. That a small quadratic term can keep an optimal solution of a linear program optimal goes back at least to Mangasarian and Meyer~\cite{MangasarianMeyer1979}. \Cref{sec:all} uses the random partitions of C{\u{a}}linescu, Karloff, and Rabani~\cite{CKR2005} and of Fakcharoenphol, Rao, and Talwar~\cite{FRT2004}, which improved the tree embeddings of Bartal~\cite{Bartal1996}.

\subsection{Organization}\label{sec:organization}

\Cref{sec:overview} explains the algorithm in plain words. \Cref{sec:prelim} fixes notation and the model. \Cref{sec:outer} gives the doubling loop, recovers exact integral answers from the final prices, and proves \Cref{thm:main} from one lemma about a single price change (\Cref{lem:price}). \Cref{sec:phase} proves that lemma from two others: a construction of cuts (\Cref{lem:cut}) and a deterministic calculation (\Cref{lem:compare}). \Cref{sec:local} proves \Cref{lem:compare}. \Cref{sec:box} gives a second deterministic calculation that is used only to build the cuts, and \Cref{sec:static} builds them and proves \Cref{lem:cut}. \Cref{sec:all,sec:inter} contain the stronger statements described above.

\section{Technical Overview}\label{sec:overview}

This section tells the story of the algorithm without proofs.

\paragraph{Splitting arcs.}
Following Wice, we drop arcs of capacity zero and add a root vertex with two expensive arcs to every other vertex. Their capacities are chosen so that sending half the capacity along every arc meets all demands. Next we replace each arc $i$ from $v$ to $w$ by a private vertex $p_i$ and two edges, as in \Cref{fig:split}. The edge from $p_i$ to $w$ carries the flow $f_i$ and has a cost. The edge from $p_i$ to $v$ carries the unused capacity $u_i-f_i$ and is free. Now the only constraints are that all amounts are nonnegative and that every vertex has the right net inflow. The point where every arc is half full is strictly inside the feasible region.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>={Stealth[length=2.2mm]},vtx/.style={circle,draw,minimum size=7mm,inner sep=0pt,font=\small},pvt/.style={circle,draw,fill=black!10,minimum size=7mm,inner sep=0pt,font=\small},lab/.style={font=\small}]
\node[vtx] (v) at (0,0) {$v$};
\node[vtx] (w) at (4.2,0) {$w$};
\draw[->] (v) -- node[lab,above] {flow $f_i$} node[lab,below] {capacity $u_i$, cost $c_i$} (w);
\node at (5.4,0) {$\Longrightarrow$};
\node[vtx] (v2) at (6.6,0) {$v$};
\node[pvt] (p) at (9.4,0) {$p_i$};
\node[vtx] (w2) at (12.2,0) {$w$};
\draw[->] (p) -- node[lab,above] {$u_i-f_i$} node[lab,below] {free} (v2);
\draw[->] (p) -- node[lab,above] {$f_i$} node[lab,below] {cost $c_i$} (w2);
\end{tikzpicture}
\caption{Splitting an arc. The private vertex $p_i$ supplies $u_i$ units, so the two amounts always sum to the capacity.}
\label{fig:split}
\end{figure}

\paragraph{A fixed quadratic optimum.}
Let $\eta$ be the vector of costs on the split edges, multiplied by a large power $N^5$, where $N$ is polynomial in the input data. We look at the feasible vector $y$ that minimizes $\eta^\top y+\norm{y}_2^2/2$. Since the costs are multiplied by such a large number, the quadratic term is a tiny perturbation, and the cost of $y$ is very close to the least cost. The quadratic term makes the optimum unique and gives a simple optimality condition. There are prices $P_*$ on the vertices such that the reduced cost
\begin{equation*}
 g_e=\eta_e+y_e-(\text{difference of }P_*\text{ along }e)
\end{equation*}
is nonnegative on every edge and zero wherever $y_e>0$. We never compute $y$ or $P_*$. They only appear in the analysis, and they do not change during the algorithm.

\paragraph{Prices define a trial flow.}
The algorithm stores prices $P$ and a scale $\gamma$. On each edge let $s_e$ be $\gamma$ times the current reduced cost, which is $\eta_e$ minus the difference of $P$ along $e$. We read the negative part $X_e=\max(0,-s_e)$ as a trial amount of flow, in units where the optimum is $Y_e=\gamma y_e$. If the prices were exactly $P_*$, then $s=\gamma(g-y)$, so the trial amount would be exactly $Y$ and the positive part of $s$ would be exactly $Z=\gamma g$. In general we measure the distance from this ideal by
\begin{equation*}
 E_e(s)=(X_e-Y_e)^2+2Y_e\max(0,s_e)+Z_e\Bigl(X_e+\frac1{1+\max(0,s_e)}\Bigr).
\end{equation*}
The first term controls the flow error. The second term says that an edge used by the optimum should not have positive reduced cost. The third term says that an edge with positive optimal reduced cost should carry no trial flow and should have a large reduced cost. This error is a convex function of $s_e$. We do not know its value, since we do not know $Y$ and $Z$. We only prove that it stays small.

\paragraph{Doubling the scale.}
We start with a scale $\gamma$ so small that $P=0$ has error at most a constant per edge. When $\gamma$ doubles and the prices stay fixed, all of $s$, $X$, $Y$, and $Z$ double, and the total error $E$ grows by a factor of at most four. One price change then brings it down by a factor of four again. So $E$ stays below a constant times the number of edges for the whole run, while the scale grows from $N^{-10}$ to $N^8$. At the end $E$ is still at most $N^2$. The first term of the error then gives $\abs{X_e-Y_e}\le N$ on every edge. Dividing by $\gamma=N^8$, we see that the trial flow $X/\gamma$ agrees with $y$ up to $N^{-7}$.

\paragraph{Why the final prices determine the flow.}
We take the trial amounts, round them to a fine grid, and then round them to integers with Euler circuits, a standard technique. The small imbalance caused by the error is sent along temporary arcs whose total flow is less than one, and it disappears in the same rounding. No linear system or flow problem is solved. The rounding never moves an arc that is already empty or full. So if the integral flow leaves room on an arc, then the fixed optimum $y$ also left noticeable room, and then the second term of the error shows that the corresponding reduced cost is almost nonnegative. After rounding all prices by one common shift, every remaining reduced cost is an integer greater than $-1$, hence nonnegative. This certifies that the integral flow is optimal.

\paragraph{One price change.}
It remains to bring the error down by a factor of four at a fixed scale. The unknown target change is $\chi=\gamma(P_*-P)$, and the ideal change of the trial flow is $Y-X$. On each edge we choose a power of two $a_e$ close to $1/(1+\max(0,s_e))$, which is the sensitivity of the edge. The error bound shows that $\sum_e\abs{Y_e-X_e}/a_e$ and $\sum_ea_e\abs{\text{difference of }\chi\text{ along }e}$ are both at most linear in the number of edges.

We want to write $\chi$ in few coordinates. Suppose we have a family of vertex sets, called \emph{tests}, such that every edge crosses only polylogarithmically many of them, and suppose that $\chi$ is a combination of indicator vectors of tests whose total cost is within a polylogarithmic factor of the weighted variation above. Then the search for a price change becomes a problem over the coefficients of the tests. There is a pair of unknown vectors, one on edges and one on tests, that would be a solution. The algorithm knows only the net inflow that is missing in each test, which can be computed from the current prices and the demands.

The problem is solved approximately by a deterministic calculation. On every edge a \emph{row rule} takes one number and splits it into a proposed change of flow and a proposed change of price. The rule picks a trial flow $x$ and a trial slack $l$ that are both positive and whose product is close to one. This guarantees that the average of the proposals over the run has small error when measured by the convex function $E$. The calculation keeps one number per edge and per test and updates it only when it has moved enough. The proof uses a skew-symmetric matrix that couples the two sides, so the cross terms cancel exactly.

\paragraph{Where randomness is used.}
The tests come from a hierarchy of partitions of the vertex set, built from the bottom up. Each new level halves the total capacity between blocks. To find the next partition, we start again with the whole vertex set as one part and play several rounds. In each round we solve a rough flow problem inside the current parts, using the levels built so far as tests, and split each part along the cut that the flow leaves saturated. Each vertex has a name, and the current bit of its name decides whether the vertex acts as a source or as a sink. After the split, vertices copy names from their partners in the flow. This is the only step that uses random bits. Copying along flow paths is cheap for any fixed price vector, because the price difference between partners is paid for by the price differences along the path. After enough rounds all names in a part agree, so the prices in the part are close to one common value on average. A last split keeps the old blocks on the vertices at which the rounds cut too much, and uses the new parts elsewhere.

The price vector $\chi$ is fixed before the cuts are drawn. So it is enough that the cuts work for one fixed vector in expectation. This weaker requirement is what makes the construction short.

\section{Preliminaries}\label{sec:prelim}

This section fixes the notation, the conventions for graphs, and the model of computation.

\subsection{Numbers and vectors}\label{sec:numbers}

For a real number $x$ we write $\pos{x}=\max(0,x)$. For $x>0$ we write $\up{x}$ for the least power of two that is at least $x$, and we set $\up{0}=0$. Powers of two may have negative exponents. A \emph{dyadic} number is an integer times a power of two. For a power of two $\Delta$, the \emph{grid} $\Delta$ is the set of integer multiples of $\Delta$. A \emph{power of four} is $4^j$ for an integer $j$.

Vectors are column vectors. Products, quotients, squares, absolute values, positive parts, and inequalities of vectors are entrywise, unless a transpose or a matrix symbol appears. For example, $x^\top y$ is an inner product and $xy$ is a vector. We write $\one$ for the all-ones vector and $\ind S$ for the indicator vector of a set $S$. For a vector $x$ indexed by a set containing $S$ we write $x(S)=\sum_{v\in S}x_v$. The norms $\norm{x}_1$, $\norm{x}_2$, and $\norm{x}_\infty$ are the usual ones. In running times $\log x$ means $\log_2\max(2,x)$. In all other places the base of the logarithm is written, and $\ln$ is the natural logarithm.

\subsection{Graphs, net inflows, and prices}\label{sec:graphs}

A directed multigraph may have parallel arcs and loops. An arc from its \emph{tail} $v$ to its \emph{head} $w$ is written $vw$. The \emph{incidence matrix} has one row per vertex and one column per arc. The column of an arc $vw$ with $v\ne w$ has entry $+1$ at the head $w$, entry $-1$ at the tail $v$, and zeros elsewhere. The column of a loop is zero. If $B$ is the incidence matrix and $f$ is a vector of amounts on the arcs, then $(Bf)_v$ is the \emph{net inflow} at $v$, and $(Bf)(S)$ is the net inflow into a vertex set $S$. If $P$ is a vector of \emph{prices} on the vertices, then $(B^\top P)_e=P_w-P_v$ for an arc $e=vw$. Adding a constant to all prices does not change $B^\top P$. To \emph{ground} prices at a vertex $r$ means to subtract $P_r$ from every price.

For a vertex set $S$, the \emph{boundary} $\partial S$ is the set of edges with exactly one end in $S$. We use it for undirected graphs and also for directed graphs, where directions are ignored. In a directed graph, $\partial^+S$ is the set of arcs with tail in $S$ and head outside $S$. If $w$ is a vector of edge weights, then $w(\partial S)$ is the total weight of the boundary. The \emph{size} of a graph is its number of vertices plus its number of edges.

\subsection{Model of computation}\label{sec:model}

We use a sequential word RAM. Its words are long enough for an address and for each input number, up to a constant factor, as stated in \Cref{thm:main}. Additions, comparisons, shifts, and reads and writes of a word take constant time. Numbers that need several words are charged for every word. A random bit is uniform on $\{0,1\}$ and costs one unit.

Our numbers will have $O(h)$ bits for a parameter $h$, and words will have $\Omega(h)$ bits. Then a sum, comparison, or shift takes $O(1)$ word operations. Multiplication and long division by the schoolbook method use $O(h)$ shifts and additions, so they take $O(h)$ word operations. Multiplying by a power of two is a shift and takes $O(1)$ word operations. We use these facts in every running-time bound. For heaps and balanced search trees we use the standard bounds~\cite[Chapters~6 and~13]{CLRS2022}: an operation on a structure with $q$ keys takes $O(\log q)$ comparisons and pointer changes.

\section{From a Midpoint to Exact Solutions}\label{sec:outer}

In this section we reduce minimum-cost flow to one task, which is to lower a convex error by a constant factor at a fixed scale. We first add a root so that half capacity is feasible, and split every arc into two edges. Then we fix one optimum of a quadratic objective and measure all prices against it. A loop doubles the scale and changes the prices once per scale. At the end we round the amounts and the prices to integers, and they certify each other. The change of prices itself is stated as \Cref{lem:price} and proved in \Cref{sec:phase}. \Cref{sec:complete} proves the main theorem from \Cref{lem:price}, and \Cref{sec:others} lists consequences for other flow problems.

\subsection{The problem and its certificates}\label{sec:certificates}

\begin{definition}[Flow instance]\label{def:instance}
A \emph{flow instance} consists of a directed multigraph on $n\ge1$ vertices with incidence matrix $B$, and integral vectors of capacities $u\ge0$ and costs $c$ on its arcs and of prescribed net inflows $b$ on its vertices. A \emph{feasible flow} is a vector $f$ on the arcs with $Bf=b$ and $0\le f\le u$. Its cost is $c^\top f$.
\end{definition}

\begin{definition}[Residual steps and certificates]\label{def:certificates}
Let $f$ be a feasible flow of a flow instance. For every arc $i=vw$ with $f_i<u_i$ there is a \emph{residual step} from $v$ to $w$ of cost $c_i$. For every arc $i=vw$ with $f_i>0$ there is a residual step from $w$ to $v$ of cost $-c_i$. For prices $q$ on the vertices, the \emph{reduced cost} of a residual step of cost $\kappa$ from $x$ to $x'$ is $\kappa-q_{x'}+q_x$. The prices $q$ are \emph{certifying prices} for $f$ if every residual step has nonnegative reduced cost.

An \emph{infeasibility certificate} is either the fact that $\sum_vb_v\ne0$, or a vertex set $A$ with $b(A)<-u(\partial^+A)$.
\end{definition}

In terms of arcs, certifying prices satisfy $c_i-q_w+q_v\ge0$ for every arc $i=vw$ with $f_i<u_i$, and $c_i-q_w+q_v\le0$ for every arc $i=vw$ with $f_i>0$. This is the standard reduced cost condition for minimum-cost flow~\cite[Chapter~9]{AMO1993}. We include the short proof that both certificates are correct.

\begin{lemma}\label{lem:certificates}
Consider a flow instance.
\begin{enumerate}[label=(\alph*)]
\item If a feasible flow has certifying prices, then it has minimum cost among all feasible flows.
\item If there is an infeasibility certificate, then no feasible flow exists.
\end{enumerate}
\end{lemma}

\begin{proof}
For part (a), let $q$ be certifying prices for the feasible flow $f$, and let $f'$ be any feasible flow. Since $B(f'-f)=0$, we have $c^\top(f'-f)=(c-B^\top q)^\top(f'-f)$. We show that every term of the last product is nonnegative. If $f'_i>f_i$, then $f_i<u_i$, so $(c-B^\top q)_i\ge0$. If $f'_i<f_i$, then $f_i>0$, so $(c-B^\top q)_i\le0$. In both cases the term is nonnegative. Hence $c^\top f'\ge c^\top f$.

For part (b), let $f$ be a feasible flow. Each column of $B$ sums to zero, so $\sum_vb_v=\sum_v(Bf)_v=0$. For a vertex set $A$, the net inflow $b(A)=(Bf)(A)$ is the flow entering $A$ minus the flow leaving $A$. The first is at least zero and the second is at most $u(\partial^+A)$. So $b(A)\ge-u(\partial^+A)$. Thus neither kind of certificate can exist when there is a feasible flow.
\end{proof}

\subsection{Making the midpoint feasible}\label{sec:midpoint}

Our method needs a feasible point that is far from all bounds. Following Wice~\cite[Section~7.1]{Wice2026}, we create one by adding a root with expensive arcs. We also group parallel arcs, so that the number of arcs is polynomial in the other parameters.

\begin{definition}[Augmented instance]\label{def:augmented}
Consider a flow instance with $\sum_vb_v=0$. Its \emph{grouped instance} is obtained by removing all arcs of capacity zero and replacing all arcs with the same tail, head, and cost by one arc whose capacity is the sum of their capacities. Loops are kept. Let $m'$ be the number of arcs of the grouped instance, and let $B',u',c'$ be its incidence matrix, capacities, and costs. The \emph{augmented instance} is obtained from the grouped instance as follows. Add a new vertex $r$, the \emph{root}, with net inflow $0$. For every other vertex $v$ let $\delta_v=2b_v-(B'u')_v$, and add an arc $rv$ of capacity $1+\pos{\delta_v}$ and an arc $vr$ of capacity $1+\pos{-\delta_v}$. These $2n$ new arcs are the \emph{root arcs}. Each has cost $L_c=1+n\norm{c'}_\infty$, with $\norm{c'}_\infty=0$ if $m'=0$. The augmented instance has $n+1$ vertices and $k=m'+2n$ arcs. We write $B,u,c,b$ for its data.
\end{definition}

\begin{lemma}\label{lem:midpoint}
In an augmented instance all capacities are positive integers, the graph is connected, and $Bu/2=b$.
\end{lemma}

\begin{proof}
Arcs of capacity zero were removed and root arcs have capacity at least $1$, so all capacities are positive integers. Every vertex is joined to $r$, so the graph is connected. At a vertex $v\ne r$ the root arcs change the net inflow of the vector of capacities by $\pos{\delta_v}-\pos{-\delta_v}=\delta_v$. So $(Bu)_v=(B'u')_v+\delta_v=2b_v$. At the root, $(Bu)_r=-\sum_v\delta_v=-2\sum_vb_v+\sum_v(B'u')_v$. The first sum is zero by assumption and the second is zero since every column of $B'$ sums to zero. So $(Bu)_r=0=2b_r$.
\end{proof}

\begin{definition}[Parameters]\label{def:parameters}
For an augmented instance, let $N=2^h$ be the least power of two with
\begin{equation*}
 N\ge2^{128}\bigl(2+n+k+\norm u_\infty+\norm c_\infty+\norm b_\infty\bigr),
\end{equation*}
and let $D=2^{18}k$. In particular $h>128$ and $D\le N$.
\end{definition}

Next we split every arc into two edges, as in \Cref{fig:split}. This turns the upper bounds $f\le u$ into equations.

\begin{definition}[Split instance]\label{def:split}
Consider an augmented instance and its parameters. Replace each arc $i=vw$ by a new \emph{private vertex} $p_i$ and two edges $(i,+)=p_iw$ and $(i,-)=p_iv$, both directed away from $p_i$. Let $\Bs$ be the incidence matrix of the resulting graph with $2k$ edges. The \emph{offsets} are $\eta_{i,+}=N^5c_i$ and $\eta_{i,-}=0$. The \emph{midpoint} $y^0$ has $y^0_{i,+}=y^0_{i,-}=u_i/2$. The prescribed net inflows are $d=\Bs y^0$.
\end{definition}

The split graph is connected since each arc $vw$ became a path from $v$ through $p_i$ to $w$. It has no loops, because a loop $i$ at $v$ became two parallel edges from $p_i$ to $v$. All entries of $y^0$ are at least $1/2$ by \Cref{lem:midpoint}.

\begin{lemma}\label{lem:split}
The nonnegative solutions $x$ of $\Bs x=d$ in a split instance are exactly the vectors with $x_{i,+}=f_i$ and $x_{i,-}=u_i-f_i$ for all $i$, where $f$ is a feasible flow of the augmented instance.
\end{lemma}

\begin{proof}
The equation at $p_i$ says $x_{i,+}+x_{i,-}=u_i$, since both edges leave $p_i$ and $y^0$ satisfies the same equation. So a solution has the form $x_{i,+}=f_i$, $x_{i,-}=u_i-f_i$ for some vector $f$, and $x\ge0$ means $0\le f\le u$. At a vertex $v$ of the augmented graph, the net inflow of $x$ is
\begin{equation*}
 \sum_{i\text{ with head }v}f_i+\sum_{i\text{ with tail }v}(u_i-f_i)=(Bf)_v+\sum_{i\text{ with tail }v}u_i .
\end{equation*}
For $x=y^0$ this formula holds with $f=u/2$, and $Bu/2=b$ by \Cref{lem:midpoint}. So $d_v=b_v+\sum_{i\text{ with tail }v}u_i$. Hence the equation at $v$ holds if and only if $(Bf)_v=b_v$.
\end{proof}

\subsection{One fixed optimum}\label{sec:optimum}

We now fix the point to which all prices are compared. It is the optimum of the cost plus a small quadratic term. The algorithm never computes it.

\begin{lemma}[Fixed optimal pair]\label{lem:pair}
In a split instance, let $y$ be the vector that minimizes $\eta^\top x+\norm x_2^2/2$ over all $x\ge0$ with $\Bs x=d$. This vector exists and is unique. There are prices $P_*$ on the vertices of the split graph such that the vector
\begin{equation*}
 g=\eta+y-\Bs^\top P_*
\end{equation*}
satisfies $g\ge0$ and $y_eg_e=0$ for every edge $e$. Moreover, $0\le y_e\le N$ and $0\le g_e\le N^9$ for every edge $e$.
\end{lemma}

\begin{proof}
By \Cref{lem:split} the feasible set is compact, and it contains $y^0$. The objective is continuous and strictly convex. So $y$ exists and is unique. \Cref{lem:split} also gives $y_e\le\norm u_\infty\le N$.

\emph{Prices.} Build an auxiliary directed graph on the vertices of the split graph. Each edge $e=pv$ gives an arc from $p$ to $v$ of length $\eta_e+y_e$. If $y_e>0$, it also gives an arc from $v$ to $p$ of length $-(\eta_e+y_e)$. We claim that no closed walk has negative length. Every closed walk splits into simple cycles, so it suffices to look at a simple cycle. If the cycle consists of the two arcs of one edge, its length is zero. Otherwise it uses every edge at most once. Let $\xi$ be the vector on edges that is $1$ on edges used from $p$ to $v$, $-1$ on edges used from $v$ to $p$, and $0$ elsewhere. Then $\Bs\xi=0$, and $y+t\xi\ge0$ for all small $t>0$ because $y_e>0$ wherever $\xi_e=-1$. So $y+t\xi$ is feasible for all small $t>0$. The derivative of the objective along $\xi$ at $t=0$ is $\xi^\top(\eta+y)$, which is the length of the cycle. Since $y$ is a minimizer, this derivative is nonnegative.

For each vertex $v$ of the split graph let $P_*(v)$ be the least length of a walk that ends at $v$ and starts at any vertex. Removing closed walks does not increase the length, so the least length is attained by a simple path and is finite. For an edge $e=pv$ we can extend a walk ending at $p$ by the arc to $v$. So $P_*(v)\le P_*(p)+\eta_e+y_e$, which says $g_e\ge0$. If $y_e>0$, the arc from $v$ to $p$ gives $P_*(p)\le P_*(v)-\eta_e-y_e$, which says $g_e\le0$. So $g_e=0$ whenever $y_e>0$.

\emph{Bound on $g$.} We have $y^\top g=0$ and $\Bs(y^0-y)=0$. Hence
\begin{equation*}
 (y^0)^\top g=(y^0-y)^\top g=(y^0-y)^\top(\eta+y)\le2k\cdot N\cdot2N^6\le N^8 .
\end{equation*}
Here we used that there are $2k$ edges, that $\abs{y^0_e-y_e}\le N$, that $\abs{\eta_e+y_e}\le N^6+N\le2N^6$, and that $4k\le N$. Every entry of $y^0$ is at least $1/2$ and $g\ge0$, so $g_e\le2N^8\le N^9$ for every edge $e$.
\end{proof}

From now on, $y$, $P_*$, and $g$ always denote the objects of \Cref{lem:pair} for the split instance at hand. They depend only on the instance.

\subsection{The error of a price vector}\label{sec:error}

The algorithm stores prices $P$ on the vertices of the split graph. At a scale $\gamma$ the negative part of the scaled reduced cost is read as a flow amount, and $\gamma y$ is the amount that we would like to see.

\begin{definition}[Scaled reduced costs and error]\label{def:error}
Consider a split instance with the vectors $y$ and $g$ of \Cref{lem:pair}, prices $P$ on its vertices, and a scale $\gamma>0$. The \emph{scaled reduced costs} are $s=\gamma(\eta-\Bs^\top P)$. For a real number $s$ let
\begin{equation*}
 F(s)=\pos{-s}+\frac1{1+\pos s} .
\end{equation*}
For an edge $e$ and a real number $s$, the \emph{error} of $s$ on $e$ at scale $\gamma$ is
\begin{equation}\label{eq:error}
 E_{\gamma,e}(s)=\bigl(\pos{-s}-Y_e\bigr)^2+2Y_e\pos s+Z_eF(s),\qquad\text{with }Y=\gamma y\text{ and }Z=\gamma g .
\end{equation}
For a vector $s$ on the edges let $E_\gamma(s)=\sum_eE_{\gamma,e}(s_e)$. Prices $P$ are \emph{grounded} if $P_r=0$ at the root $r$.
\end{definition}

The three terms have different uses. The first one bounds the error of the trial flow. The second one is small only if edges with $y_e>0$ have almost no positive reduced cost, and this lets us certify the rounded prices in \Cref{sec:prices}. The third one is small only if edges with $g_e>0$ carry little trial flow and have a large reduced cost. We use it in \Cref{sec:phase}, where an edge with a large positive $s$ is less sensitive to price changes by the same factor $1/(1+\pos s)$.

\begin{lemma}\label{lem:error}
Consider a split instance with $y$ and $g$ from \Cref{lem:pair}. For every edge $e$, every scale $\gamma>0$, and every real number $s$, the following holds with $Y=\gamma y$ and $Z=\gamma g$.
\begin{enumerate}[label=(\alph*)]
\item The three terms in \eqref{eq:error} are nonnegative. In particular $\abs{\pos{-s}-Y_e}\le\sqrt{E_{\gamma,e}(s)}$ and $2Y_e\pos s\le E_{\gamma,e}(s)$.
\item We have $E_{\gamma,e}(s)=\pos{-s}^2+2Y_es+Y_e^2+Z_eF(s)$, and $E_{\gamma,e}$ is a convex function of $s$.
\item We have $E_{2\gamma,e}(2s)\le4E_{\gamma,e}(s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) holds since $Y_e,Z_e\ge0$ by \Cref{lem:pair} and $F>0$.

For part (b), expand the square and use $\pos s-\pos{-s}=s$. The function $\pos{-s}^2$ is convex, and $2Y_es+Y_e^2$ is linear. It remains to see that $F$ is convex, since $Z_e\ge0$. For $s<0$ we have $F(s)=1-s$ with slope $-1$. For $s>0$ the slope is $-1/(1+s)^2$, which increases from $-1$ toward $0$. The slopes agree at $s=0$, so the slope of $F$ is nondecreasing.

For part (c), replacing $\gamma$ by $2\gamma$ doubles $Y_e$ and $Z_e$, and $s$ is also doubled. So the first two terms in \eqref{eq:error} are multiplied by exactly four. For the third term we show $F(2s)\le2F(s)$. If $s\le0$, then $F(2s)=1-2s\le2-2s=2F(s)$. If $s>0$, then $F(2s)=1/(1+2s)\le1/(1+s)=F(s)$. Hence the third term is multiplied by at most four.
\end{proof}

A small error also keeps all numbers polynomially bounded, even on edges that the optimum does not use.

\begin{lemma}[Range]\label{lem:range}
Let $N^{-10}\le\gamma\le N^8$, let $P$ be grounded prices in a split instance, and let $s=\gamma(\eta-\Bs^\top P)$. If $E_\gamma(s)\le D$, then $\abs{s_e}\le N^{18}$ for every edge $e$ and $\abs{P_v}\le N^{31}$ for every vertex $v$.
\end{lemma}

\begin{proof}
Let $X=\pos{-s}$ and $Y=\gamma y$. By \Cref{lem:error}(a) and \Cref{lem:pair}, $X_e\le Y_e+\sqrt D\le N^9+\sqrt D\le N^{10}$. To bound $\pos s$, use $\Bs(y^0-y)=0$, which gives $(y^0-y)^\top s=\gamma(y^0-y)^\top\eta$. Since $\pos s=s+X$,
\begin{equation*}
 (y^0)^\top\pos s=y^\top\pos s+(y^0-y)^\top(s+X)=y^\top\pos s+(y^0-y)^\top(\gamma\eta+X) .
\end{equation*}
By \Cref{lem:error}(a), $y^\top\pos s\le D/(2\gamma)\le N^{11}$. The second term is at most $2k\cdot N\cdot(N^{14}+N^{10})\le N^{16}$. So the sum is less than $N^{17}$. Every entry of $y^0$ is at least $1/2$, so $\pos{s_e}\le2N^{17}\le N^{18}$.

For the prices, $\abs{(\Bs^\top P)_e}=\abs{\eta_e-s_e/\gamma}\le N^6+N^{28}\le N^{29}$ on every edge. The split graph is connected and has at most $N$ vertices, so every vertex is joined to the root by a path with fewer than $N$ edges. Since $P_r=0$, this gives $\abs{P_v}\le N^{30}\le N^{31}$.
\end{proof}

\subsection{The doubling loop}\label{sec:loop}

The following lemma is the heart of the algorithm. \Cref{sec:phase} proves it and gives the algorithm.

\begin{lemma}[One price change]\label{lem:price}
There is a randomized algorithm with the following guarantee. The input is a split instance with its parameters $N=2^h$ and $D$, a power of two $\gamma$ with $N^{-10}\le\gamma\le N^8$, and grounded prices $P$ that are multiples of $N^{-12}$ and at most $N^{31}$ in magnitude. The algorithm stops within $O(Dh^9)$ word operations on words of $\Omega(h)$ bits, uses $O(h^3)$ random bits, and either reports failure or returns grounded prices $P'$ that are multiples of $N^{-12}$. If $E_\gamma(\gamma(\eta-\Bs^\top P))\le D/8$, then with probability at least $1-1/(1024h)$ it returns prices $P'$ with $E_\gamma(\gamma(\eta-\Bs^\top P'))\le D/32$.
\end{lemma}

\Cref{alg:loop} shows the loop. It starts with a scale so small that zero prices have small error.

\begin{algorithm}[ht]
\caption{Doubling the price scale}\label{alg:loop}
\KwIn{A split instance with parameters $N=2^h$ and $D$.}
\KwOut{Grounded prices $P$ for the final scale $N^8$, or failure.}
$P\gets0$\;
\For{$\gamma=N^{-10},\,2N^{-10},\,4N^{-10},\ldots,\,N^8$}{
 run the algorithm of \Cref{lem:price} on $P$ and $\gamma$\;
 \lIf{it reports failure or returns a price of magnitude above $N^{31}$}{\Return failure}
 replace $P$ by the prices it returned\;
}
\Return $P$\;
\end{algorithm}

\begin{lemma}\label{lem:loop}
On a split instance with parameters $N=2^h$ and $D=2^{18}k$, \Cref{alg:loop} runs in $O(kh^{10})$ word operations on words of $\Omega(h)$ bits and uses $O(h^4)$ random bits. With probability greater than $3/4$ it returns prices $P$ with $E_\gamma(\gamma(\eta-\Bs^\top P))\le D/32$ at the scale $\gamma=N^8$. All prices that it returns are grounded, are multiples of $N^{-12}$, and are at most $N^{31}$ in magnitude.
\end{lemma}

\begin{proof}
The last claim holds by \Cref{lem:price} and by the test in the loop. There are $18h+1$ scales since $N=2^h$. The time and the number of random bits follow from \Cref{lem:price} and $D=2^{18}k$.

For the error, first take $P=0$ and $\gamma=N^{-10}$. Then $s=\gamma\eta$ and $\abs{s_e}\le N^{-10}N^6=N^{-4}$. By \Cref{lem:pair}, $\gamma y_e\le N^{-9}$ and $\gamma g_e\le N^{-1}$. So each of the three terms in \eqref{eq:error} is less than $1/3$, and $E_\gamma(s)\le2k\le D/8$. This is the hypothesis of \Cref{lem:price} at the first scale.

Suppose that at some scale $\gamma$ the hypothesis holds and the algorithm of \Cref{lem:price} returns $P'$ with error at most $D/32$. By \Cref{lem:range} these prices have magnitude at most $N^{31}$, so the loop does not return failure. If $\gamma<N^8$, consider the next scale. At the scale $2\gamma$ the same prices have scaled reduced costs that are twice as large, so by \Cref{lem:error}(c) their error is at most $4\cdot D/32=D/8$. So the hypothesis holds again at the next scale. Hence, if every call succeeds, the last call returns prices with the claimed error.

Each call fails with probability at most $1/(1024h)$, given that all earlier calls succeeded. So the probability that some call fails is at most $(18h+1)/(1024h)<1/4$.
\end{proof}

\subsection{Rounding the amounts}\label{sec:amounts}

We now have prices with error at most $D/32$ at the scale $N^8$. The trial amounts are then very close to the fixed optimum $y$. In this subsection we round them to integers. The rounding uses Euler circuits, a standard method~\cite{Cohen1995,KangPayor2015}. We repeat it here because we need that it does not touch arcs that are empty or full, and that it removes a small imbalance.

\begin{lemma}[Euler rounding]\label{lem:euler}
Consider a directed multigraph with $n+1$ vertices, $k$ arcs, and incidence matrix $B$, integral capacities $u\ge0$, and integral net inflows $b$ with $\sum_vb_v=0$. Let $l\ge0$ be an integer, and let $f$ be a vector of multiples of $2^{-l}$ with $0\le f\le u$ and $\norm{Bf-b}_1<1$. In $O((n+k)(l+1))$ arithmetic operations one can find an integral vector $\hat f$ with $B\hat f=b$ and $0\le\hat f\le u$ such that $\hat f_i=f_i$ for every arc $i$ with $f_i\in\{0,u_i\}$. All numbers in the computation are multiples of $2^{-l}$ of magnitude at most $1+k\norm u_\infty+\norm b_\infty$.
\end{lemma}

\begin{proof}
Add a temporary vertex with net inflow $0$. For each vertex $v$ with $(Bf-b)_v>0$ add a temporary arc from $v$ to the temporary vertex with amount $(Bf-b)_v$. For each vertex $v$ with $(Bf-b)_v<0$ add a temporary arc from the temporary vertex to $v$ with amount $-(Bf-b)_v$. The temporary arcs have capacity $1$. After this change the net inflow at every old vertex is $b_v$. At the temporary vertex it is $\sum_v(Bf-b)_v=0$, since $\sum_vb_v=0$ and the columns of $B$ sum to zero. All amounts are multiples of $2^{-l}$ within their bounds, and the total amount on temporary arcs is less than one.

For $j=l,l-1,\ldots,1$ we do the following round. Before the round all amounts are multiples of $2^{-j}$. Take the set of arcs whose amount is an odd multiple of $2^{-j}$. Every vertex has even degree in this set, where a loop counts twice. The reason is that the net inflow at the vertex is an integer, so it is an even multiple of $2^{-j}$, and each non-loop arc of the set changes the parity. So the set splits into closed walks that use every arc once and ignore directions. On each closed walk we may add $2^{-j}$ to the arcs that are traversed forward and subtract $2^{-j}$ from the arcs that are traversed backward, or do the opposite. Both choices keep all net inflows. We take a choice that does not increase the total amount on the temporary arcs. One exists since the two changes of this total are negatives of each other. After the round all amounts are multiples of $2^{-(j-1)}$. They are still within their bounds. Indeed, an amount that changes was an odd multiple of $2^{-j}$, while $0$ and the capacity are even multiples, so the amount was at least $2^{-j}$ away from both.

After the last round all amounts are integers. The total amount on temporary arcs is a nonnegative integer less than one, so it is zero. Let $\hat f$ consist of the amounts on the original arcs. Then $B\hat f=b$ and $0\le\hat f\le u$. If $f_i\in\{0,u_i\}$, then $f_i$ is an integer, so it is an even multiple of $2^{-j}$ in every round and never changes.

There are at most $n+1$ temporary arcs. The closed walks of one round are found in $O(n+k)$ time by following unused arcs from adjacency lists. All amounts stay within their bounds, and net inflows and their partial sums have the stated size.
\end{proof}

The next lemma prepares the use of \Cref{lem:euler}. It also shows that arcs with room after the rounding already had room in $y$.

\begin{lemma}\label{lem:grid}
Let $\gamma=N^8$ and let $P$ be prices in a split instance such that $s=\gamma(\eta-\Bs^\top P)$ satisfies $E_\gamma(s)\le D/32$. Let $y$ be the vector of \Cref{lem:pair}. For each arc $i$ of the augmented instance let $f_i$ be a nearest multiple of $N^{-3}$ to the number $\min(u_i,\pos{-s_{i,+}}/\gamma)$. Then $0\le f\le u$, and the following holds.
\begin{enumerate}[label=(\alph*)]
\item We have $\norm{Bf-b}_1<1$.
\item If $f_i<u_i$, then $y_{i,-}\ge N^{-3}/4$. If $f_i>0$, then $y_{i,+}\ge N^{-3}/4$.
\end{enumerate}
\end{lemma}

\begin{proof}
The bounds $0\le f\le u$ hold since $0$ and $u_i$ are multiples of $N^{-3}$. By \Cref{lem:error}(a), $\pos{-s_{i,+}}$ differs from $\gamma y_{i,+}$ by at most $\sqrt D\le N$. So $\pos{-s_{i,+}}/\gamma$ differs from $y_{i,+}$ by at most $N^{-7}$. Since $y_{i,+}\le u_i$, taking the minimum with $u_i$ does not increase this difference. Hence $\abs{f_i-y_{i,+}}\le N^{-3}/2+N^{-7}$. By \Cref{lem:split}, $y_{i,-}=u_i-y_{i,+}$, so $\abs{(u_i-f_i)-y_{i,-}}$ has the same bound.

For part (a), \Cref{lem:split} says that the vector $(y_{i,+})_i$ is a feasible flow, so its net inflows are $b$. Every column of $B$ has absolute sum at most two. So $\norm{Bf-b}_1\le2k(N^{-3}/2+N^{-7})<1$, since $k\le N$.

For part (b), if $f_i<u_i$, then $u_i-f_i\ge N^{-3}$ because both numbers are multiples of $N^{-3}$. So $y_{i,-}\ge N^{-3}/2-N^{-7}\ge N^{-3}/4$. If $f_i>0$, then $f_i\ge N^{-3}$, and the same calculation gives $y_{i,+}\ge N^{-3}/4$.
\end{proof}

\subsection{Rounding the prices}\label{sec:prices}

We now show that the prices $P/N^5$ almost certify the rounded amounts. This is where the second term of the error is used. After that, one common shift makes the prices integral.

\begin{lemma}\label{lem:almost}
Let $P$ and $f$ be as in \Cref{lem:grid}, and let $q_v=P_v/N^5$ for every vertex $v$ of the augmented instance. Every arc $i=vw$ with $f_i<u_i$ satisfies $c_i-q_w+q_v>-1/(n+2)$. Every arc $i=vw$ with $f_i>0$ satisfies $c_i-q_w+q_v<1/(n+2)$.
\end{lemma}

\begin{proof}
By the definition of the split instance, $s_{i,+}=\gamma(N^5c_i-P_w+P_{p_i})$ and $s_{i,-}=\gamma(-P_v+P_{p_i})$. The price of the private vertex cancels in the difference, and
\begin{equation*}
 c_i-q_w+q_v=\frac{s_{i,+}-s_{i,-}}{\gamma N^5} .
\end{equation*}
On both edges of $i$, \Cref{lem:error}(a) and $y\le N$ give $s\ge-\pos{-s}\ge-\gamma N-\sqrt D$.

Suppose $f_i<u_i$. Then $y_{i,-}\ge N^{-3}/4$ by \Cref{lem:grid}(b). By \Cref{lem:error}(a), $2\gamma y_{i,-}\pos{s_{i,-}}\le D$. So $s_{i,-}\le2DN^3/\gamma=2DN^{-5}\le1$. Together,
\begin{equation*}
 c_i-q_w+q_v\ge-\frac{\gamma N+\sqrt D+1}{\gamma N^5}\ge-\frac{2N}{N^5}>-\frac1{n+2} .
\end{equation*}
Suppose $f_i>0$. Then $y_{i,+}\ge N^{-3}/4$, and the same argument gives $s_{i,+}\le1$. With $s_{i,-}\ge-\gamma N-\sqrt D$ we get $c_i-q_w+q_v\le2N/N^5<1/(n+2)$.
\end{proof}

\begin{lemma}[Common shift]\label{lem:shift}
Let $q$ be a vector of $n+1$ real prices. There is an integer $j$ with $0\le j\le n+1$ such that, with $\theta=j/(n+2)$, no fractional part of a price lies in $[\theta,\theta+1/(n+2))$. Let $\hat q_v=\lfloor q_v-\theta\rfloor$ for this $\theta$. For every integer $\kappa$ and all $v,w$, if $\kappa-q_w+q_v>-1/(n+2)$ then $\kappa-\hat q_w+\hat q_v\ge0$, and if $\kappa-q_w+q_v<1/(n+2)$ then $\kappa-\hat q_w+\hat q_v\le0$.
\end{lemma}

\begin{proof}
The $n+2$ intervals $[j/(n+2),(j+1)/(n+2))$ partition $[0,1)$, and there are only $n+1$ fractional parts. So one interval contains none. For the corresponding $\theta$, the fractional part $\phi_v$ of $q_v-\theta$ lies in $[1/(n+2),1)$ for every $v$. We have $\hat q_v=q_v-\theta-\phi_v$, so
\begin{equation*}
 \kappa-\hat q_w+\hat q_v=\kappa-q_w+q_v+(\phi_w-\phi_v),\qquad\text{and}\qquad\abs{\phi_w-\phi_v}<1-\frac1{n+2} .
\end{equation*}
In the first case the left side is an integer greater than $-1$, so it is nonnegative. In the second case it is an integer less than $1$, so it is at most zero.
\end{proof}

\begin{proposition}\label{prop:augmented}
Let $\gamma=N^8$. There is an algorithm that is given prices $P$ in a split instance that are multiples of $N^{-12}$ and at most $N^{31}$ in magnitude. In $O(kh)$ word operations on words of $\Omega(h)$ bits, it reports failure or returns an integral feasible flow $\hat f$ of the augmented instance and integral prices $\hat q$. If $E_\gamma(\gamma(\eta-\Bs^\top P))\le D/32$, then it does not report failure, and $\hat q$ are certifying prices for $\hat f$.
\end{proposition}

\begin{proof}
Compute the vector $f$ that \Cref{lem:grid} defines from $P$. Its entries are multiples of $N^{-3}$ with $0\le f\le u$, since $0$ and $u_i$ are multiples of $N^{-3}$. Report failure if $\norm{Bf-b}_1\ge1$. Otherwise \Cref{lem:euler} applies with $2^{-l}=N^{-3}$, that is, $l=3h$. Let $\hat f$ be the integral feasible flow that it returns. Let $q=P/N^5$ on the $n+1$ vertices of the augmented instance, and let $\hat q$ be the integral prices of \Cref{lem:shift}.

Now suppose that the error is at most $D/32$. By \Cref{lem:grid}(a) the algorithm does not report failure. Consider an arc $i=vw$ with $\hat f_i<u_i$. Then $f_i<u_i$, because an arc with $f_i=u_i$ keeps its amount by \Cref{lem:euler}. So $c_i-q_w+q_v>-1/(n+2)$ by \Cref{lem:almost}, and $c_i-\hat q_w+\hat q_v\ge0$ by \Cref{lem:shift}. In the same way, $\hat f_i>0$ implies $f_i>0$ and then $c_i-\hat q_w+\hat q_v\le0$. So $\hat q$ are certifying prices for $\hat f$.

By \Cref{lem:euler} and \Cref{def:parameters}, all numbers have $O(h)$ bits, so each arithmetic operation in the rounding takes $O(1)$ word operations. The computation of $f$ needs a shift and a comparison per arc, and the test of $\norm{Bf-b}_1$ needs $O(n+k)$ additions. To find $\theta$, compute $\lfloor(n+2)\phi\rfloor$ for each fractional part $\phi$, in $O(h)$ word operations each, and mark the intervals that occur. If $\theta=j/(n+2)$, then $\hat q_v=\lfloor q_v\rfloor$ when this number is at least $j$ for $v$, and $\hat q_v=\lfloor q_v\rfloor-1$ otherwise. Since $n\le k$, the total is $O(kh)$.
\end{proof}

\subsection{Removing the root and undoing the grouping}\label{sec:root}

The root arcs are so expensive that an optimal flow uses them only when the grouped instance is infeasible. In that case the residual steps show which vertex set is the obstacle.

\begin{lemma}\label{lem:root}
Let $\hat f$ be a feasible flow of an augmented instance with certifying prices $\hat q$.
\begin{enumerate}[label=(\alph*)]
\item If $\hat f$ is zero on all root arcs, then its restriction to the grouped instance is a feasible flow, and the restriction of $\hat q$ certifies it.
\item Otherwise let $A$ be the set of vertices of the grouped instance that can be reached by residual steps along arcs of the grouped instance from some vertex $v$ with $\hat f_{vr}>0$. Then $A$ is an infeasibility certificate for the grouped instance.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) holds because root arcs carry no flow, and because the residual steps of the restriction are residual steps of $\hat f$.

For part (b), the net inflow at $r$ is zero, so some arc $vr$ and some arc $rx$ carry positive flow. We claim that $A$ contains no vertex $x$ with $\hat f_{rx}>0$. Suppose it does. Then there is a path of residual steps along grouped arcs from some $v$ with $\hat f_{vr}>0$ to $x$. We may take it simple, so it has at most $n-1$ steps and cost at most $(n-1)\norm{c'}_\infty$. The arcs $rx$ and $vr$ carry flow, so there are residual steps from $x$ to $r$ and from $r$ to $v$, each of cost $-L_c$. Together we get a closed walk of residual steps with cost at most $(n-1)\norm{c'}_\infty-2L_c<0$. But the prices cancel along a closed walk, so its cost equals the sum of the reduced costs of its steps, which is nonnegative. This is a contradiction.

By the choice of $A$ no residual step along a grouped arc leaves $A$. So every grouped arc that leaves $A$ is full, and every grouped arc that enters $A$ is empty. By the claim, no flow enters $A$ from $r$. Some positive flow leaves $A$ to $r$. Therefore $b(A)=(B\hat f)(A)<-u'(\partial^+A)$, where $\partial^+A$ is taken in the grouped instance.
\end{proof}

\begin{lemma}\label{lem:expand}
Let a flow instance with $\sum_vb_v=0$ be given with its grouped instance.
\begin{enumerate}[label=(\alph*)]
\item From an integral feasible flow of the grouped instance with certifying prices $q$, one obtains in linear time an integral feasible flow of the original instance with the same certifying prices.
\item An infeasibility certificate $A$ of the grouped instance is one of the original instance.
\end{enumerate}
\end{lemma}

\begin{proof}
For part (a), go through the original arcs of each group in input order, and give each arc as much of the amount of the group as its capacity allows. Arcs of capacity zero get zero. Net inflows do not change, since arcs of a group have the same ends. If an original arc has room, then the whole group has room. If it has positive flow, then its group has positive flow. Costs and ends agree within a group. So every residual step of the new flow has the same ends and cost as a residual step of the grouped flow, and $q$ certifies the new flow.

For part (b), $b(A)$ is the same in both instances, and so is the total capacity of the arcs that leave $A$, since capacities are added within a group and arcs of capacity zero do not count.
\end{proof}

\subsection{The complete algorithm}\label{sec:complete}

\Cref{alg:solve} combines the steps of this section. The last step before an answer is reported is a direct check of the certificate. So the algorithm is Las Vegas, no matter what went wrong before.

\begin{algorithm}[ht]
\caption{Exact minimum-cost flow}\label{alg:solve}
\KwIn{A flow instance.}
\KwOut{An integral minimum-cost flow with integral certifying prices, or an infeasibility certificate.}
\lIf{$\sum_vb_v\ne0$}{\Return this fact}
build the augmented instance (\Cref{def:augmented}), its parameters, and its split instance (\Cref{def:split})\;
run \Cref{alg:loop} to get prices $P$. If it fails, restart this line\label{line:attempt}\;
run the algorithm of \Cref{prop:augmented} on $P$ to get $\hat f$ and $\hat q$. If it fails, go back to line~\ref{line:attempt}\;
\lIf{$\hat f$ or $\hat q$ is not integral, $\hat f$ is not feasible, or $\hat q$ does not certify $\hat f$}{go back to line~\ref{line:attempt}}
\eIf{$\hat f$ is zero on all root arcs}{
 restrict $\hat f$ and $\hat q$ to the grouped instance (\Cref{lem:root}(a)), expand the groups (\Cref{lem:expand}(a)), and \Return the resulting flow and the restricted prices\;
}{
 \Return the set $A$ of \Cref{lem:root}(b)\;
}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:main}, given \Cref{lem:price}]
We use \Cref{alg:solve}.

\emph{Correctness.} The algorithm leaves its loop only when $\hat f$ is an integral feasible flow of the augmented instance with integral certifying prices $\hat q$. Then \Cref{lem:root,lem:expand} show that the answer is an integral feasible flow with certifying prices or an infeasibility certificate, and \Cref{lem:certificates} shows that it is correct.

\emph{Number of attempts.} By \Cref{lem:loop}, one run of \Cref{alg:loop} returns prices with error at most $D/32$ at scale $N^8$ with probability greater than $3/4$. By the last claim of \Cref{lem:loop} these prices satisfy the hypotheses of \Cref{prop:augmented}, so the check succeeds. Otherwise \Cref{alg:loop} reports failure or returns prices with a larger error. For such prices the algorithm of \Cref{prop:augmented} keeps its time bound, and it reports failure or returns numbers that the check tests. Different attempts use independent random bits. So the expected number of attempts is less than $4/3$.

\emph{Time of one attempt.} Let $B_0=2+n+U_0+C_0+D_0$ and $m_0=m+n$. We group parallel arcs with a balanced search tree. The number of groups satisfies $m'\le n^2(2C_0+1)$, so each search takes $O(\log B_0)$ comparisons. We find $N=2^h$ by repeated doubling. Everything outside the loop and the rounding takes $O(m_0+h)$ further word operations. The loop and the rounding take $O(kh^{10})$ word operations by \Cref{lem:loop,prop:augmented}. Here words have $\Omega(h)$ bits. The reason is that a group has capacity at most $mU_0$, that all other numbers in \Cref{def:parameters} are polynomial in $B_0+m_0$, and hence that $h=O(\log(B_0+m_0))$.

It remains to bound $kh^{10}$. We have $k=m'+2n\le2m_0$ and also $k\le B_0^{O(1)}$ by the bound on $m'$. Let $\rho=\max(1,m_0/k)$. Then $m_0\le\rho k$, so $h=O(\log B_0+\log\rho)$ and
\begin{equation*}
 kh^{10}=O\bigl(k\log^{10}B_0+k\log^{10}\rho\bigr)=O(m_0\log^{10}B_0) .
\end{equation*}
In the last step we used $k=O(m_0)$ for the first term. For the second term we used $\log^{10}\rho=O(\rho)$ and $k\rho=\max(k,m_0)=O(m_0)$. So the expected time is $O((n+m)\log^{10}(n+U_0+C_0+D_0))$. Each attempt uses $O(h^4)$ random bits by \Cref{lem:loop}, and $h=O(\log(2+n+m+U_0+C_0+D_0))$. Since the expected number of attempts is less than $4/3$, the bound on the random bits follows.
\end{proof}

\subsection{Other flow problems}\label{sec:others}

\paragraph{Maximum flow.}
Let a directed multigraph with $m\ge1$ arcs, integral capacities $0\le u_i\le U_0$, and distinct vertices $s,t$ be given. If $U_0=0$, the zero flow and the cut $\{s\}$ are optimal. Otherwise keep only $s$, $t$, and the vertices that are the end of some arc. There are at most $2m+2$ of them, and we renumber them with a search tree in $O(m\log n)$ time. Identify $s$ and $t$, and prescribe net inflow zero at every vertex. Give each arc cost $+1$ if it enters $s$ in the original graph and cost $-1$ if it leaves $s$, where a loop at $s$ gets the sum of both.

A vector $f$ with $0\le f\le u$ is feasible in this instance exactly when it is an $s$--$t$ flow in the original graph. Its cost is its net inflow at $s$ in the original graph, which is the negative of its value. The zero flow is feasible, so \Cref{thm:main} gives an integral feasible flow $f$ of minimum cost, that is, of maximum value. Let $S$ be the set of vertices that can be reached from $s$ by residual steps of $f$ in the original graph. The set $S$ does not contain $t$, since otherwise we could send a small amount from $s$ to $t$ along a residual path and increase the value. All arcs that leave $S$ are full and all arcs that enter $S$ are empty. So the value of $f$ is $u(\partial^+S)$. No $s$--$t$ cut has smaller capacity, because the value of a flow is at most the capacity of every cut~\cite[Section~1]{FordFulkerson1956}. So $S$ is the side of $s$ of a minimum cut.

For the running time, the instance has $O(m)$ vertices and arcs, costs of magnitude at most one, and net inflows zero. So in the time analysis of \Cref{sec:complete} we have $m_0=O(m)$ and $B_0\le3+n+U_0$. Since $n\ge2$ and $U_0\ge1$, the expected time is $O(m\log^{10}(nU_0))$. This includes a list of the vertices of $S$. Writing the cut as an array indexed by all vertices takes another $O(n)$ time.

\paragraph{Other problems.}
Several other problems reduce to \Cref{thm:main} by standard steps. Wice lists the same consequences of his theorem, and he also derives maximum flow from it with return arcs from $t$ to $s$~\cite[Section~7.7]{Wice2026}. In each case the bound holds with the size and the magnitudes of the resulting instance.
\begin{itemize}
\item \emph{Integral lower bounds.} If arc $i$ must carry at least $\ell_i\le u_i$ units, write $f=\ell+f'$ and look for $f'$ with capacities $u-\ell$ and net inflows $b-B\ell$.
\item \emph{Minimum-cost bipartite perfect matching.} Direct every edge from left to right with capacity one, and prescribe net inflow $-1$ on the left and $+1$ on the right. Integral feasible flows are then exactly the perfect matchings.
\item \emph{Minimum-cost maximum flow.} First find the value of a maximum flow. Then prescribe this value as net outflow at $s$ and net inflow at $t$.
\item \emph{Separable convex piecewise linear costs} with integral breakpoints and slopes. Use one parallel arc for every linear piece, with the length of the piece as capacity and its slope as cost. Among parallel arcs we may fill those of smaller slope first, because this keeps the net inflows and does not increase the cost. Since the slopes are nondecreasing by convexity, the cost of the filled arcs is the original cost up to a constant.
\end{itemize}

\section{One Price Change}\label{sec:phase}

In this section we prove \Cref{lem:price}. The scale $\gamma$ is fixed, and the current prices $P$ have error at most $D/8$. We want new prices with error at most $D/32$. The ideal change is $P_*-P$, but we do not know $P_*$.

The proof uses two tools. The first is a family of vertex sets, called tests. They serve as coordinates in which the ideal change has a cheap description (\Cref{lem:cut}). The second is a deterministic calculation that finds a price change in these coordinates using only the net inflow that is missing in each test (\Cref{lem:compare}). The two tools are stated here and proved in \Cref{sec:static,sec:local}. The link between them is a rule for single edges, which we design in \Cref{sec:rule}.

\subsection{Tests}\label{sec:tests}

Every edge $e$ gets a scale $a_e$. A price change that changes the difference along $e$ by $x$ will have weight $a_e\abs x$.

\begin{definition}[Tests and test matrix]\label{def:tests}
Consider a graph with incidence matrix $\Bs$ and with a power of two $a_e$ for every edge $e$. A \emph{test} is a vertex set $S$ with $\partial S\ne\emptyset$. For a list of tests $S_1,S_2,\ldots$ let $V_j=2^{16}\up{a(\partial S_j)}$. The \emph{test matrix} $M$ has one row per edge and one column per test, and
\begin{equation*}
 M_{ej}=\frac{a_e(\Bs^\top\ind{S_j})_e}{V_j} .
\end{equation*}
\end{definition}

The entry $M_{ej}$ is $\pm a_e/V_j$ if $e\in\partial S_j$ and zero otherwise. So nonzero entries are signed powers of two, and every column has absolute sum $a(\partial S_j)/V_j\le2^{-16}$. If prices are changed by $\sum_j(\pi_j/V_j)\ind{S_j}$, then the difference along $e$, multiplied by $a_e$, changes by $(M\pi)_e$.

\begin{definition}[Parameters for tests]\label{def:kappa}
For an integer $h\ge64$ let $\kappa=\up{256h}$, let $Q_0=2^{38}\kappa^4$, and let $Q$ be the least power of four with $Q\ge2^{30}\kappa Q_0$.
\end{definition}

\begin{lemma}[Tests for one price vector]\label{lem:cut}
Let $h\ge64$ and $N=2^h$, and take $\kappa$ and $Q$ from \Cref{def:kappa}. There is a randomized algorithm with the following guarantee. The input is a graph of size $\sigma\le N$ with incidence matrix $\Bs$ and with a power of two $N^{-20}\le a_e\le N^{20}$ for every edge $e$. The output is a list of tests, and for every edge $e$ the list of tests $S$ with $e\in\partial S$. The number of tests is less than twice the number of vertices, and every vertex lies in at most $\kappa$ tests.

Let $M$ be the test matrix. For every outcome there is a linear map that sends every price vector $\chi$ to a vector $\pi$ on the tests with $M\pi=a\,\Bs^\top\chi$. For every $\chi$ that is fixed before the random bits are drawn, with probability at least $1-1/(1024\kappa)$ this vector satisfies
\begin{equation*}
 \norm\pi_1\le\frac Q2\norm{a\,\Bs^\top\chi}_1 .
\end{equation*}
The algorithm takes $O(\sigma\kappa^9)$ word operations on words of $\Omega(h)$ bits and uses $O(\kappa^3)$ random bits.
\end{lemma}

\Cref{sec:static} proves this lemma. An edge can only cross a test that contains one of its two ends. So every row of $M$ has at most $2\kappa$ nonzero entries.

\subsection{A deterministic price calculation}\label{sec:interface}

The second tool works for any sparse matrix with small column sums. It has unknown vectors $u_*$ on rows and $\pi$ on columns, and it is given only $r=M^\top u_*$. Each row has a rule that splits a real number into a part $u$, which competes with $u_*$, and a part $w$, which competes with $M\pi$.

\begin{definition}[Row rules]\label{def:rowrule}
A \emph{row rule} is a function that maps every real number $z$ to a pair $(u,w)$ of real numbers with $u+w=z$ and $\abs u\le1+\abs z$. Suppose every row $e$ of a matrix $M$ has a row rule $z\mapsto(u_e(z),w_e(z))$. For a vector $z$ on the rows let $u(z)$ and $w(z)$ be the vectors with entries $u_e(z_e)$ and $w_e(z_e)$.

A \emph{row average} assigns to each row $e$ finitely many arguments with nonnegative weights that sum to one. For a function $\phi_e$ of the argument, $\overline{\phi}_e$ denotes the weighted sum of its values at these arguments. In particular $\bar u$ and $\bar w$ are the vectors with entries $\bar u_e$ and $\bar w_e$.
\end{definition}

In our use, $u(z)$ is a proposed change of flow and $w(z)$ is a proposed change of price. The vectors $u_*$ and $M\pi$ are the unknown ideal changes. The next definition asks that the product of the two deviations from these ideal changes, summed over the rows, is never very negative. In \Cref{lem:trial} this product bounds the convex error.

\begin{definition}[Witness]\label{def:witness}
Let $M$ be a matrix whose rows have row rules, let $r$ be a vector on its columns, and let $D\ge1$ and $\eps>0$. A \emph{witness} is a pair of a vector $u_*$ on the rows and a vector $\pi$ on the columns such that $M^\top u_*=r$, $\norm{u_*}_1\le2D$, $\norm\pi_1\le D$, and for every vector $z$ on the rows
\begin{equation*}
 J(z)=\bigl(u(z)-u_*\bigr)^\top\bigl(w(z)-M\pi\bigr)\ge-2^{14}\eps D .
\end{equation*}
The number $J(z)$ is a sum over the rows. For a row average, $\overline J$ denotes the sum over the rows $e$ of the average of $(u_e-u_{*,e})(w_e-(M\pi)_e)$.
\end{definition}

\begin{lemma}[Deterministic price calculation]\label{lem:compare}
Let $h\ge128$ be an integer and $N=2^h$. Let $1\le D\le N$ and $1\le L\le N$, and let $\eps$ be a power of two with $N^{-4}\le\eps\le1/16$. Let $M$ be a matrix with at most $D$ rows and at most $LD$ columns and at most $L$ nonzero entries per row. Suppose its nonzero entries are signed powers of two and its columns have absolute sums at most $2^{-16}$. Let the rows of $M$ have row rules, and let $r$ be a vector on the columns. There is a deterministic algorithm that returns a vector $\bar v$ on the columns or reports failure, with the following guarantees.
\begin{enumerate}[label=(\alph*)]
\item If a witness exists, then the algorithm returns a vector $\bar v$, and there is a row average that satisfies, for every witness,
\begin{equation*}
 \norm{M^\top\bar u-r}_\infty\le\frac{4\eps}3,\qquad
 \norm{\bar w-M\bar v}_\infty\le64\eps,\qquad
 \overline J+\eps\norm{\bar v}_1\le128\eps D .
\end{equation*}
\item Suppose the entries of $M$ are dyadic numbers with $O(h)$ bits, words have $\Omega(h)$ bits, and every entry of $r$ is given by a dyadic number with $O(h)$ bits up to an absolute error of $\eps/512$. Let $\tau\ge h$ be a bound on the number of word operations that suffice to compute $u_e(z)$ for a row $e$ and a dyadic number $z$ with $O(h)$ bits, up to an absolute error of $\eps/(1024\sqrt L)$. Then the algorithm uses only these data, and it stops within $O(DL^2h\tau/\eps)$ word operations, whether or not a witness exists. The entries of $\bar v$ have $O(h)$ bits and are integer multiples of $\eps/(256\up{\sqrt L}^2)$.
\end{enumerate}
\end{lemma}

\Cref{sec:local} proves this lemma. The algorithm never sees a witness, and it does not list the row average. Later we use only the second and the third bound in part (a). The first bound says that the averaged proposal $\bar u$ nearly has the required column sums $r$.

\subsection{The ideal change}\label{sec:ideal}

We now return to the split instance. \Cref{def:state} collects the data of one price change.

\begin{definition}[Data of one price change]\label{def:state}
Consider a split instance with parameters $N=2^h$ and $D=2^{18}k$ and with the vectors $y,P_*,g$ of \Cref{lem:pair}. Let $\gamma$ be a power of two with $N^{-10}\le\gamma\le N^8$, and let $P$ be grounded prices. Let $s=\gamma(\eta-\Bs^\top P)$ and
\begin{equation*}
 X=\pos{-s},\qquad Y=\gamma y,\qquad Z=\gamma g,\qquad a_e=\frac1{\up{1+\pos{s_e}}}\text{ for every edge }e .
\end{equation*}
Take $\kappa$ and $Q$ from \Cref{def:kappa}, and let $\alpha=2^{-16}$ and $\eps=2^{-28}/Q$. For a list of tests $S_j$ with numbers $V_j$ as in \Cref{def:tests}, let
\begin{equation*}
 r_j=\frac{(\gamma d-\Bs X)(S_j)}{V_j} .
\end{equation*}
\end{definition}

The number $r_j$ is the net inflow that the trial flow $X$ misses in the test $S_j$, divided by $V_j$. The algorithm can compute all numbers in \Cref{def:state} except $y$, $P_*$, $g$, $Y$, and $Z$. The next lemma says that the unknown ideal change has moderate size in the units given by $a$.

\begin{lemma}\label{lem:ideal}
In the setting of \Cref{def:state}, suppose $E_\gamma(s)\le D/8$. Then the following holds.
\begin{enumerate}[label=(\alph*)]
\item For every edge $e$ we have $N^{-19}\le a_e\le1/(1+\pos{s_e})\le F(s_e)$ and $1/a_e\le2(1+\pos{s_e})$.
\item Let $u_*=(Y-X)/a$ and $q_*=a\,\Bs^\top\bigl(\gamma(P_*-P)\bigr)$. Then $q_*=a(s+Y-Z)$, and $\norm{u_*}_1\le D$ and $\norm{q_*}_1\le D$.
\item For every list of tests with test matrix $M$, we have $M^\top u_*=r$.
\end{enumerate}
\end{lemma}

\begin{proof}
For part (a), $x\le\up x<2x$ for every $x>0$. This gives both inequalities that compare $a_e$ with $1+\pos{s_e}$, and $1/(1+\pos{s_e})\le F(s_e)$ holds by the definition of $F$. By \Cref{lem:range}, $\pos{s_e}\le N^{18}$, so $1/a_e\le2(1+N^{18})\le N^{19}$.

For part (b), \Cref{lem:pair} gives $\gamma\Bs^\top P_*=\gamma(\eta+y-g)=\gamma\eta+Y-Z$, and $\gamma\Bs^\top P=\gamma\eta-s$. Subtracting gives $q_*=a(s+Y-Z)$.

We bound both vectors on one edge $e$ and omit the index $e$. Write $E$ for $E_{\gamma,e}(s_e)$. By part (a) and since $X\pos s=0$,
\begin{equation*}
 \abs{u_*}\le2(1+\pos s)\abs{Y-X}=2\abs{Y-X}+2Y\pos s\le2\sqrt E+E .
\end{equation*}
The last step is \Cref{lem:error}(a). Next, $s=\pos s-X$ and $a\le1$. So
\begin{equation*}
 \abs{q_*}\le a\pos s+a\abs{Y-X}+aZ\le1+\sqrt E+ZF(s)\le1+\sqrt E+E ,
\end{equation*}
where we used $a\pos s\le1$ and $a\le F(s)$ from part (a). Since $\sqrt E\le1+E$, both numbers are at most $2+3E$. Summing over the $2k$ edges gives $\norm{u_*}_1,\norm{q_*}_1\le4k+3D/8\le D$.

For part (c), the entry of $M^\top u_*$ at a test $S_j$ is $\sum_e(\Bs^\top\ind{S_j})_e(Y-X)_e/V_j=(\Bs(Y-X))(S_j)/V_j$. This equals $r_j$ because $\Bs Y=\gamma\Bs y=\gamma d$.
\end{proof}

\subsection{The rule on one edge}\label{sec:rule}

We need a row rule for every edge. Its output $u$ should be a proposed change of flow, in units of $a$, and its output $w$ should be a proposed change of price. We obtain both from a trial flow $x$ and a trial slack $l$. Both are positive, and their product is close to one. This mimics the reciprocal relation between flow and slack in a barrier method, but only on the scale of one unit.

\begin{definition}[Edge rule]\label{def:rule}
In the setting of \Cref{def:state}, fix an edge and omit its index. Let $p=a/\sqrt Q$ and $\lambda=p^2$. For a real number $z$ let
\begin{equation*}
 t=X+az-\lambda s,\qquad \nu=\frac\lambda{p+\abs t},\qquad
 x=\frac{\pos t+\nu}{1+\lambda},\qquad l=\frac{\pos{-t}+\nu}\lambda ,
\end{equation*}
and
\begin{equation*}
 u=\frac{x-X}a,\qquad w=\frac{a(s-l+x)}Q .
\end{equation*}
\end{definition}

The condition $u+w=z$ turns into $(1+\lambda)x-\lambda l=t$. Together with $xl=1$ this would be a quadratic equation. We avoid square roots. We split $t$ into its positive and its negative part and add the small number $\nu$ to both. Then $x$ and $l$ are positive, and their product is still close to one.

\begin{lemma}\label{lem:rule}
For every real $z$, the numbers in \Cref{def:rule} satisfy $x,l>0$, $u+w=z$, $\abs u\le1+\abs z$, and $3/8\le xl\le1$. In particular, $z\mapsto(u,w)$ is a row rule.
\end{lemma}

\begin{proof}
Since $\nu>0$, both $x$ and $l$ are positive. We have $(1+\lambda)x-\lambda l=\pos t-\pos{-t}=t$ and $a^2/Q=\lambda$. So
\begin{equation*}
 u+w=\frac{x-X+\lambda(s-l+x)}a=\frac{(1+\lambda)x-\lambda l-X+\lambda s}a=\frac{t-X+\lambda s}a=z .
\end{equation*}

For the bound on $u$, observe that $\pos{X-\lambda s}=(1+\lambda)X$. Indeed, if $s<0$ then $X=-s$, and if $s\ge0$ then both sides are zero. Hence
\begin{equation*}
 (1+\lambda)\abs{x-X}=\bigl\lvert\pos t-\pos{X-\lambda s}+\nu\bigr\rvert\le\abs{t-(X-\lambda s)}+\nu\le a\abs z+a .
\end{equation*}
In the last step we used $\nu\le\lambda/p=p\le a$. Dividing by $a$ gives $\abs u\le1+\abs z$.

For the product, one of $\pos t$ and $\pos{-t}$ is zero and the other is $\abs t$. So $xl=\nu(\abs t+\nu)/(\lambda(1+\lambda))$. Let $\xi=p/(p+\abs t)$, which lies in $(0,1]$. Then $\nu=p\xi$ and $\abs t=p(1/\xi-1)$. Therefore
\begin{equation*}
 xl=\frac{p\xi\cdot p(1/\xi-1+\xi)}{\lambda(1+\lambda)}=\frac{1-\xi+\xi^2}{1+\lambda} .
\end{equation*}
The numerator lies in $[3/4,1]$, and $0<\lambda\le1$ since $a\le1\le Q$. So $3/8\le xl\le1$.
\end{proof}

If we used the trial slack and the trial flow of an edge as its new state, the scaled reduced cost would be $l-x$. The next lemma bounds the error of this state by the product that appears in \Cref{def:witness}. This is why the rule was designed in this way.

\begin{lemma}\label{lem:trial}
In the setting of \Cref{def:state}, let $u_*=(Y-X)/a$ and $q_*=a(s+Y-Z)$. Let $u,w,x,l$ be the numbers of \Cref{def:rule} for an edge $e$ and any real $z$. Then, omitting the index $e$,
\begin{equation*}
 Q(u-u_*)\Bigl(w-\frac{q_*}Q\Bigr)+xl=(x-Y)^2+Zx+Yl\ge\tfrac14E_{\gamma,e}(l-x) .
\end{equation*}
\end{lemma}

\begin{proof}
We have $u-u_*=(x-Y)/a$. By the definitions of $w$ and $q_*$, we have $w-q_*/Q=a(x-l-Y+Z)/Q$. So the first term on the left is
\begin{equation*}
 (x-Y)(x-l-Y+Z)=(x-Y)^2-xl+Yl+Zx-YZ .
\end{equation*}
Since $YZ=\gamma^2yg=0$ by \Cref{lem:pair}, the equality follows.

For the inequality, use the formula in \Cref{lem:error}(b) for the number $l-x$. Since $x,l>0$ we have $\pos{x-l}^2\le x^2$, and so
\begin{equation*}
 \pos{x-l}^2+2Y(l-x)+Y^2\le x^2-2Yx+Y^2+2Yl=(x-Y)^2+2Yl .
\end{equation*}
It remains to show $F(l-x)\le4x$. Recall $xl\ge3/8$ from \Cref{lem:rule}. If $l<x$, then $x^2>xl>1/4$, so $x>1/2$ and $F(l-x)=x-l+1\le x+1\le3x$. If $l\ge x\ge1$, then $F(l-x)\le1\le x$. If $l\ge x$ and $x<1$, then $x(1+l-x)=x(1-x)+xl\ge1/4$, so $F(l-x)=1/(1+l-x)\le4x$. Hence $E_{\gamma,e}(l-x)\le(x-Y)^2+2Yl+4Zx$, which is at most four times $(x-Y)^2+Zx+Yl$.
\end{proof}

\subsection{The new prices}\label{sec:newprice}

\Cref{alg:price} is the algorithm of \Cref{lem:price}. It moves almost all the way to the prices that the calculation suggests. The factor $1-\alpha$ keeps a small part of the old state. This leaves room for the numerical error of the calculation, as \Cref{lem:room} shows.

\begin{algorithm}[ht]
\caption{One price change}\label{alg:price}
\KwIn{A split instance with parameters $N=2^h$ and $D$, a scale $\gamma$, and grounded prices $P$.}
\KwOut{New grounded prices $P'$, or failure.}
compute $s=\gamma(\eta-\Bs^\top P)$, $X=\pos{-s}$, and $a_e=1/\up{1+\pos{s_e}}$ for every edge $e$\;
\lIf{some $a_e$ is less than $N^{-20}$}{\Return failure}
find tests $S_1,S_2,\ldots$ for the split graph and $a$ by \Cref{lem:cut}\;
compute $r_j=(\gamma d-\Bs X)(S_j)/V_j$ for every test, with $V_j$ from \Cref{def:tests}\;
run the algorithm of \Cref{lem:compare} on the test matrix $M$, on $r$, and on the edge rules of \Cref{def:rule}, with $\eps=2^{-28}/Q$ and with $256h$ in place of $h$. If it reports failure, \Return failure\;
let $\bar v$ be its output and $P'=P+\dfrac{(1-\alpha)Q}\gamma\displaystyle\sum_j\dfrac{\bar v_j}{V_j}\ind{S_j}$\;
ground $P'$ at the root and \Return it\;
\end{algorithm}

\begin{lemma}\label{lem:room}
In the setting of \Cref{def:state}, let $\delta$ be a vector on the edges with $\abs{\delta_e}\le(1+\pos{s_e})/16$ for every edge $e$. Then $E_\gamma(s+\delta)\le4E_\gamma(s)+2k$.
\end{lemma}

\begin{proof}
Fix an edge and omit its index. Write the change as $t(1+\pos s)$ with $\abs t\le1/16$. We make it in two steps, first from $s$ to $s_1=s+t\pos s$ and then from $s_1$ to $s_1+t$. For a real number $s'$ let $G(s')$ be the sum of the first two terms of the error of $s'$ on this edge in \eqref{eq:error}.

\emph{First step.} If $s\le0$, nothing changes. If $s>0$, then $s_1=(1+t)s$ is also positive, and $G(s_1)=Y^2+2Y(1+t)s\le2G(s)$. Also $F(s_1)=1/(1+(1+t)s)\le2F(s)$.

\emph{Second step.} The slope of $F$ is $-1$ for negative arguments, where $F\ge1$. For positive arguments $s'$ it is $-1/(1+s')^2$, and $F(s')=1/(1+s')$. So $\abs{F'}\le F$ everywhere, and hence $F(s_1+t)\le\exp(\abs t)F(s_1)\le2F(s_1)$. By \Cref{lem:error}(b), $G(s')=\pos{-s'}^2+2Ys'+Y^2$, so $G'(s')=2(Y-\pos{-s'})$. This derivative changes by at most $2\abs\xi$ when its argument changes by $\xi$, and its magnitude is at most $2\sqrt{G(s')}$ since $G(s')\ge(\pos{-s'}-Y)^2$. Integrating $G'$ from $s_1$ to $s_1+t$ gives
\begin{equation*}
 G(s_1+t)\le G(s_1)+2\abs t\sqrt{G(s_1)}+t^2=\bigl(\sqrt{G(s_1)}+\abs t\bigr)^2\le2G(s_1)+1 .
\end{equation*}

Together, $G$ grows to at most $4G(s)+1$ and $F$ to at most $4F(s)$. Summing $G+ZF$ over the $2k$ edges gives the claim.
\end{proof}

\begin{proof}[Proof of \Cref{lem:price}, given \Cref{lem:cut,lem:compare}]
We show that \Cref{alg:price} has the claimed properties.

\emph{The error.} We are in the setting of \Cref{def:state}. Suppose $E_\gamma(s)\le D/8$. We first check the hypotheses of the two lemmas. The split graph has $n+1+k$ vertices and $2k$ edges, so its size is at most $N$. By \Cref{lem:ideal}(a), the edge scales lie in $[N^{-19},1]$. So \Cref{lem:cut} applies. The prices $\gamma(P_*-P)$ do not depend on the random bits of this call. So with probability at least $1-1/(1024\kappa)\ge1-1/(1024h)$ there is a vector $\pi'$ with $M\pi'=a\,\Bs^\top(\gamma(P_*-P))=q_*$ and $\norm{\pi'}_1\le(Q/2)\norm{q_*}_1\le QD/2$. We assume from now on that this happens, and let $\pi=\pi'/Q$. Then $M\pi=q_*/Q$ and $\norm\pi_1\le D$.

The matrix $M$ has $2k\le D$ rows and fewer than $2(n+1+k)\le D$ columns, and each row has at most $L=2\kappa$ nonzero entries. Its columns have absolute sums at most $2^{-16}$. The number $\eps$ is a power of two and is at least $2^{-1024h}$. So $M$ and $\eps$ satisfy the hypotheses of \Cref{lem:compare} with $256h$ in place of $h$. We claim that $(u_*,\pi)$ is a witness. By \Cref{lem:ideal}, $M^\top u_*=r$ and $\norm{u_*}_1\le D$. By \Cref{lem:trial}, every row of $J(z)$ is at least $-xl/Q\ge-1/Q$. So $J(z)\ge-2k/Q\ge-16k/Q=-2^{14}\eps D$, as needed. Hence \Cref{lem:compare}(a) gives $\bar v$ and a row average with its three bounds. We use the last two.

Average \Cref{lem:trial} over the arguments of each row and sum over the rows. With the third bound of \Cref{lem:compare}(a) and $xl\le1$ we get that the sum over the edges of the averages of $E_{\gamma,e}(l-x)$ is at most
\begin{equation*}
 4\bigl(Q\overline J+2k\bigr)\le4\bigl(128Q\eps D+2k\bigr)=4\bigl(2^{-21}+2^{-17}\bigr)D\le2^{-14}D .
\end{equation*}
Every $E_{\gamma,e}$ is convex by \Cref{lem:error}(b), so $E_\gamma(\overline{l-x})\le2^{-14}D$.

Next we compute the new scaled reduced costs $s'=\gamma(\eta-\Bs^\top P')$. \Cref{alg:price} takes only a $(1-\alpha)$ fraction of the full price change. So a small part of the old state $s$ remains, and we can count the difference between $\bar w$ and $M\bar v$ as a small change of $s$, whose effect \Cref{lem:room} controls. Grounding does not change $s'$. By \Cref{def:tests}, the change of prices in \Cref{alg:price} gives $s'=s-(1-\alpha)Q\,(M\bar v)/a$. By \Cref{def:rule}, $Q\bar w/a=s-\overline{l-x}$. Hence
\begin{equation*}
 s'=s-(1-\alpha)\bigl(s-\overline{l-x}\bigr)+\frac{(1-\alpha)Q}a(\bar w-M\bar v)=(1-\alpha)\,\overline{l-x}+\alpha(s+\delta),
\end{equation*}
where $\delta$ is the vector $(1-\alpha)Q(\bar w-M\bar v)/(\alpha a)$. By the second bound of \Cref{lem:compare}(a) and \Cref{lem:ideal}(a), its entries satisfy
\begin{equation*}
 \abs\delta\le\frac{64Q\eps}{\alpha a}=\frac{2^{-6}}a\le\frac{1+\pos s}{16} .
\end{equation*}
So \Cref{lem:room} applies to $\delta$. By convexity,
\begin{equation*}
 E_\gamma(s')\le(1-\alpha)E_\gamma(\overline{l-x})+\alpha E_\gamma(s+\delta)\le2^{-14}D+2^{-16}\Bigl(\frac{4D}8+2k\Bigr)\le\frac D{32} .
\end{equation*}

\emph{Precision.} The input prices are multiples of $N^{-12}$ and at most $N^{31}$ in magnitude, and $\gamma$ and all $a_e$ and $V_j$ are powers of two. The entries of $s$ have magnitude at most $\gamma(N^6+2N^{31})\le N^{40}$, and the second line of \Cref{alg:price} ensures $N^{-20}\le a_e\le1$. So $s$, $X$, $r$, and the entries of $M$ are dyadic numbers with $O(h)$ bits, and we can use the exact values of $r$. We check that $P'$ again consists of multiples of $N^{-12}$. By \Cref{lem:compare}(b), $\bar v_j$ is a multiple of $\eps/(256\up{\sqrt{2\kappa}}^2)$, and $\up{\sqrt{2\kappa}}^2<8\kappa<2^{12}h$. Moreover $Q\eps=2^{-28}$, $\gamma\le N^8$, and $V_j\le2^{17}a(\partial S_j)\le2^{18}k\le N$. All of these numbers are powers of two. So $(1-\alpha)Q\bar v_j/(\gamma V_j)$ is a multiple of a power of two that is at least $2^{-16}\cdot2^{-28}\cdot2^{-8}\cdot2^{-12}h^{-1}\cdot N^{-9}\ge N^{-12}$. The last step holds because $h\ge128$.

\emph{Time.} The split graph has size $O(k)$. By \Cref{lem:cut}, finding the tests takes $O(kh^9)$ word operations and $O(h^3)$ random bits. Each vertex lies in $O(h)$ tests, so computing $r$, $V_j$, $M$, and the sum in the last step takes $O(kh)$ additions. An edge rule consists of a constant number of additions, multiplications, and divisions with positive divisors, applied to numbers with $O(h)$ bits. If we keep fractions, only one long division is needed. So $\tau=O(h)$ in \Cref{lem:compare}(b). With $L=2\kappa=O(h)$ and $1/\eps=2^{28}Q=O(h^5)$, the price calculation takes $O(DL^2h\tau/\eps)=O(Dh^9)$ word operations. The bounds on precision and time do not use the assumption $E_\gamma(s)\le D/8$. Indeed, \Cref{lem:rule} holds without it, so the edge rules are always row rules, and \Cref{lem:cut} and \Cref{lem:compare}(b) apply to every input that satisfies the size conditions of \Cref{lem:price}.
\end{proof}

\section{The Deterministic Price Calculation}\label{sec:local}

In this section we prove \Cref{lem:compare}. We are given a sparse matrix $M$ with row rules and a vector $r=M^\top u_*$, but we do not know $u_*$. We look for a vector $\bar v$ on the columns and an average of row proposals $u,w$ such that $M^\top\bar u\approx r$ and $\bar w\approx M\bar v$.

The plan is as follows. We give a number to every row and every column and let these numbers change with time. The rate of change at a row or column depends only on numbers nearby. It is computed by two sums over neighbors. The first sum proposes values, and the second sum measures how far the proposed values are from satisfying the two approximate equations. We need the errors to be small only on average over time, and the average error is the average rate of change. So it suffices that the numbers do not run away. A potential function shows this. The key point is that the coupling between rows and columns is skew-symmetric, so it cancels when we compare with a witness.

Two details need care. Columns of $M$ can be long, and then one change would affect many rows. In \Cref{sec:trees} we replace every column by a binary tree. Also, we cannot update all numbers all the time. In \Cref{sec:trajectory} every row or column is updated only after it has moved by a constant amount.

The following notation is used only in this section.

\begin{definition}[Setting]\label{def:setting}
In this section $h$, $N$, $D$, $L$, $\eps$, $M$, $r$, and the row rules are fixed and satisfy the hypotheses of \Cref{lem:compare}. Rows of $M$ are denoted by $i$ and columns by $j$. Let $\mu=2^{-16}$ and $H=\up{\sqrt L}$, so that $L\le H^2<4L$.
\end{definition}

\subsection{Splitting long columns}\label{sec:trees}

We replace each column by a tree that is built as in Huffman's algorithm~\cite{Huffman1952}. The masses are the squares of the entries. This choice makes a large entry sit close to the root.

\begin{definition}[Column trees]\label{def:tree}
For each nonzero column $j$ of $M$ build a rooted binary tree as follows. There is one leaf for each nonzero entry $M_{ij}$, of mass $M_{ij}^2$. Repeatedly take two nodes of least mass among the nodes without a parent, and give them a common parent whose mass is the sum of the two masses. Stop when only one node without a parent is left. For a node $x$ let $p_x$ be the least power of two whose square is at least the mass of $x$. We write $(i,j)\preceq x$ if the leaf of $M_{ij}$ lies in the subtree of $x$, which includes $x$ itself.
\end{definition}

\begin{lemma}\label{lem:tree}
Consider the tree of a nonzero column $j$.
\begin{enumerate}[label=(\alph*)]
\item If $x$ is the leaf of $M_{ij}$, then $p_x=\abs{M_{ij}}$. If $x$ is the root, then $p_x\le\mu$.
\item For every nonzero entry $M_{ij}$ we have $\sum_{x:(i,j)\preceq x}\abs{M_{ij}}/p_x<7$.
\item The sum of $p_x$ over all nodes of the tree is at most $28\sum_i\abs{M_{ij}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For part (a), $\abs{M_{ij}}$ is a power of two whose square is the mass of the leaf. The mass of the root is $\sum_iM_{ij}^2\le(\sum_i\abs{M_{ij}})^2\le\mu^2$, and $\mu$ is a power of two.

For part (b), we first show that the parent of the parent of a node $x$ has at least twice the mass of $x$. Let $x$ and $x'$ be merged into $x_1$, and let later $x_1$ and $x_1'$ be merged into $x_2$. When $x$ and $x'$ are merged, every other node without a parent has at least the mass of $x$, because the two least masses are taken. Merging only creates nodes that are heavier than their children. So $x_1'$ also has at least the mass of $x$. The mass of $x_2$ is the mass of $x_1$ plus the mass of $x_1'$, which is at least twice the mass of $x$.

Hence the ancestor of the leaf of $M_{ij}$ that is $a$ steps above it has mass at least $2^{\lfloor a/2\rfloor}M_{ij}^2$, and its number $p$ is at least $2^{\lfloor a/2\rfloor/2}\abs{M_{ij}}$. Every value of $\lfloor a/2\rfloor$ occurs at most twice. The sum in (b) is therefore at most $2\sum_{q\ge0}2^{-q/2}=2/(1-2^{-1/2})<7$.

For part (c), $p_x^2$ is at most four times the mass of $x$. So $p_x\le4\sum_{i:(i,j)\preceq x}M_{ij}^2/p_x$. Summing over $x$, exchanging the sums, and using part (b) gives
\begin{equation*}
 \sum_xp_x\le4\sum_i\abs{M_{ij}}\sum_{x:(i,j)\preceq x}\frac{\abs{M_{ij}}}{p_x}\le28\sum_i\abs{M_{ij}} .\qedhere
\end{equation*}
\end{proof}

The enlarged matrix has a row and a column for every tree node. The equation of a node's column adds up what comes from its children, so that the sum $\sum_iM_{ij}y_i$ is collected from the leaves to the root. The equation of a node's row copies the value of its parent, so that $\pi_j$ is passed from the root to the leaves. The numbers $p_x$ and the factors $16$ keep the norm of the matrix small.

\begin{definition}[Enlarged matrix]\label{def:enlarged}
The matrix $A$ has one row for every row of $M$, called an \emph{input}, and one row for every tree node. It has one column for every column of $M$, called an \emph{output}, and one column for every tree node. Its nonzero entries are
\begin{align*}
 A_{i,x}&=\frac{\sign(M_{ij})}{16H}&&\text{if $x$ is the leaf of }M_{ij},&
 A_{x,x}&=-\frac1{16}&&\text{for every node }x,\\
 A_{x,x'}&=\frac{p_x}{16p_{x'}}&&\text{if $x'$ is the parent of }x,&
 A_{x,j}&=p_x&&\text{if $x$ is the root of the tree of }j.
\end{align*}
The rows and columns of $A$ together are called \emph{positions}.
\end{definition}

\begin{definition}[Extension]\label{def:extension}
For vectors $y$ on the rows and $\pi$ on the columns of $M$, let $\hat y$ be the vector on the rows of $A$ and $\hat\pi$ the vector on the columns of $A$ with
\begin{equation*}
 \hat y_i=Hy_i,\qquad\hat\pi_j=H^2\pi_j,\qquad
 \hat y_x=\frac1{p_x}\sum_{i:(i,j)\preceq x}M_{ij}y_i,\qquad\hat\pi_x=16H^2p_x\pi_j
\end{equation*}
for every node $x$ of the tree of a column $j$.
\end{definition}

The next lemma says that $A$ behaves like $M$ on extended vectors, while it has bounded norm and short columns.

\begin{lemma}\label{lem:extend}
The following holds.
\begin{enumerate}[label=(\alph*)]
\item There are at most $6H^2D$ positions. Every column of $A$ has at most three nonzero entries, every input has at most $L$, and every other row has at most two.
\item The Euclidean operator norm of $A$ is at most $1/4$.
\item For all $y$ and $\pi$, the vector $A^\top\hat y$ equals $M^\top y$ on the outputs and is zero on all other columns. The vector $A\hat\pi$ equals $HM\pi$ on the inputs and is zero on all other rows.
\item For all $y$ and $\pi$ we have $\norm{\hat y}_1\le8H^2\norm y_1$ and $\norm{\hat\pi}_1\le\frac{17}{16}H^2\norm\pi_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) There are at most $D$ inputs and $LD$ outputs. The trees have at most $LD$ leaves in total, so they have fewer than $2LD$ nodes, and every node gives a row and a column. The number of positions is at most $D+5LD\le6H^2D$. The column of a node has the diagonal entry and either two entries from its children or one entry from an input. The column of an output has at most one entry. An input has one entry for every nonzero entry of its row in $M$. The row of a node has the diagonal entry and one entry for its parent or its output.

(b) The rows of the inputs have disjoint supports, because every leaf belongs to one row of $M$. Each of these rows has Euclidean norm at most $\sqrt L/(16H)\le1/16$. So this part of $A$ has norm at most $1/16$. In the remaining part every entry is at most $1/16$ in magnitude, since $p_x\le p_{x'}$ for a parent $x'$ and since roots have $p_x\le\mu$ by \Cref{lem:tree}(a). It has at most two entries per row and at most three per column. By the Cauchy--Schwarz inequality its norm is at most $\sqrt{2\cdot3}/16\le3/16$. The two bounds add up to $1/4$.

(c) Consider the column of a node $x$ in the tree of $j$. If $x$ is the leaf of $M_{ij}$, then $p_x=\abs{M_{ij}}$ by \Cref{lem:tree}(a), so $\hat y_x=\sign(M_{ij})y_i$. The two terms $\sign(M_{ij})\hat y_i/(16H)$ and $-\hat y_x/16$ cancel. If $x$ has children $x_1$ and $x_2$, then
\begin{equation*}
 -\frac{\hat y_x}{16}+\frac{p_{x_1}\hat y_{x_1}}{16p_x}+\frac{p_{x_2}\hat y_{x_2}}{16p_x}=0,
\end{equation*}
because the leaves below $x$ are the leaves below $x_1$ and those below $x_2$. At the output $j$ the sum is $p_x\hat y_x=\sum_iM_{ij}y_i$ for the root $x$. If column $j$ of $M$ is zero, both sides are zero.

For $A\hat\pi$, the sum at an input $i$ is $\sum_j\sign(M_{ij})\cdot16H^2\abs{M_{ij}}\pi_j/(16H)=H(M\pi)_i$. At a node $x$ with parent $x'$ the sum is $-H^2p_x\pi_j+p_xH^2\pi_j=0$. At a root $x$ it is $-H^2p_x\pi_j+p_xH^2\pi_j=0$.

(d) By \Cref{lem:tree}(b) and since a row of $M$ has at most $L$ nonzero entries, $\norm{\hat y}_1\le H\norm y_1+7L\norm y_1\le8H^2\norm y_1$. By \Cref{lem:tree}(c) and since columns of $M$ have absolute sum at most $\mu$, $\norm{\hat\pi}_1\le H^2\norm\pi_1(1+16\cdot28\mu)\le\frac{17}{16}H^2\norm\pi_1$.
\end{proof}

\subsection{Two sums over neighbors}\label{sec:tworule}

We store one real number for each position and call it the \emph{display} of the position. The displays form a vector $\nu$ with a part on the rows of $A$ and a part on the columns of $A$.

\begin{definition}[Local rule]\label{def:local}
For a vector on the positions, the superscripts $\mathrm R$ and $\mathrm C$ denote its parts on the rows and on the columns of $A$. For a vector $\nu$ on the positions let
\begin{equation*}
 \mathcal S=\begin{pmatrix}0&A\\-A^\top&0\end{pmatrix}\qquad\text{and}\qquad\mathcal L(\nu)=\mathcal S\nu+\hat r,
\end{equation*}
where $\hat r$ equals $r$ on the outputs and is zero on all other positions. The \emph{proposals} are vectors $U$ and $W$ on the positions with $U+W=\nu+\mathcal L(\nu)$. At an input $i$ let $z_i=(\nu+\mathcal L(\nu))_i/H$ and take $U_i=Hu_i(z_i)$ and $W_i=Hw_i(z_i)$ by the row rule. At all other positions take $W=0$. The \emph{ideal rates} are $F=\mathcal L(U)-W$.
\end{definition}

So $U$ and $W$ need one sum over the neighbors of each position in $A$, and $F$ needs a second one. The next two lemmas explain why these rates are useful. The first one says that $F$ contains exactly the two errors that we want to make small.

\begin{lemma}\label{lem:residuals}
Let $\nu$ be a vector on the positions with $z,U,F$ as in \Cref{def:local}, let $u=u(z)$ and $w=w(z)$, and let $v^*_j=U_j/H^2$ for every output $j$. For all vectors $y$ and $\pi$ on the rows and columns of $M$, with extensions $\hat y,\hat\pi$,
\begin{equation*}
 \hat\pi^\top F^{\mathrm C}=H^2\pi^\top(r-M^\top u)\qquad\text{and}\qquad\hat y^\top F^{\mathrm R}=H^2y^\top(Mv^*-w) .
\end{equation*}
\end{lemma}

\begin{proof}
On columns, $W=0$ and $F^{\mathrm C}=-A^\top U^{\mathrm R}+\hat r^{\mathrm C}$. By \Cref{lem:extend}(c), $\hat\pi^\top F^{\mathrm C}=-(A\hat\pi)^\top U^{\mathrm R}+\hat\pi^\top\hat r^{\mathrm C}=-H(M\pi)^\top(Hu)+H^2\pi^\top r$. On rows, $F^{\mathrm R}=AU^{\mathrm C}-W^{\mathrm R}$. By \Cref{lem:extend}(c), $\hat y^\top F^{\mathrm R}=(A^\top\hat y)^\top U^{\mathrm C}-\hat y^\top W^{\mathrm R}=(M^\top y)^\top(H^2v^*)-H^2y^\top w$.
\end{proof}

The second lemma says that moving along $F$ brings the displays closer to an extended witness, up to the term $J$. It also shows why we evaluate the sums twice. The second evaluation, at the proposals $U$, produces the extra term $\frac12\norm F_2^2$. This term later pays for the errors of rarely updated displays and for the number of updates.

\begin{lemma}\label{lem:key}
Let $(u_*,\pi)$ be a witness, and let $\zeta=(\hat u_*,\hat\pi)$ be the vector on the positions formed by the two extensions. Then $\norm\zeta_1\le18H^2D$. For every vector $\nu$ on the positions, with $z$ and $F$ from \Cref{def:local},
\begin{equation*}
 (\zeta-\nu)^\top F\ge H^2J(z)+\tfrac12\norm F_2^2 .
\end{equation*}
\end{lemma}

\begin{proof}
The norm bound follows from \Cref{lem:extend}(d), since $\norm{u_*}_1\le2D$ and $\norm\pi_1\le D$ by \Cref{def:witness}.

Let $\Delta=U-\nu$. The matrix $\mathcal S$ is skew-symmetric, so $x^\top\mathcal Sx=0$ for every vector $x$. Its norm is the norm of $A$, which is at most $1/4$ by \Cref{lem:extend}(b). From $U+W=\nu+\mathcal L(\nu)$ we get $\Delta=\mathcal L(\nu)-W$. So $F=\mathcal L(\nu)+\mathcal S\Delta-W=\Delta+\mathcal S\Delta$. It follows that $\Delta^\top F=\norm\Delta_2^2$ and $\norm F_2^2=\norm\Delta_2^2+\norm{\mathcal S\Delta}_2^2\le2\norm\Delta_2^2$.

Next we compute $\mathcal L(\zeta)$. By \Cref{lem:extend}(c), its row part is $A\hat\pi$, which equals $HM\pi$ on the inputs and is zero elsewhere. Its column part is $-A^\top\hat u_*+\hat r^{\mathrm C}$, which is zero because $M^\top u_*=r$. Since $\mathcal L(U)-\mathcal L(\zeta)=\mathcal S(U-\zeta)$ is orthogonal to $U-\zeta$,
\begin{equation*}
 (\zeta-U)^\top F=(\zeta-U)^\top(\mathcal L(U)-W)=(\zeta-U)^\top(\mathcal L(\zeta)-W)=(U-\zeta)^\top(W-\mathcal L(\zeta)) .
\end{equation*}
Outside the inputs $W-\mathcal L(\zeta)$ is zero. At an input $i$ the two factors are $H(u_i-u_{*,i})$ and $H(w_i-(M\pi)_i)$. So the product is $H^2J(z)$. Adding $\Delta^\top F$ gives $(\zeta-\nu)^\top F=H^2J(z)+\norm\Delta_2^2\ge H^2J(z)+\frac12\norm F_2^2$.
\end{proof}

\subsection{The trajectory}\label{sec:trajectory}

Now we let the displays change with time. If we moved $\nu$ itself with rate $F$, a comparison with $\zeta$ would involve the Euclidean norm of $\zeta$, which can be much larger than we can afford. We only control $\norm\zeta_1$. For this reason each position has a \emph{memory} that moves with rate $F$, and the display is about exponential in the memory. This is the same idea as in the multiplicative weights method~\cite{AHK2012}, applied to signed numbers.

\begin{definition}[Parameters and display function]\label{def:display}
Let
\begin{equation*}
 \ell=256h,\qquad R=2^\ell,\qquad\rho=\frac\eps{256},\qquad T=\up{1024\,\ell/\eps} .
\end{equation*}
The \emph{display function} $\beta$ is the odd function with $\beta(x)=\min\{R,\,2^{\lfloor x\rfloor}(1+x-\lfloor x\rfloor)-1\}$ for $x\ge0$. Its integral is $\Phi(x)=\int_0^x\beta(\xi)\,d\xi$.
\end{definition}

The function $\beta$ is a piecewise linear version of $2^x-1$, capped at $R$. It maps dyadic numbers to dyadic numbers.

\begin{lemma}\label{lem:display}
The function $\beta$ is continuous and nondecreasing, $\abs\beta\le R$, and $\abs{\beta(x)}\ge R-1$ for $\abs x\ge\ell$. If $\abs{x-\omega}\le1$, then $1+\abs{\beta(x)}\le2(1+\abs{\beta(\omega)})$, and every slope of $\beta$ between $\omega$ and $x$ is at most $2(1+\abs{\beta(\omega)})$.
\end{lemma}

\begin{proof}
Let $\psi(x)=2^{\lfloor x\rfloor}(1+x-\lfloor x\rfloor)$ for $x\ge0$. This function is continuous and increasing with $\psi(x+1)=2\psi(x)$, and its slope at $x$ is $2^{\lfloor x\rfloor}\le\psi(x)$. This gives the first sentence, since $\psi(\ell)=R$.

Let $\abs{x-\omega}\le1$. If $x$ and $\omega$ have the same sign, then $\abs x\le\abs\omega+1$, so $\psi(\abs x)\le2\psi(\abs\omega)$. The cap keeps this relation, since $1+\abs{\beta(x)}=\min(R+1,\psi(\abs x))$. If they have different signs, then $\abs x\le1$ and $1+\abs{\beta(x)}\le2$. The slope of $\beta$ at $x$ is at most $\psi(\abs x)=1+\abs{\beta(x)}$ below the cap and zero above it. So the bound on the slopes follows from the first bound.
\end{proof}

The process below runs over the time interval $[0,T]$. It uses rounded values, and it adds a small pull toward zero to the rates. The pull is what makes $\norm{\bar v}_1$ small.

\begin{definition}[Rounded rates]\label{def:rounded}
Let $\nu$ be a vector of displays, and let $z$ and $U,W,F$ be as in \Cref{def:local}. Let $\tilde r$ be a vector of multiples of $\rho$ with $\norm{\tilde r-\hat r}_\infty\le\rho$ that is zero wherever $\hat r$ is zero by definition, that is, on all positions other than the outputs. At each input $i$ let $\tilde U_i$ be a multiple of $\rho$ with $\abs{\tilde U_i-U_i}\le\rho$, and let $\tilde W_i=Hz_i-\tilde U_i$. At all other positions let $\tilde U=\nu+\mathcal S\nu+\tilde r$ and $\tilde W=0$. The \emph{memory rates} are
\begin{equation*}
 \varrho=\bigl(\mathcal S\tilde U+\tilde r-\tilde W,\text{ rounded to nearest multiples of }\rho\bigr)-\tfrac{65}{64}\,\eps\sign(\nu),
\end{equation*}
where $\sign(0)=0$.
\end{definition}

\begin{lemma}\label{lem:pull}
For every $\nu$ we have $\nu^\top(\varrho-F)\le-\eps\norm\nu_1$ and $\norm{\varrho-F}_\infty\le\frac{33}{32}\eps$. Also $\norm\varrho_2^2\le2\norm F_2^2+32\eps^2H^2D$. If $\norm\nu_\infty\le R$ and $\norm r_\infty\le2D$, then $\norm\varrho_\infty<R^2$.
\end{lemma}

\begin{proof}
The vectors $\tilde U$ and $U$ differ only on inputs and outputs, and by at most $\rho$ there. The vectors $\tilde W$ and $W$ differ only on inputs, and by at most $\rho$. In \Cref{def:enlarged}, an input or an output is joined only to nodes. So the sum $\mathcal S\tilde U$ at an input or output is exact, and there only $\tilde W$ or $\tilde r$ contributes an error, of at most $\rho$. The sum at a node contains at most one inexact entry of $\tilde U$, with a coefficient of magnitude at most $1/16$. With the final rounding, every rate before the pull differs from $F$ by at most $4\rho=\eps/64$. The pull is $65\eps/64$ toward zero. So $\nu_i(\varrho_i-F_i)\le\abs{\nu_i}(\eps/64-65\eps/64)=-\eps\abs{\nu_i}$, and $\abs{\varrho_i-F_i}\le66\eps/64$. By \Cref{lem:extend}(a) there are at most $6H^2D$ positions. So $\norm\varrho_2^2\le2\norm F_2^2+2\cdot6H^2D(\frac{33}{32}\eps)^2\le2\norm F_2^2+32\eps^2H^2D$.

For the last claim, a row of $\mathcal S$ has absolute sum at most $\max(L/(16H),3/16)\le H$. So $\abs{\nu+\mathcal L(\nu)}\le(1+H)R+2D\le3HR$. By the bound $\abs u\le1+\abs z$ for row rules, $\abs{U}\le H+3HR\le4HR$ and $\abs W\le7HR$. Then $\abs F\le H\cdot4HR+2D+7HR\le12H^2R$, and $12H^2R+2\eps<R^2$ because $H^2<4L\le4N$ and $R=N^{256}$.
\end{proof}

\begin{definition}[Trajectory]\label{def:trajectory}
In this definition and from now on, $i$ can be any position, unless we call it an input or a row of $M$. Every position $i$ has a memory $m_i(t)$, a \emph{saved value} $\omega_i$, and the display $\nu_i=\beta(\omega_i)$. All memories and saved values are zero at time $0$. At any time the memories move with the rates $\varrho$ of \Cref{def:rounded} for the current displays. Times at which something is saved are multiples of $R^{-4}$. If position $i$ was last saved at time $t_i$, or if $t_i=0$ and it was never saved, then it is saved again at the first multiple $t>t_i$ of $R^{-4}$ with
\begin{equation*}
 \abs{m_i(t)-\omega_i}\ge\frac1{256}\qquad\text{or}\qquad(t-t_i)(1+\abs{\nu_i})\ge\frac1{256} .
\end{equation*}
Saving means that $\omega_i$ is set to $m_i(t)$ and the display is updated. The process stops at time $T$. The save times of $i$ cut $[0,T]$ into the \emph{save intervals} of $i$. We write $z(t)$ and $F(t)$ for the vectors $z$ and $F$ of \Cref{def:local} that belong to the displays $\nu(t)$ at time $t$.
\end{definition}

\begin{lemma}\label{lem:interval}
Suppose $\norm r_\infty\le2D$. Let $i$ be a position. Consider a time interval in $[0,T]$ that starts at time $0$ or at a save of $i$, and that ends at a multiple of $R^{-4}$ no later than the next save of $i$, if there is one. Let $\omega$ and $\nu_i=\beta(\omega)$ be the saved value and the display of $i$ during this interval, and let $x=\int\varrho_i\,dt$ be the change of its memory during the interval. Then
\begin{equation*}
 \Phi(\omega+x)-\Phi(\omega)\le\int\Bigl(\nu_i\varrho_i+\frac{\varrho_i^2}{32}\Bigr)dt .
\end{equation*}
\end{lemma}

\begin{proof}
If the interval has length zero, both sides are zero. Otherwise neither condition for saving holds one tick of length $R^{-4}$ before the end of the interval. During one tick the memory moves by less than $R^2\cdot R^{-4}$ by \Cref{lem:pull}. So $\abs x\le1/256+R^{-2}\le1/128$, and the length of the interval times $1+\abs{\nu_i}$ is at most $1/256+(1+R)R^{-4}\le1/128$.

The derivative of $\Phi$ is $\beta$, and by \Cref{lem:display} the slope of $\beta$ between $\omega$ and $\omega+x$ is at most $2(1+\abs{\nu_i})$. So $\Phi(\omega+x)-\Phi(\omega)\le\nu_ix+(1+\abs{\nu_i})x^2$. By the Cauchy--Schwarz inequality, $x^2$ is at most the length of the interval times $\int\varrho_i^2\,dt$. Hence $(1+\abs{\nu_i})x^2\le\frac1{128}\int\varrho_i^2\,dt$.
\end{proof}

\subsection{The potential argument}\label{sec:potential}

We now add up the bounds for all positions and all intervals.

\begin{proposition}\label{prop:area}
Let $(u_*,\pi)$ be a witness, and let $J(t)=J(z(t))$ be the number of \Cref{def:witness} for this witness. For every multiple $t_0\in[0,T]$ of $R^{-4}$, the trajectory of \Cref{def:trajectory} satisfies
\begin{equation*}
 \frac R2\pos{\norm{m(t_0)}_\infty-\ell}+\int_0^{t_0}\Bigl(H^2J(t)+\eps\norm{\nu(t)}_1+\frac14\norm{F(t)}_2^2\Bigr)dt\le20(\ell+\eps T)H^2D .
\end{equation*}
\end{proposition}

\begin{proof}
A witness implies $\norm r_\infty=\norm{M^\top u_*}_\infty\le2D\mu\le D/2$. So \Cref{lem:pull,lem:interval} apply. For every position, the saves before time $t_0$ cut $[0,t_0]$ into intervals as in \Cref{lem:interval}. Let $m=m(t_0)$, and let $\zeta$ be the vector of \Cref{lem:key}.

\emph{Lower bound.} The function $\Phi$ is nonnegative, and its slope has magnitude at least $R-1$ outside $[-\ell,\ell]$. So $\Phi(m_i)\ge(R-1)\pos{\abs{m_i}-\ell}$. Also $\zeta_im_i\le\abs{\zeta_i}(\ell+\pos{\abs{m_i}-\ell})$. We have $\norm\zeta_1\le18H^2D\le72N^2<R/4$. Therefore
\begin{equation*}
 \sum_i\Phi(m_i)-\zeta^\top m\ge\sum_i(R-1-\abs{\zeta_i})\pos{\abs{m_i}-\ell}-\ell\norm\zeta_1\ge\frac R2\pos{\norm m_\infty-\ell}-\ell\norm\zeta_1 .
\end{equation*}

\emph{Upper bound.} All memories start at zero and $\Phi(0)=0$. Summing \Cref{lem:interval} over all positions and all these intervals and using $\zeta^\top m=\int\zeta^\top\varrho\,dt$ gives
\begin{equation*}
 \sum_i\Phi(m_i)-\zeta^\top m\le\int_0^{t_0}\Bigl((\nu-\zeta)^\top\varrho+\frac{\norm\varrho_2^2}{32}\Bigr)dt .
\end{equation*}
We bound the integrand. By \Cref{lem:key,lem:pull},
\begin{align*}
 (\nu-\zeta)^\top\varrho&=(\nu-\zeta)^\top F+\nu^\top(\varrho-F)-\zeta^\top(\varrho-F)\\
 &\le-H^2J-\tfrac12\norm F_2^2-\eps\norm\nu_1+\tfrac{33}{32}\eps\norm\zeta_1 .
\end{align*}
By \Cref{lem:pull}, the last term in the integral is at most $\frac1{16}\norm F_2^2+\eps^2H^2D$.

Combining the lower and the upper bound and moving terms to the left, we get that the left side of the proposition is at most $(\ell+\frac{33}{32}\eps T)\norm\zeta_1+\eps^2H^2DT$. Since $\norm\zeta_1\le18H^2D$ and $\eps\le1/16$, this is at most $20(\ell+\eps T)H^2D$.
\end{proof}

\begin{corollary}\label{cor:area}
Suppose there is a witness, and consider the trajectory of \Cref{def:trajectory}. Then $\norm{m(t_0)}_\infty\le\ell+1$ for every multiple $t_0\in[0,T]$ of $R^{-4}$. Moreover, for every witness and with $J(t)$ as in \Cref{prop:area},
\begin{equation*}
 \int_0^T\bigl(H^2J+\eps\norm\nu_1\bigr)dt\le21\eps H^2DT\qquad\text{and}\qquad
 \int_0^T\Bigl(\eps\norm\nu_1+\frac14\norm F_2^2\Bigr)dt\le2^{15}\eps H^2DT .
\end{equation*}
\end{corollary}

\begin{proof}
Since $T\ge1024\ell/\eps$, we have $\ell\le\eps T/1024$. So the right side in \Cref{prop:area} is at most $21\eps H^2DT$. With $t_0=T$ this gives the first integral bound, because the other terms on the left are nonnegative. By \Cref{def:witness}, $J\ge-2^{14}\eps D$ at all times. So in \Cref{prop:area} we may drop $J$ if we add $2^{14}\eps H^2DT$ to the right side. This gives the second integral bound. It also gives $\frac R2\pos{\norm{m(t_0)}_\infty-\ell}\le2^{15}\eps H^2DT$. Since $\eps T\le2^{11}\ell$, $H^2\le4N$, $D\le N$, and $\ell=256h$, the right side is less than $R/2$. So $\norm{m(t_0)}_\infty\le\ell+1$.
\end{proof}

\subsection{The output and its accuracy}\label{sec:accuracy}

\begin{definition}[Output]\label{def:output}
Let $\bar\nu=\frac1T\int_0^T\nu\,dt$ be the averaged displays. For every output $j$, round $(\bar\nu+\mathcal S\bar\nu+\tilde r)_j$ to a nearest multiple of $\rho$ and divide by $H^2$. The result is $\bar v_j$. The \emph{row average} of the trajectory gives to each row $i$ of $M$ the finitely many values that $z_i$ takes during $[0,T]$, each with the fraction of time during which it is taken.
\end{definition}

\begin{proof}[Proof of \Cref{lem:compare}(a)]
Suppose there is a witness. Bars denote averages over $[0,T]$, which agree with the row average of \Cref{def:output}. The vector $v^*$ of \Cref{lem:residuals} is an affine function of $\nu$, so its average is $(\bar\nu+\mathcal L(\bar\nu))_j/H^2$ at $j$. Using $\tilde r$ instead of $r$ changes this by at most $\rho$ before the division, and rounding changes it by at most $\rho/2$. So $\norm{\bar v-\overline{v^*}}_\infty\le2\rho/H^2$.

\emph{Third bound.} The entry of $\mathcal S\bar\nu$ at an output $j$ is $-p_x\bar\nu_x$ for the row of the root $x$ of its tree, and $p_x\le1$. Different outputs use different roots. So
\begin{equation*}
 H^2\norm{\bar v}_1\le\norm{\bar\nu}_1+\norm r_1+2\rho LD\le\overline{\norm\nu_1}+H^2D .
\end{equation*}
Here we used that there are at most $LD$ outputs and that $\norm r_1=\norm{M^\top u_*}_1\le2D\cdot L\mu$. Together with the first bound of \Cref{cor:area}, $H^2(\overline J+\eps\norm{\bar v}_1)\le21\eps H^2D+\eps H^2D$. So $\overline J+\eps\norm{\bar v}_1\le22\eps D\le128\eps D$ for every witness.

\emph{The mean rates.} Since $\int_0^T\varrho\,dt=m(T)$, \Cref{cor:area,lem:pull} give
\begin{equation*}
 \norm{\overline F}_\infty\le\frac{\norm{m(T)}_\infty}T+\frac{33}{32}\eps\le\frac{\ell+1}T+\frac{33}{32}\eps\le\frac{17}{16}\eps .
\end{equation*}

\emph{First bound.} Apply the first identity of \Cref{lem:residuals} with $\pi$ equal to the unit vector of a column $j$. By \Cref{lem:extend}(d), $\norm{\hat\pi}_1\le\frac{17}{16}H^2$. Averaging over time gives $H^2\abs{(r-M^\top\bar u)_j}\le\norm{\hat\pi}_1\norm{\overline F}_\infty\le(\frac{17}{16})^2\eps H^2\le\frac43\eps H^2$.

\emph{Second bound.} Apply the second identity with $y$ equal to the unit vector of a row $i$. By \Cref{lem:extend}(d), $\norm{\hat y}_1\le8H^2$. So $\abs{(M\overline{v^*}-\bar w)_i}\le8\cdot\frac{17}{16}\eps$. Replacing $\overline{v^*}$ by $\bar v$ changes $(M\overline{v^*})_i$ by at most $L\mu\cdot2\rho/H^2\le2\rho$. The total is at most $64\eps$.
\end{proof}

\subsection{Running time}\label{sec:saves}

It remains to simulate the trajectory. Between two saves all rates are constant, so it suffices to process the saves in order of time. \Cref{alg:numeric} does this with a heap.

\begin{algorithm}[ht]
\caption{Deterministic price calculation}\label{alg:numeric}
\KwIn{$M$, $r$, row rules, and $\eps$ as in \Cref{lem:compare}.}
\KwOut{The vector $\bar v$ of \Cref{def:output}, or failure.}
compute $\tilde r$ (\Cref{def:rounded}), and \Return failure if $\norm{\tilde r}_\infty>D$\;
build the column trees and the matrix $A$ (\Cref{def:tree,def:enlarged})\;
set all memories and saved values to zero and compute $\nu+\mathcal S\nu+\tilde r$, $\tilde U$, $\tilde W$, $\mathcal S\tilde U+\tilde r-\tilde W$, and $\varrho$ (\Cref{def:rounded})\;
put the next save time of every position into a heap, assuming that its rate stays constant\;
\While{the least time $t$ in the heap is less than $T$}{
 let $I$ be the set of all positions with save time $t$\;
 bring the memories of all positions within distance two of $I$ in $A$ up to time $t$ with their old rates\;
 \lIf{one of these memories exceeds $\ell+1$ in magnitude, or more than $2^{24}H^2DT$ saves were made}{\Return failure}
 save all positions in $I$ and add the finished parts of $\int\nu\,dt$\;
 update $\nu+\mathcal S\nu+\tilde r$ at $I$ and at the neighbors of $I$ in $A$, then $\tilde U,\tilde W$ where their arguments changed, then $\mathcal S\tilde U+\tilde r-\tilde W$ at these positions and at their neighbors in $A$, then $\varrho$\;
 recompute the save times of $I$ and of all positions whose rate changed\;
}
close all integrals at time $T$ and \Return $\bar v$\;
\end{algorithm}

\begin{proof}[Proof of \Cref{lem:compare}(b)]
\emph{Number of saves.} First suppose that there is a witness. Every save before time $T$ ends a save interval of its position $i$ in which one of the two conditions of \Cref{def:trajectory} was met. So $\int(1+\abs{\nu_i}+\abs{\varrho_i})\,dt\ge1/256$ over this interval. We use $\abs{\varrho_i}\le1+\varrho_i^2$ and sum over all positions and intervals. The number of saves is at most
\begin{equation*}
 256\int_0^T\bigl(2\cdot6H^2D+\norm\nu_1+\norm\varrho_2^2\bigr)dt\le256\,\bigl(12+2^{15}+2^{14}+1\bigr)H^2DT\le2^{24}H^2DT .
\end{equation*}
Here $\int\norm\nu_1dt\le2^{15}H^2DT$ by \Cref{cor:area}, and $\norm\varrho_2^2\le2\norm F_2^2+32\eps^2H^2D$ by \Cref{lem:pull}, where $\int\norm F_2^2dt\le2^{17}\eps H^2DT$ by \Cref{cor:area}. We also used $\eps\le1/16$. The algorithm reports failure when the number of saves exceeds this bound or when a memory exceeds $\ell+1$ in magnitude. By \Cref{cor:area} neither happens if a witness exists. So the algorithm then follows the trajectory to its end and returns $\bar v$. In every case it processes at most $2^{24}H^2DT$ saves plus those of the last step.

\emph{Work per save.} Consider the bipartite graph whose vertices are the positions and whose edges are the nonzero entries of $A$. By \Cref{lem:extend}(a), every column has degree at most three and every row has degree at most $L+1$. So from any position there are only $O(L)$ walks of length at most two. A new display changes the first sum at its position and its neighbors. The changed proposals change the second sum at distance at most two. So each save causes $O(L)$ changes of sums, evaluations of row rules, changes of rates, and changes of save times. If several positions are saved at the same time, the number of changes is at most the sum of these bounds.

An evaluation of a row rule takes $O(\tau)$ word operations. Indeed, $H<2\sqrt L$, so an error of $\eps/(1024\sqrt L)$ in $u_i(z_i)$ causes an error of at most $\rho/2$ in $Hu_i(z_i)$, and rounding to a multiple of $\rho$ adds at most $\rho/2$. The next save time of a position with display $\nu_i$ is the smaller of two times. The first is $t_i$ plus $1/(256(1+\abs{\nu_i}))$. The second is the time at which $m_i-\omega_i$ reaches $\sign(\varrho_i)/256$ at the current rate, if $\varrho_i\ne0$. Both are rounded up to the time grid, and each needs one division, which takes $O(h)$ word operations. For this the algorithm stores with each memory the last time at which it was updated. If the rate of a position outside $I$ changes at time $t$, then its old save time was later than $t$. So neither condition is met at time $t$, and its new save time is again later than $t$. A heap operation needs $O(\log(H^2D))=O(h)$ comparisons. So one save takes $O(L\tau)$ word operations, since $\tau\ge h$. In total this is
\begin{equation*}
 O(H^2DT\cdot L\tau)=O\Bigl(LD\cdot\frac h\eps\cdot L\tau\Bigr)=O\Bigl(\frac{DL^2h\tau}\eps\Bigr) .
\end{equation*}

\emph{Size of numbers.} The rates $\varrho$ are multiples of $\rho$ and the times are multiples of $R^{-4}$. So memories and saved values are multiples of $\rho R^{-4}$. By \Cref{def:display}, displays are multiples of $\rho R^{-4}$ too. Displays are at most $R$ in magnitude, and times are at most $T$. The entries of $A$ are signed powers of two with exponents of magnitude $O(h)$, since the entries of $M$ have $O(h)$ bits. So all sums, and all arguments $z_i$, are dyadic numbers with $O(h)$ bits. The algorithm compares a memory with $\ell+1$ before it computes the power of two for a new display.

\emph{Start and end.} If $r$ is given up to an error of $\eps/512=\rho/2$, then rounding to nearest multiples of $\rho$ gives a valid $\tilde r$. If a witness exists, then $\norm{\tilde r}_\infty\le D/2+\rho\le D$, so the first line does not report failure. If the algorithm passes the first line, then $\norm r_\infty\le2D$, as needed for the size bounds of \Cref{lem:pull}. The column trees have $O(LD)$ nodes. We build them with heaps, using exact sums of squares, and find each $p_x$ by comparing the mass with powers of four. This takes $O(LDh^2)$ word operations. The first values of all sums, proposals, and rates, the first save times, and the final step need $O(D\tau+LDh)$ word operations, because $A$ has $O(LD)$ nonzero entries and there are at most $D$ inputs. All this is within the bound, since $\tau\ge h$, $L\ge1$, and $1/\eps\ge16$. The output is a multiple of $\rho/H^2=\eps/(256\up{\sqrt L}^2)$ with $O(h)$ bits.
\end{proof}

\section{A Calculation on Signed Intervals}\label{sec:box}

In this section we give a second deterministic calculation. It is used only to build the tests in \Cref{sec:static}. There we need rough solutions of flow problems in which every amount lies in a known interval. In the language of matrices, we are given a box $I$ around zero, a sparse matrix $M$, and a cost $c$. We look for a point $\bar y$ in the box with $M^\top\bar y\approx0$ whose cost is nearly least among all points of the box with the same value of $M^\top\bar y$.

Since all amounts are bounded, a simple method works that updates all entries in every pass. There are no trees and no individual update times. Every column of $M$ gets two weights, one for each sign of the error in that column. The weights grow when the error persists, as in the multiplicative weights method~\cite{AHK2012}. Each row uses the weights of its columns as its step size. The potential function in the proof combines the weights with a weighted square of the current point. Regularizers of this kind were introduced by Sherman~\cite{Sherman2017} under the name area convexity, see also~\cite{JJST2022,JambulapatiTian2023}. We give a self-contained proof.

\begin{lemma}[Signed intervals]\label{lem:box}
Let $\ell\ge32$ be an integer, let $1\le D\le2^\ell$, and let $\theta$ be a power of two with $2^{-6\ell}\le\theta\le1/16$. Let $M$ be a matrix with $D$ rows, at most $D$ columns, and at most $2\ell$ nonzero entries per row. Suppose its nonzero entries are signed powers of two and its columns have absolute sums at most $2^{-16}$. Let $\Delta=2^{-64\ell}$, and let $I\subseteq[-1/2,1/2]^D$ be a product of closed intervals that contain $0$ and whose endpoints are multiples of $\Delta$. Let $c$ be a vector with $\abs{c_i}\le2^{8\ell}$ for every $i$. Suppose all data are dyadic numbers with $O(\ell)$ bits. Then one can compute, in $O(D\ell^2/\theta)$ word operations on words of $\Omega(\ell)$ bits, a point $\bar y\in I$ whose entries are multiples of $\Delta$ and which satisfies
\begin{equation*}
 \norm{M^\top\bar y}_\infty\le2\ell\theta\qquad\text{and}\qquad
 c^\top(\bar y-z)<\frac1{16}\quad\text{for all }z\in I\text{ with }M^\top z=M^\top\bar y .
\end{equation*}
\end{lemma}

The notation in the rest of this section is used only here.

\subsection{The algorithm}\label{sec:boxalg}

\begin{definition}[Setting]\label{def:signed}
For the rest of this section fix data as in \Cref{lem:box}, and let $\mu=2^{-16}$. Let $A=(M,-M)$ be the matrix with the columns of $M$ and their negatives, and let $B=\abs A$ be the matrix of absolute values. For a vector $x$ on the rows let $\varphi(x)=\one-\frac12B^\top x^2$, where the square is entrywise. We write $[x]_\Delta$ for rounding every entry toward zero to a multiple of $\Delta$, and $\lceil x\rceil_\Delta$ for rounding every entry up to a multiple of $\Delta$. Let $\clip_I(x)$ be the point of $I$ that is nearest to $x$ in every coordinate.
\end{definition}

So $A$ has at most $2D$ columns, and its columns have absolute sums at most $\mu$.

\Cref{alg:box} keeps positive weights $p$ on the columns of $A$, a point $x$, an average $\bar y$, and a vector $d$ on the rows. The vector $d$ stores the cost together with all past corrections. In one pass, $q(x)$ measures the error at $x$. The first three lines use it to propose a point $y$. Then the error at $y$ is measured, and the weights change according to this second error. The term $\varphi(x)$ and the factor $1+\theta$ in the second line are there to cancel terms in the proof of \Cref{lem:pass}.

\begin{algorithm}[ht]
\caption{Signed intervals}\label{alg:box}
\KwIn{$M$, $I$, $c$, $\ell$, $\theta$, $\Delta$ as in \Cref{lem:box}.}
\KwOut{The point $\bar y$.}
$p\gets\one$,\quad $x\gets0$,\quad $\bar y\gets0$,\quad $d\gets\theta2^{-8\ell}c$\;
\For{$T=64\ell/\theta$ passes}{
 $a\gets\one+Bp$,\quad $q(x)\gets A^\top(x-\bar y)$\;
 $\varrho\gets p\,(\varphi(x)-2q(x))$,\quad $v\gets(1+\theta)A\varrho$\;
 $y\gets\bigl[\clip_I\bigl(x+(v-d)/a\bigr)\bigr]_\Delta$\;
 $q\gets A^\top(y-\bar y)$\;
 $p'\gets\lceil p(\one-q+q^2)\rceil_\Delta$,\quad $a'\gets\one+Bp'$,\quad $x'\gets[ay/a']_\Delta$\;
 $d'\gets[(1+\theta)d-\theta v]_\Delta$\;
 $\bar y'\gets(\bar y+\theta y)/(1+\theta)$, where entry $i$ is rounded to a multiple of $\Delta$, down if $d'_i>0$ and up otherwise\label{line:average}\;
 replace $p,x,\bar y,d$ by $p',x',\bar y',d'$\;
}
\Return $\bar y$\;
\end{algorithm}

\begin{lemma}\label{lem:ranges}
At the start of every pass of \Cref{alg:box}, $p>0$ and $\abs{x_i}\le1$ for every row $i$. In every pass, $y,\bar y,\bar y'\in I$, $\abs{q_j}\le\mu$ for every column $j$ of $A$, and $a'\ge(1-\mu)a$.
\end{lemma}

\begin{proof}
We use induction over the passes. At the start $p=\one>0$, $x=0$, and $\bar y=0\in I$. Now consider a pass for which the claims hold at its start. The endpoints of $I$ are multiples of $\Delta$ and $0\in I$. So rounding a point of $I$ toward zero, or to a neighboring multiple of $\Delta$, stays in $I$. Hence $y\in I$, and $\bar y'\in I$ as a rounded convex combination of $\bar y$ and $y$. All entries of $y-\bar y$ have magnitude at most one, and columns of $A$ have absolute sum at most $\mu$. So $\abs{q_j}\le\mu$. Therefore $p'\ge(1-\mu)p>0$, and $a'\ge\one+(1-\mu)Bp\ge(1-\mu)a$. Finally, $\abs{x'_i}\le\abs{y_i}a_i/a'_i\le\frac12/(1-\mu)\le1$.
\end{proof}

\subsection{The change of the potential in one pass}\label{sec:pass}

\begin{definition}[Potential]\label{def:boxpotential}
Fix a point $z\in I$. For a state $(p,x,\bar y,d)$ of \Cref{alg:box} let
\begin{equation*}
 \Gamma=\frac{d^\top(\bar y-z)}\theta,\qquad
 \Psi=\norm p_1+\sum_ia_i\Bigl(\frac{x_i^2}2-x_iz_i\Bigr),\qquad\text{where }a=\one+Bp .
\end{equation*}
\end{definition}

The first number measures how well $\bar y$ does against $z$ for the current costs $d$. The second one contains the total weight and a weighted distance from $x$ to $z$. We show that their sum almost never increases, for every choice of $z$.

\begin{lemma}\label{lem:pass}
Consider a pass of \Cref{alg:box} that starts with $\norm p_1\le8D$, and let $z\in I$. Then the pass increases the sum $\Gamma+\Psi$ by at most $32D\Delta/\theta$.
\end{lemma}

\begin{proof}
We write $\delta$ in front of a quantity for its new value minus its old value. In particular, $\delta(ax)=a'x'-ax$. First, $\sum_ia_i\le D+\mu\norm p_1<2D$. By \Cref{lem:ranges}, $\norm{p'}_1\le(1+2\mu)\norm p_1+2D\Delta\le9D$, so $\sum_ia'_i<2D$ as well.

\emph{Change of $\Gamma$.} Before rounding, the new vectors are $d^\circ=(1+\theta)d-\theta v$ and $\bar y^\circ=(\bar y+\theta y)/(1+\theta)$. Since $v=(1+\theta)A\varrho$, we have $d^\circ=(1+\theta)(d-\theta A\varrho)$. Therefore
\begin{align*}
 \frac{(d^\circ)^\top(\bar y^\circ-z)}\theta-\Gamma
 &=\frac{(d-\theta A\varrho)^\top\bigl(\bar y-z+\theta(y-z)\bigr)}\theta-\frac{d^\top(\bar y-z)}\theta\\
 &=(d-\theta A\varrho)^\top(y-z)-(A\varrho)^\top(\bar y-z)\\
 &=(d-v)^\top(y-z)+(A\varrho)^\top(y-\bar y)=(d-v)^\top(y-z)+\varrho^\top q .
\end{align*}
Rounding $d^\circ$ to $d'$ changes the left side by at most $D\Delta/\theta$. Rounding $\bar y^\circ$ to $\bar y'$ does not increase $(d')^\top(\bar y^\circ-z)$, by the direction chosen in line~\ref{line:average}. So
\begin{equation}\label{eq:gammaone}
 \delta\Gamma\le(d-v)^\top(y-z)+\varrho^\top q+\frac{D\Delta}\theta .
\end{equation}

Next we use the definition of $y$. Let $y^\circ=\clip_I(x+(v-d)/a)$, and consider a row $i$. If the clip does not change the $i$-th entry, then $(d-v)_i=-a_i(y^\circ_i-x_i)$ and $\abs{y_i-y^\circ_i}\le\Delta$, so $(d-v)_i(y_i-z_i)\le-a_i(y_i-x_i)(y_i-z_i)+a_i\Delta$. If the clip returns the upper end of the interval, then $y_i=y_i^\circ\ge z_i$ and $(v-d)_i\ge a_i(y_i-x_i)$. So $(d-v)_i(y_i-z_i)\le-a_i(y_i-x_i)(y_i-z_i)$. The lower end is symmetric. Summing over $i$, the first term of \eqref{eq:gammaone} is at most $-\sum_ia_i(y_i-x_i)(y_i-z_i)+2D\Delta$. The definition of $x'$ gives $\abs{a'_ix'_i-a_iy_i}\le a'_i\Delta$, so $\delta(ax)_i$ differs from $a_i(y_i-x_i)$ by at most $a'_i\Delta$. Together with \eqref{eq:gammaone} and $\theta\le1/16$,
\begin{equation}\label{eq:gammatwo}
 \delta\Gamma\le-\delta(ax)^\top(y-z)+\varrho^\top q+\frac{10D\Delta}\theta .
\end{equation}

\emph{Change of $\Psi$.} For every $i$ we have $x_i^2/2-x_iz_i=\frac12(x_i-y_i)^2+x_i(y_i-z_i)-\frac12y_i^2$. We use this identity for the old and the new state, with the same $y$. Since $\delta a=B\,\delta p$, the terms with $y_i^2$ and the change of $\norm p_1$ combine to $\varphi(y)^\top\delta p$. So
\begin{equation}\label{eq:psichange}
 \delta\Psi=\delta(ax)^\top(y-z)+\varphi(y)^\top\delta p+\frac12\sum_ia'_i(x'_i-y_i)^2-\frac G2,\qquad G=\sum_ia_i(y_i-x_i)^2 .
\end{equation}
When we add \eqref{eq:gammatwo} and \eqref{eq:psichange}, the terms with $\delta(ax)$ cancel. It remains to bound $\varrho^\top q+\varphi(y)^\top\delta p$ and the third term of \eqref{eq:psichange}.

\emph{The linear terms.} Let $J=\sum_jp_jq_j^2$. We have $0\le\varphi(y)\le1$, and $\delta p$ differs from $p(-q+q^2)$ by at most $\Delta$ in each of at most $2D$ entries. So
\begin{equation*}
 \varrho^\top q+\varphi(y)^\top\delta p\le\sum_jp_jq_j\bigl(\varphi(x)_j-\varphi(y)_j-2q(x)_j+\varphi(y)_jq_j\bigr)+2D\Delta .
\end{equation*}
Write $-2q(x)_j=-2q_j-2(q(x)_j-q_j)$. The terms $-2p_jq_j^2+\varphi(y)_jp_jq_j^2$ sum to at most $-J$. Also $\abs{q(x)-q}\le B^\top\abs{x-y}$, and $\abs{\varphi(x)-\varphi(y)}\le\frac12B^\top\abs{x^2-y^2}\le B^\top\abs{x-y}$ because $\abs{x_i+y_i}\le3/2$. So the remaining terms are at most $3\sum_jp_j\abs{q_j}(B^\top\abs{x-y})_j$. By the Cauchy--Schwarz inequality applied to column $j$ of $B$, whose sum is at most $\mu$,
\begin{equation*}
 \sum_jp_j(B^\top\abs{x-y})_j^2\le\mu\sum_jp_j\sum_iB_{ij}(x_i-y_i)^2=\mu\sum_i(Bp)_i(x_i-y_i)^2\le\mu G .
\end{equation*}
A second use of the Cauchy--Schwarz inequality, over $j$ with weights $p_j$, gives
\begin{equation}\label{eq:linear}
 \varrho^\top q+\varphi(y)^\top\delta p\le-J+3\sqrt{\mu JG}+2D\Delta\le-\frac J2+5\mu G+2D\Delta .
\end{equation}

\emph{The square term.} By \Cref{lem:ranges}, $\abs{\delta a}\le B\abs{\delta p}\le2B(p\abs q)+\Delta B\one$. From the definition of $x'$ and $\abs{y_i}\le1/2$ we get $\abs{x'_i-y_i}\le\Delta+\abs{\delta a_i}/(2a'_i)$. Using $(s+t)^2\le2s^2+2t^2$ twice and $a'_i\ge a_i/2$,
\begin{equation*}
 \frac12\sum_ia'_i(x'_i-y_i)^2\le2D\Delta^2+\frac12\sum_i\frac{(\delta a_i)^2}{a_i}\le2D\Delta^2+4\sum_i\frac{(B(p\abs q))_i^2}{a_i}+\Delta^2\sum_i(B\one)_i^2 .
\end{equation*}
By the Cauchy--Schwarz inequality in row $i$, $(B(p\abs q))_i^2\le(Bp)_i(B(pq^2))_i\le a_i(B(pq^2))_i$. So the middle sum is at most $\sum_i(B(pq^2))_i\le\mu J$. The entries of $B\one$ sum to at most $2D\mu$, so the last sum is at most $D^2$. Hence
\begin{equation}\label{eq:square}
 \frac12\sum_ia'_i(x'_i-y_i)^2\le4\mu J+4D^2\Delta^2 .
\end{equation}

\emph{Total.} Adding \eqref{eq:gammatwo}, \eqref{eq:psichange}, \eqref{eq:linear}, and \eqref{eq:square}, the coefficients of $J$ and $G$ are $-\frac12+4\mu$ and $-\frac12+5\mu$, which are negative. So
\begin{equation*}
 \delta(\Gamma+\Psi)\le\frac{10D\Delta}\theta+2D\Delta+4D^2\Delta^2\le\frac{32D\Delta}\theta ,
\end{equation*}
where we used $D\Delta\le1$ and $\theta\le1/16$.
\end{proof}

\subsection{Proof of the lemma on signed intervals}\label{sec:boxproof}

\begin{proof}[Proof of \Cref{lem:box}]
\emph{Bounds at every time.} We show by induction over the passes that $\norm p_1\le8D$ and that $\Gamma+\Psi\le4D$ for all $z\in I$. At the start, $\norm p_1\le2D$ and $x=0$. So $\Psi=\norm p_1\le2D$ and $\Gamma=-2^{-8\ell}c^\top z\le D/2$, and hence $\Gamma+\Psi\le3D$. By the induction hypothesis \Cref{lem:pass} applies to all earlier passes. There are at most $T=64\ell/\theta$ of them, and $T\cdot32\Delta/\theta<1$ since $\theta\ge2^{-6\ell}$ and $\Delta=2^{-64\ell}$. So $\Gamma+\Psi\le4D$ for all $z\in I$. For the weight, use $x_i^2/2-x_iz_i\ge-z_i^2/2\ge-1/8$ to get
\begin{equation}\label{eq:psilower}
 \Psi\ge\norm p_1-\frac18\sum_ia_i\ge\norm p_1-\frac{D+\mu\norm p_1}8 .
\end{equation}
This holds for every $z\in I$. Choose $z=\bar y$ for the current $\bar y$. Then $\Gamma=0$, so $\Psi\le4D$, and \eqref{eq:psilower} gives $\norm p_1\le8D$.

\emph{Small error.} We number the passes from $0$ to $T-1$. The subscript $t$ denotes the values of $p,x,\bar y,d$ at the start of pass $t$ and the values of $y,q,v$ that are computed in pass $t$. So the subscript $T$ denotes the final values. For $\abs s\le1/2$ we have $\ln(1-s+s^2)\ge-s$. Indeed, the two sides agree at $s=0$, and the derivative of their difference is $s(1+s)/(1-s+s^2)$, which has the sign of $s$. The weights are rounded up, so for every column $j$ of $A$,
\begin{equation*}
 -\sum_tq_{t,j}\le\ln p_{T,j}\le\ln(8D)\le\ell .
\end{equation*}
The last step holds since $D\le2^\ell$ and $\ell\ge32$. Each column of $M$ appears in $A$ with both signs, so $\norm{\sum_tM^\top(y_t-\bar y_t)}_\infty\le\ell$. In pass $t$ the average $\bar y$ changes by $\frac\theta{1+\theta}(y_t-\bar y_t)$ and a rounding of at most $\Delta$ per entry, and it starts at zero. The factor $\frac\theta{1+\theta}$ is the same in every pass. So $\bar y_T$ is this factor times $\sum_t(y_t-\bar y_t)$, plus the sum of the roundings, and $\norm{M^\top\bar y_T}_\infty\le\theta\ell+T\mu\Delta\le2\ell\theta$.

\emph{Small cost.} Let $z\in I$ with $M^\top z=M^\top\bar y_T$. Each $v_t$ is $A$ times a vector, so $v_t^\top(\bar y_T-z)=0$. In pass $t$ the vector $d$ is multiplied by $1+\theta$, then $\theta v_t$ is subtracted, and rounding changes each entry by at most $\Delta$. Unrolling this from the end to the start gives
\begin{equation*}
 \theta2^{-8\ell}c^\top(\bar y_T-z)\le(1+\theta)^{-T}d_T^\top(\bar y_T-z)+\sum_{j\ge1}(1+\theta)^{-j}D\Delta\le(1+\theta)^{-T}\theta\Gamma_T+\frac{D\Delta}\theta ,
\end{equation*}
where $\Gamma_T$ is the final value for this $z$. By the bounds above, $\Gamma_T\le4D-\Psi_T\le5D$. Since $(1+\theta)^{1/\theta}\ge2$, we have $(1+\theta)^T\ge2^{64\ell}$. So
\begin{equation*}
 c^\top(\bar y_T-z)\le2^{8\ell}\Bigl(5D\,2^{-64\ell}+\frac{D\Delta}{\theta^2}\Bigr)\le2^{8\ell}\bigl(5\cdot2^{-63\ell}+2^{-51\ell}\bigr)<\frac1{16} .
\end{equation*}

\emph{Running time.} We have $\abs\varrho\le2p$, so $\abs{v_i}\le4\mu\norm p_1\le D$. Hence the entries of $d$ stay below $(1+\theta)^T\cdot2D\le e^{64\ell}2D$ in magnitude. The vectors $p$, $x$, $y$, $\bar y$, and after the first pass also $d$, consist of multiples of $\Delta$. All other vectors in a pass are formed from these, from $M$, and from $c$ by a constant number of additions, shifts, and multiplications. So all numbers have $O(\ell)$ bits. The matrix $M$ has at most $2\ell D$ nonzero entries, all signed powers of two, so a product with $A$, $A^\top$, $B$, or $B^\top$ takes $O(D\ell)$ shifts and additions. The other operations of a pass are a constant number of multiplications and rounded divisions per row and column, each with $O(\ell)$ word operations. So one pass takes $O(D\ell)$ word operations, and all $64\ell/\theta$ passes take $O(D\ell^2/\theta)$.
\end{proof}

\section{Building the Tests}\label{sec:static}

In this section we prove \Cref{lem:cut}. We are given a graph with edge weights, and we want a family of vertex sets such that a fixed but unknown price vector is a cheap combination of their indicator vectors. We build a rooted tree whose leaves are the vertices, and we use the leaf sets below its nodes as tests. The tree comes with a rule that extends any prices on the leaves to all nodes. The result to prove is \Cref{lem:forest}, which bounds the expected cost of this extension.

The construction is bottom-up and follows Li, Rao, and Wang~\cite{LRW2025}, Fleischmann, Li, and Li~\cite{FLL2026}, and Wice~\cite[Appendix~B]{Wice2026}. We start with the partition into single vertices. In each step we find a new partition such that the weight between different blocks drops by a factor of two. After logarithmically many steps only one block is left. The new partition does not have to be coarser than the old one, so the tree is formed from intersections of blocks.

To find the next partition we repeatedly split vertex sets. Each split solves a rough flow problem and cuts along edges that the flow saturates. The flow also pairs up vertices. Each vertex carries the name of some vertex and copies the name of its partner. When all vertices in a set carry the same name, the prices in this set are close to the price of the named vertex on average. This idea is similar in spirit to the cut-matching game~\cite{KRV2009}, where the vertices mix probability mass along matchings.

\subsection{Trees that represent prices}\label{sec:goal}

\begin{definition}[Weighted graph and parameters]\label{def:treeparams}
In this section $H$ is a connected undirected graph with vertex set $V$ of size $n\ge2$, without loops, possibly with parallel edges. Its edges have positive integral weights $w$ of total $W$. Let $\sigma$ be its size. Let $\kappa_0=\ceil{\log_2(2^{16}(\sigma+W))}$, and let $\kappa\ge\max(32,\kappa_0)$ be a power of two. Let
\begin{equation*}
 K=64\kappa,\qquad\Lambda=512m,\qquad\Gamma=K\Lambda,\qquad A=128\Gamma,\qquad Q_0=1024\kappa^2A,\qquad R=2Q_0,
\end{equation*}
where $m\in\{K,K^2\}$ will be the number of rounds. The choice $m=K$ gives $Q_0=2^{38}\kappa^4$ as in \Cref{def:kappa} and is used for the main theorem. The choice $m=K^2$ is used in \Cref{sec:all}. A statement that does not name $m$ holds for both choices. For both choices all these numbers are powers of two, and $\Lambda\le2^{3\kappa}$ and $\Lambda<Q_0\le2^{5\kappa}$.

The \emph{variation} of prices $z$ on $V$ is $\abs z_H=\sum_{uv}w_{uv}\abs{z_u-z_v}$, where the sum is over the edges of $H$.
\end{definition}

\begin{definition}[Cut trees]\label{def:cuttree}
A \emph{cut tree} of $H$ is a rooted tree $\mathcal T$ whose leaves are the vertices of $H$. For a node $x$ let $C_x$ be the set of leaves below it. The link between a nonroot node $x$ and its parent $x'$ has weight $w(\partial C_x)$, where the boundary is taken in $H$. For prices $\hat z$ on the nodes of $\mathcal T$ let $\abs{\hat z}_{\mathcal T}=\sum_xw(\partial C_x)\abs{\hat z_x-\hat z_{x'}}$, where the sum is over all nonroot nodes. An \emph{extension rule} for $\mathcal T$ is a linear map that sends every price vector $z$ on $V$ to prices on the nodes of $\mathcal T$ that agree with $z$ at the leaves.
\end{definition}

\begin{lemma}[Linear extension]\label{lem:forest}
In the setting of \Cref{def:treeparams} with $m=K$, there is a randomized algorithm that computes a cut tree $\mathcal T$ of $H$ in which every node with children has at least two of them and in which every leaf has at most $\kappa_0$ nonroot nodes above it, including itself. For every outcome there is an extension rule $\mathcal E$ for $\mathcal T$ such that $\E\abs{\mathcal Ez}_{\mathcal T}\le Q_0\abs z_H$ for every fixed price vector $z$. The algorithm takes $O(\sigma\kappa^9)$ word operations on words of $\Omega(\kappa)$ bits and uses $O(\kappa^3)$ random bits.
\end{lemma}

The rest of this section proves \Cref{lem:forest}. The algorithm only outputs the tree. The extension rule is used only in the analysis. We first show how the lemma gives the tests.

\begin{proof}[Proof of \Cref{lem:cut}, given \Cref{lem:forest}]
Loops cross no test, and both sides of $M\pi=a\,\Bs^\top\chi$ are zero on them. So we drop loops. We treat every connected component separately. A component with one vertex needs no tests. For a component with at least two vertices use the integral weights $w_e=N^{20}a_e$, which are at most $N^{40}$. Its size and its total weight are at most $N$ and $N^{41}$. So $\kappa_0\le16+\log_2(N+N^{41})+1\le44h\le\kappa$, since $h\ge64$. We run the algorithm of \Cref{lem:forest} with this $\kappa$ on every component, and we use the same random bits for all components. The tests are the sets $C_x$ for all nonroot nodes $x$ of all trees.

\emph{Size.} Every node with children has at least two of them. So a tree with $n'$ leaves has fewer than $2n'$ nonroot nodes, and every $C_x$ with $x$ nonroot is a nonempty proper subset of its component. Since the component is connected, $\partial C_x\ne\emptyset$, so $C_x$ is a test. Each vertex lies in at most $\kappa_0\le\kappa$ tests. The tests crossed by an edge are found by comparing the lists of tests of its two ends. The numbers $a(\partial C_x)$ are found by adding over these lists.

\emph{Representation.} For prices $\chi$, let $\hat\chi$ be the prices that the extension rules assign to all nodes. They are linear in $\chi$. For a nonroot node $x$ with parent $x'$ let $V_x=2^{16}\up{a(\partial C_x)}$ and $\pi_x=V_x(\hat\chi_x-\hat\chi_{x'})$. For a vertex $v$, the sum of $\pi_x/V_x$ over all tests that contain $v$ telescopes along the path from the root to the leaf $v$. It equals $\chi_v$ minus the price of the root. So on every component $\sum_x(\pi_x/V_x)\ind{C_x}$ equals $\chi$ up to a constant. The constant does not change differences along edges. By \Cref{def:tests}, $M\pi=a\,\Bs^\top\chi$. The map from $\chi$ to $\pi$ is linear.

\emph{Cost.} Now let $\chi$ be fixed before the random bits are drawn. We have $V_x\le2^{17}a(\partial C_x)=2^{17}N^{-20}w(\partial C_x)$. So $\norm\pi_1$ is at most $2^{17}N^{-20}$ times the sum of $\abs{\hat\chi}_{\mathcal T}$ over the trees. For each component the random bits are uniform, so \Cref{lem:forest} applies to it. By linearity of expectation,
\begin{equation*}
 \E\norm\pi_1\le2^{17}Q_0\sum_{e=uv}a_e\abs{\chi_u-\chi_v}=2^{17}Q_0\norm{a\,\Bs^\top\chi}_1 .
\end{equation*}
By Markov's inequality, $\norm\pi_1$ exceeds $\frac Q2\norm{a\,\Bs^\top\chi}_1$ with probability at most $2^{18}Q_0/Q\le2^{-12}/\kappa\le1/(1024\kappa)$, since $Q\ge2^{30}\kappa Q_0$. If $\norm{a\,\Bs^\top\chi}_1=0$, then the expectation is zero and $\pi=0$ with probability one.

\emph{Time.} The sizes of the components add up to at most $\sigma$. So the bound follows from \Cref{lem:forest}. The lists have total length $O(\sigma\kappa)$.
\end{proof}

\subsection{Partitions and the forest of intersections}\label{sec:chain}

\begin{definition}[Forest of a sequence of partitions]\label{def:chain}
Let $\mathcal P_1,\ldots,\mathcal P_i$ be partitions of $V$, where $\mathcal P_1$ consists of single vertices. For $j\le i$, a \emph{group} at level $j$ is a nonempty intersection $B_j\cap B_{j+1}\cap\dots\cap B_i$ of blocks $B_{j'}\in\mathcal P_{j'}$. The \emph{forest} $\mathcal F_i$ has one node for every level $j\le i$ and every group at level $j$. The parent of a group at level $j<i$ is the group at level $j+1$ that contains it. So the groups at level $i$ are the blocks of $\mathcal P_i$. They are the roots of the forest and are called \emph{tops}. The groups at level $1$ are the single vertices. The link above a group $C$ has weight $w(\partial C)$. For prices $\hat z$ on the nodes of $\mathcal F_i$ let $\abs{\hat z}_{\mathcal F_i}$ be the sum over all links of the weight times the absolute price difference.

An edge \emph{crosses} a partition if its ends are in different blocks. For $v\in V$ let $d_i(v)$ be the total weight of the edges at $v$ that cross $\mathcal P_i$.
\end{definition}

\begin{definition}[Suppression]\label{def:suppression}
To \emph{suppress} a forest, repeat the following until every node with children has at least two of them. Take a node with only one child, remove it, and link its child to its parent if it has one.
\end{definition}

A node with only one child has the same leaf set as this child. So suppression keeps the family of leaf sets. In $\mathcal F_i$ the links above the two nodes have equal weight. So by the triangle inequality suppression does not increase the variation of any prices. After suppression, $\mathcal F_i$ has fewer than $2n$ nodes. When $\mathcal P_i$ has a single block, $\mathcal F_i$ is a rooted tree, and after suppression it is a cut tree of $H$.

Two facts about $d_i$ are used often. Every group $C$ of $\mathcal F_i$ is contained in a top. So an edge that is counted in $d_i(v)$ for some $v\in C$ leaves the top and hence leaves $C$. So
\begin{equation}\label{eq:degree}
 d_i(C)\le w(\partial C)\qquad\text{for every group $C$ of }\mathcal F_i .
\end{equation}
Also, $d_i(V)$ is twice the weight between different blocks of $\mathcal P_i$. Since $H$ is connected, $d_i(V)=0$ holds exactly when $\mathcal P_i$ has one block.

\Cref{alg:tree} is the main loop. One step of this loop is called a \emph{transition}. It consists of $m$ rounds and one last split. The rounds are grouped into \emph{stages} of $K$ rounds. For $m=K$ there is one stage. The rounds are defined in \Cref{def:round}, and \Cref{alg:stage} gives a stage.

\begin{algorithm}[ht]
\caption{Building a cut tree}\label{alg:tree}
\KwIn{A graph $H$ with weights $w$ and parameters as in \Cref{def:treeparams}.}
\KwOut{A cut tree of $H$.}
let $\mathcal P_1$ be the partition of $V$ into single vertices, and $i\gets1$\;
\While{$\mathcal P_i$ has more than one block}{
 compute the degrees $d=d_i$ and the forest $\mathcal F_i$\;
 start with one candidate, $V$\label{line:roundsbegin}\;
 run $m$ rounds in stages of $K$ rounds by \Cref{alg:stage}. Each round splits every candidate into at most two\;
 let $t(v)$ be the weight of edges at $v$ whose ends are in different candidates\label{line:roundsend}\;
 split all candidates once more with factor $\tau=16$, left weights $16t$, and right weights $d$ (\Cref{lem:onesplit}), which divides $V$ into the low vertices $\Vlo$ and the high vertices $\Vhi$\label{line:lastsplit}\;
 let $\mathcal P_{i+1}$ consist of the nonempty sets $T\cap\Vhi$ for all candidates $T$ and the nonempty sets $B\cap\Vlo$ for all $B\in\mathcal P_i$\label{line:newpartition}\;
 $i\gets i+1$\;
}
\Return $\mathcal F_i$ after suppression\;
\end{algorithm}

\subsection{One split}\label{sec:onesplit}

A split takes a partition of $V$ into \emph{candidates} and divides every candidate into a low part and a high part. Each vertex has a left weight, which is an amount of flow it can receive from a source, and a right weight, which is an amount it can send to a sink. We ask for a flow inside each candidate that sends little to the sink. Vertices that the source can still reach through unsaturated edges are low, and the others are high.

To compute such a flow we need tests again. We use the forest that was built so far. Since the flow must stay inside a candidate, each candidate gets its own copy of the forest. The links of the copy also carry a small amount of flow. This lets us repair the error of the rough flow without solving another problem.

\begin{definition}[Split network]\label{def:network}
Let $\mathcal P_1,\ldots,\mathcal P_i$ and $\mathcal F_i$ be as in \Cref{def:chain} with $i\le\kappa$, and let $d=d_i$. Let a partition of $V$ into candidates be given, together with a \emph{factor} $\tau\in\{16,\Lambda\}$ and integral left and right weights $\nu^{\mathrm L}_v,\nu^{\mathrm R}_v\ge0$ for every $v\in V$. Let $\nu=\nu^{\mathrm L}+\nu^{\mathrm R}$, and assume $\nu\ge d$ and $\nu(V)\le34W$. The \emph{split network} is the following graph with capacities.
\begin{enumerate}[label=(\roman*)]
\item For every candidate $T$ take the vertices of $T$ and the edges $e$ of $H[T]$ with capacity $\tau w_e$.
\item For every candidate $T$ take a copy of $\mathcal F_i$ restricted to $T$. Before suppression it has one node for every node of $\mathcal F_i$ whose group $C$ meets $T$, and the leaf set of this node is $C\cap T$. Then it is suppressed as in \Cref{def:suppression}. Its leaves are identified with the vertices of $T$. For a node of the copy with leaf set $C'$, let
\begin{equation*}
 L(C')=\tau\,w(\partial_{H[T]}C')+\nu(C'),
\end{equation*}
where the boundary is taken in $H[T]$. The link above this node has capacity $L(C')/R$.
\item Add a \emph{hub} $o$. For every $v\in V$ with $\nu^{\mathrm L}_v>0$ add a \emph{left spoke} between $o$ and $v$ of capacity $\nu^{\mathrm L}_v$. For every $v$ with $\nu^{\mathrm R}_v>0$ add a \emph{right spoke} between $o$ and $v$ of capacity $\nu^{\mathrm R}_v$.
\end{enumerate}
Edges and links of capacity zero are omitted. The \emph{nodes} of the network are all its vertices except the hub.
\end{definition}

\begin{lemma}[One split]\label{lem:onesplit}
For every split network one can compute, in $O(\sigma\kappa^3Q_0)$ word operations on words of $\Omega(\kappa)$ bits, a flow $f$ and a partition of the nodes into \emph{low} and \emph{high} nodes with the following properties.
\begin{enumerate}[label=(\alph*)]
\item At every node the inflow equals the outflow. The amount on every edge, link, and spoke is at most $5/4$ times its capacity.
\item For every high vertex $v$ with a left spoke, at least $\frac34\nu^{\mathrm L}_v$ flows from $o$ to $v$ on this spoke. For every low vertex $v$ with a right spoke, at least $\frac34\nu^{\mathrm R}_v$ flows from $v$ to $o$ on this spoke.
\item On every edge or link between a low node $x$ and a high node $x'$, at least $3/4$ of its capacity flows from $x$ to $x'$.
\end{enumerate}
All amounts are multiples of $2^{-64\kappa}/R$.
\end{lemma}

\begin{proof}
We multiply all capacities by $R$. Then they are positive integers, and we call them $u_e$. Orient the spokes away from the hub and all other edges and links arbitrarily, and let $\Bs$ be the incidence matrix of the network. An amount is a signed number with magnitude at most $u_e$, where negative numbers mean flow against the orientation.

\emph{Tests.} For every node $x$ of a copy let $C^+$ be the set of all nodes in its subtree, and let $C$ be its leaf set. The edges, spokes, and links that cross $C^+$ have total capacity at most $R\,L(C)+L(C)=(R+1)L(C)$. The first term counts the edges of $H[T]$ that leave $C$ and the spokes at $C$. The second counts the link above $x$, if there is one. We use the sets $C^+$ with nonzero boundary as tests, as in \Cref{def:tests}, with $a_e=\up{2u_e}$. Let $M$ be the test matrix. Its normalizers satisfy $V_C\le2^{17}\cdot4(R+1)L(C)=2^{19}(R+1)L(C)$.

\emph{The box problem.} We apply \Cref{lem:box} with $\ell=\kappa$, with
\begin{equation*}
 I=\prod_e\Bigl[-\frac{u_e}{a_e},\frac{u_e}{a_e}\Bigr]\subseteq\Bigl[-\frac12,\frac12\Bigr]^{D},\qquad\theta=\frac1{2^{59}\kappa Q_0},
\end{equation*}
and with cost $a_e$ on every right spoke and cost zero elsewhere. Here $D$ is $2n$ plus the total number of vertices, edges, links, and spokes of the network, and we add zero rows with interval $\{0\}$ to reach $D$ rows. We check the hypotheses. The copies have fewer than $2n$ nodes in total, so there are at most $2n\le D$ tests, and $D\le8\sigma\le2^\kappa$. An edge of $H[T]$ crosses $C^+$ only if one of its ends is in $C$. Each vertex is in at most one group per level, and there are at most $\kappa$ levels by \Cref{def:network}. So such an edge has at most $2\kappa$ nonzero entries, and a spoke has at most $\kappa$. The link above a node crosses only the test of this node. The number $\theta$ is a power of two and lies in $[2^{-6\kappa},1/16]$ because $\kappa\ge32$ and $\kappa Q_0\le2^{52}\kappa^6$. Finally, $\tau\le2^{3\kappa}$, $R\le2^{5\kappa+1}$, and all weights are at most $34W\le2^{\kappa}$. So $u_e\le2^{10\kappa}$, the endpoints of $I$ are multiples of $2^{-64\kappa}$, and the costs are at most $4R\nu^{\mathrm R}_v\le2^{8\kappa}$.

Let $\bar y$ be the result, and let $f^\circ_e=a_e\bar y_e$. Then $\abs{f^\circ_e}\le u_e$. The entry of $M^\top\bar y$ at a test is $(\Bs f^\circ)(C^+)/V_C$. So by \Cref{lem:box},
\begin{equation}\label{eq:testerror}
 \abs{(\Bs f^\circ)(C^+)}\le2\kappa\theta V_C\le2^{-39}\,\frac{R+1}{Q_0}\,L(C)\le\frac{L(C)}{128} .
\end{equation}
For a set $C^+$ with zero boundary the left side is zero, so the bound also holds.

\emph{Low and high nodes.} We say that an edge, link, or spoke is \emph{open} in one of its two directions if the amount in this direction can grow by $1/8$ within the capacity. A node is low if it can be reached from the hub by one open left spoke, followed by any number of open edges and links. All other nodes are high. We claim that no low vertex $v$ has a right spoke that is open from $v$ to $o$. Suppose there is one. Take a simple path that shows that some such $v$ is low. Together with the right spoke at $v$ it forms a cycle through the hub in which all directions are open. The path may consist of only the left spoke at $v$, and then the cycle consists of the two spokes at $v$. Let $\xi$ be the vector that is $1$ or $-1$ on the cycle, according to the orientation, and zero elsewhere. Then $\Bs\xi=0$, and the point $z=\bar y+\xi/(8a)$ lies in $I$. So $M^\top z=M^\top\bar y$. The only right spoke on the cycle is used against its orientation. So the cost of $z$ is smaller than the cost of $\bar y$ by $1/8$. This contradicts \Cref{lem:box}.

Therefore the following amounts exceed $u_e-\frac18$: the flow from $o$ to $v$ on the left spoke of a high vertex $v$, the flow from $v$ to $o$ on the right spoke of a low vertex $v$, and the flow from a low node to a high node on an edge or link. In the first and the third case this holds because otherwise the high node would be low.

\emph{Repair.} The amounts $f^\circ$ do not satisfy conservation exactly. We call $(\Bs f^\circ)(C^+)$ the \emph{excess} of the set $C^+$. We correct them in two steps. For a vertex $v$ in a candidate $T$ let $d_T(v)$ be the weight of the edges of $H[T]$ from $v$ to other tops. Then $d_T(v)\le d(v)\le\nu_v$. For a top with leaf set $C$ in the copy of $T$, the numbers $\tau d_T(v)+\nu_v$ sum to $L(C)$ over $C$. For any node with leaf set $C$ they sum to at most $L(C)$, because an edge that leaves the top also leaves $C$.

In the first step we treat each top separately. Let $C$ be its leaf set. We send the excess of $C^+$ from vertices of $C$ to the hub, with at most $(\tau d_T(v)+\nu_v)/128$ in magnitude at each vertex $v$. By \eqref{eq:testerror} this is possible, since these bounds add up to $L(C)/128$ over $C$, and a greedy choice works. If $\nu_v=0$, then $d_T(v)=0$ and $v$ sends nothing. Otherwise $v$ uses the larger one of its at most two spokes. Its weight is at least $\nu_v/2$, so its capacity is at least $R\nu_v/2$. The change is at most $(\tau+1)\nu_v/128\le R\nu_v/128$, which is at most $1/64$ of this capacity. Now the set $C^+$ of every top has excess zero, and the excess of every other set $C^+$ is at most $L(C)/128+L(C)/128=L(C)/64$ in magnitude, since the bounds of the vertices in $C$ add up to at most $L(C)/128$.

In the second step we send, for every node that is not a top, the excess of its set $C^+$ along the link above it. Then the net inflow at a node $x$ becomes its old value, plus the excesses of the sets of its children, minus the excess of its own set. This is zero, because the set of $x$ consists of $x$ and the sets of its children. The change on each link is at most $L(C)/64$, which is $1/64$ of its capacity. If the link was omitted because $L(C)=0$, then no change is needed.

After the repair every magnitude is at most $(1+\frac1{64})u_e\le\frac54u_e$. The amounts listed above are at least $u_e-\frac18-\frac{u_e}{64}\ge\frac34u_e$, since $u_e\ge1$. Dividing all amounts by $R$ gives the flow $f$ with properties (a), (b), and (c).

\emph{Precision and time.} The entries of $\bar y$ are multiples of $2^{-64\kappa}$ and $a_e\ge2$. The repair adds and subtracts such numbers and multiples of $2^{-7}$. This gives the last claim. By \Cref{lem:box} the time is $O(D\kappa^2/\theta)=O(\sigma\kappa^3Q_0)$. The search and the repair take linear time in the size of the network. To build the network, sort the vertices by their candidate and their block numbers with one pass of bucket sort for each number. This takes $O(n\kappa)$ time and gives for every vertex the list of the at most $\kappa$ nodes above it. Comparing the lists of the two ends of every edge of $H[T]$, and reading the list of every vertex for its spokes, gives all nonzero entries of $M$, all numbers $L(C)$, and all normalizers in $O(\sigma\kappa)$ time.
\end{proof}

We now turn the flow into inequalities about prices.

\begin{definition}[Variation in a split network]\label{def:networkvariation}
Consider a split network with low and high nodes as in \Cref{lem:onesplit}. Let $\Vlo$ and $\Vhi$ be the sets of low and high vertices of $H$. Let $E_{\mathrm{cut}}$ be the set of edges $e$ of $H$ that have one low end $\mathrm{lo}(e)$ and one high end $\mathrm{hi}(e)$ in the same candidate. These are the edges that the split separates. For prices $\zeta$ on the nodes let
\begin{equation*}
 \mathcal G(\zeta)=\sum_{e=xx'}(\text{capacity of }e)\,\abs{\zeta_x-\zeta_{x'}},
\end{equation*}
where the sum is over all edges and links but not over the spokes. Let $\mathcal G_{\mathrm{hi}}(\zeta)$ and $\mathcal G_{\mathrm{lo}}(\zeta)$ be the parts of this sum for edges and links with two high ends and with two low ends.
\end{definition}

\begin{lemma}\label{lem:balance}
Let $f$ be a flow as in \Cref{lem:onesplit}, and let $\zeta\ge0$ be prices on the nodes. Then
\begin{align*}
 \frac34\Bigl(\sum_{v\in\Vhi}\nu^{\mathrm L}_v\zeta_v+\sum_{e\in E_{\mathrm{cut}}}\tau w_e\zeta_{\mathrm{hi}(e)}\Bigr)&\le\frac54\Bigl(\sum_{v\in\Vhi}\nu^{\mathrm R}_v\zeta_v+\mathcal G_{\mathrm{hi}}(\zeta)\Bigr),\\
 \frac34\Bigl(\sum_{v\in\Vlo}\nu^{\mathrm R}_v\zeta_v+\sum_{e\in E_{\mathrm{cut}}}\tau w_e\zeta_{\mathrm{lo}(e)}\Bigr)&\le\frac54\Bigl(\sum_{v\in\Vlo}\nu^{\mathrm L}_v\zeta_v+\mathcal G_{\mathrm{lo}}(\zeta)\Bigr).
\end{align*}
\end{lemma}

\begin{proof}
For the first inequality, multiply the net inflow of every high node, which is zero, by its price, and add. We look at the contribution of each part of the network. Left spokes bring at least $\frac34\nu^{\mathrm L}_v$ into a high vertex $v$. Edges of $E_{\mathrm{cut}}$ and links between low and high nodes bring at least $3/4$ of their capacity into their high end. These contributions are nonnegative, and we drop the links. A right spoke takes at most $\frac54\nu^{\mathrm R}_v$ out of $v$. An edge or link between two high nodes $x,x'$ contributes its amount times the price difference, which is at least $-\frac54$ times its capacity times $\abs{\zeta_x-\zeta_{x'}}$. Since the total is zero, the first inequality follows.

For the second inequality, do the same with the low nodes and the net outflow. Right spokes take at least $\frac34\nu^{\mathrm R}_v$ out of a low vertex $v$, edges of $E_{\mathrm{cut}}$ take at least $3/4$ of their capacity out of their low end, and left spokes bring in at most $\frac54\nu^{\mathrm L}_v$.
\end{proof}

\subsection{The degrees made by the rounds}\label{sec:rounds}

We first bound how much weight the rounds cut. \Cref{sec:names} says how the sides in the next definition are chosen. The bounds in this subsection hold for every choice.

\begin{definition}[Rounds]\label{def:round}
Let $\mathcal P_i$, $\mathcal F_i$, and $d=d_i$ be as in \Cref{def:chain} with $i\le\kappa$. In a \emph{round}, every vertex $v$ with $d(v)>0$ is assigned to the left side or to the right side. All current candidates are split by \Cref{lem:onesplit} with the factor $\tau=\Lambda$, where the weight $d(v)$ is put on the side of $v$ and the other weight of $v$ is zero. So $\nu=d$. The nonempty sets among $T\cap\Vlo$ and $T\cap\Vhi$ are the \emph{children} of the candidate $T$. The children are the candidates for the next round.
\end{definition}

\begin{definition}[Prices on copies]\label{def:copyprices}
Let $\hat z$ be prices on the nodes of $\mathcal F_i$, and let $z$ be their values on $V$. In a split network (\Cref{def:network}), every node of a copy that remains after suppression comes from one node of $\mathcal F_i$, and it gets the price of this node. We write $\mathcal G(\hat z)$ for the variation of these prices in the network. Let
\begin{equation*}
 p(\hat z)=\abs z_H+\frac{\abs{\hat z}_{\mathcal F_i}}{Q_0}\qquad\text{and}\qquad p_\Lambda(\hat z)=\abs z_H+\frac{\Lambda\abs{\hat z}_{\mathcal F_i}}{Q_0} .
\end{equation*}
\end{definition}

\begin{lemma}\label{lem:copyround}
In a round (\Cref{def:round}), $\mathcal G(\hat z)\le\Lambda\,p(\hat z)$ for all prices $\hat z$ on the nodes of $\mathcal F_i$.
\end{lemma}

\begin{proof}
The edges of $H$ contribute at most $\Lambda\abs z_H$. Consider the link above a group $C$ in $\mathcal F_i$. The capacities of its copies, before the division by $R$, sum to
\begin{equation*}
 \sum_TL(C\cap T)=\Lambda\sum_Tw(\partial_{H[T]}(C\cap T))+d(C)\le(\Lambda+1)w(\partial C)\le2\Lambda w(\partial C) .
\end{equation*}
The first inequality holds because an edge of $H[T]$ that leaves $C\cap T$ is an edge of $\partial C$, and by \eqref{eq:degree}. After the division by $R=2Q_0$, the copies have total capacity at most $\Lambda w(\partial C)/Q_0$. Suppression in a copy joins links with the same leaf set, hence with the same capacity, so it does not increase the variation. Summing over all links gives $\Lambda\abs{\hat z}_{\mathcal F_i}/Q_0$.
\end{proof}

\begin{lemma}\label{lem:rounddegree}
Let $m'$ rounds (\Cref{def:round}) be made, starting from the single candidate $V$, and let $t(v)$ be the weight of the edges at $v$ whose ends are in different candidates afterwards. Then $t(V)\le2m'd(V)/\Lambda$, and $t(C)\le5m'w(\partial C)$ for every group $C$ of $\mathcal F_i$.
\end{lemma}

\begin{proof}
Let $t'(v)$ be the weight of the edges at $v$ that are separated in one fixed round. Add the two inequalities of \Cref{lem:balance}, drop the first sums on the left, and use $\nu=d$. For all prices $\zeta\ge0$ on the nodes of the network this gives
\begin{equation*}
 \frac34\Lambda\sum_vt'(v)\zeta_v\le\frac54\Bigl(\sum_vd(v)\zeta_v+\mathcal G(\zeta)\Bigr) .
\end{equation*}
First let all prices be one. Then $\mathcal G(\zeta)=0$, and $t'(V)\le\frac5{3\Lambda}d(V)\le\frac2\Lambda d(V)$.

Now let $C$ be a group of $\mathcal F_i$. Let $\hat z$ be one on the subtree of $C$ in $\mathcal F_i$ and zero elsewhere. On $V$ this is $\ind C$, so $\abs z_H=w(\partial C)$. In the forest, only the link above $C$ has a price difference, so $\abs{\hat z}_{\mathcal F_i}\le w(\partial C)$ and $p(\hat z)\le2w(\partial C)$. With \Cref{lem:copyround} and \eqref{eq:degree},
\begin{equation*}
 t'(C)\le\frac5{3\Lambda}\bigl(d(C)+2\Lambda w(\partial C)\bigr)\le5w(\partial C) .
\end{equation*}
An edge that is separated stays separated, since candidates are only refined. So $t$ is the sum of $t'$ over the $m'$ rounds, and both claims follow.
\end{proof}

\subsection{Pairing the vertices}\label{sec:pairing}

The flow of a round connects vertices that act as sources with vertices that act as sinks. We turn it into a table that tells every vertex from whom it may copy.

\begin{definition}[Marked vertices]\label{def:marked}
For the degrees $d=d_i$ let $V_+=\{v\in V:d(v)>0\}$ and $\bar d_v=\up{d(v)}$. After a round, a vertex $v\in V_+$ is \emph{marked} if it is high and was on the right side, or if it is low and was on the left side.
\end{definition}

\begin{lemma}[Pairing]\label{lem:pairing}
From the flow of a round (\Cref{def:round}) one can compute a symmetric matrix $J\ge0$ on $V_+$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item If $J_{vv'}>0$, then $v$ and $v'$ lie in the same child.
\item The row and the column of every $v\in V_+$ sum to $\bar d_v$.
\item For every $v\in V_+$, the entries $J_{vv'}$ with $v'$ marked sum to at least $\bar d_v/8$.
\item For all prices $\hat z$ on the nodes of $\mathcal F_i$, with values $z$ on $V$ and with $p(\hat z)$ from \Cref{def:copyprices}, we have $\sum_{v,v'}J_{vv'}\abs{z_v-z_{v'}}\le2\Lambda\,p(\hat z)$.
\end{enumerate}
All entries of $J$ are multiples of $2^{-64\kappa}/(2R)$, and $O(\sigma)$ of them are nonzero. The computation takes $O(\sigma\kappa)$ steps, where a step changes a constant number of list entries.
\end{lemma}

\begin{proof}
\emph{Pairs.} Each $v\in V_+$ has exactly one spoke in a round. We cut the hub into separate \emph{terminals}, one for each spoke. A terminal is a source or a sink according to the direction of the flow on its spoke. We keep a list of records $(x,x',\alpha)$, each meaning that an amount $\alpha>0$ goes from $x$ to $x'$. At the start there is one record for every edge, link, and spoke with a positive amount in the direction of the flow. We then eliminate the nodes one by one. To eliminate a node $x$, take an incoming record $(x_1,x,\alpha_1)$ and an outgoing record $(x,x_2,\alpha_2)$, subtract $\alpha=\min(\alpha_1,\alpha_2)$ from both, remove those that become zero, and add a record $(x_1,x_2,\alpha)$, unless $x_1=x_2$. Repeat this until $x$ has no records. This ends with no record left at $x$, because inflow equals outflow at $x$ and every step keeps this balance at all nodes.

Every record stands for a walk in the network along the direction of the flow, and at all times the total amount of all walks through an edge or link is at most the amount of $f$ on it. At the end all records go from sources to sinks. Records are only discarded when $x_1=x_2$. This never happens at a terminal, because a terminal has only outgoing or only incoming records. So the records at the terminal of $v$ add up to the amount on the spoke of $v$, which is at most $\frac54d(v)$. Let $J'_{vv'}$ be the total amount of the records from the terminal of $v$ to the terminal of $v'$, if $v$ and $v'$ lie in the same child, and zero otherwise.

\emph{Unmarked vertices.} The network without the hub has no connection between different candidates, so each walk stays in one candidate. By \Cref{lem:onesplit}(c), flow between low and high nodes goes from low to high. So no walk goes from a high to a low node. Let $v$ be a high vertex on the left side. By \Cref{lem:onesplit}(b) its terminal is a source of at least $\frac34d(v)$. Its walks stay among high nodes, so they end at sinks of high vertices of the same candidate. Such a vertex is on the right side, because by \Cref{lem:onesplit}(b) all high vertices on the left side are sources. So all partners of $v$ are marked and in the same child. In the same way, a low vertex on the right side is a sink of at least $\frac34d(v)$, and all its partners are low vertices on the left side. Hence for every unmarked $v$, the entries $J'_{vv'}$ and $J'_{v'v}$ with $v'$ marked sum to at least $\frac34d(v)$.

\emph{The matrix.} Let $J$ be $\frac12(J'+J'^\top)$ plus a diagonal matrix that makes the row of every $v$ sum to $\bar d_v$. The terminal of $v$ is a source or a sink, but not both. So the row or the column of $v$ in $J'$ is zero, and the other one sums to at most $\frac54d(v)$. Hence the row of $v$ in $\frac12(J'+J'^\top)$ sums to at most $\frac58d(v)\le\bar d_v$, and the diagonal is nonnegative. This gives (a) and (b). By \Cref{lem:onesplit} the amounts of $f$ are multiples of $2^{-64\kappa}/R$, and the elimination only subtracts amounts. So the entries of $J$ are multiples of half this number. For (c), if $v$ is unmarked, the sum is at least $\frac38d(v)\ge\frac3{16}\bar d_v$, since $\bar d_v<2d(v)$. If $v$ is marked, the diagonal entry alone is at least $\bar d_v-\frac58d(v)\ge\frac38\bar d_v$. For (d), the diagonal does not contribute. By the triangle inequality along every walk and \Cref{lem:onesplit}(a), the sum is at most $\frac54\mathcal G(\hat z)$, which is at most $\frac54\Lambda p(\hat z)$ by \Cref{lem:copyround}.

\emph{Time.} The initial number of records is $M_0=O(\sigma)$. Each pairing removes at least one record and adds at most one. So the number of records never grows, and eliminating a node with $g$ records takes at most $g$ pairings. We choose the order as follows. Suppose $j$ nodes with records are left. Until this number drops to $j/2$, there is always a node with at most $4M_0/j$ records, because every record has two ends. We keep a list of all nodes with at most this many records and update it with every change. So halving the number of nodes costs $O(M_0)$ steps. After $O(\log M_0)=O(\kappa)$ halvings all nodes are eliminated. Finally we sort the remaining $O(\sigma)$ records by their two ends and add up those with the same ends, in $O(\sigma\kappa)$ steps. This gives $J'$ and then $J$.
\end{proof}

\subsection{Copying names}\label{sec:names}

We now fix how sides are chosen. Every vertex has a name. The rounds go through the bits of the names. The current bit of the name of a vertex decides its side. After the split, each vertex copies the name of a random partner. By \Cref{lem:pairing}(c), all vertices choose marked partners with probability at least $1/8$, if they use a common random number. In that case all names in a child agree on the current bit.

\begin{algorithm}[ht]
\caption{One stage of $K$ rounds}\label{alg:stage}
\KwIn{The current candidates, the degrees $d$, and the forest $\mathcal F_i$.}
\KwOut{Refined candidates.}
give all $v\in V_+$ distinct names of $\kappa$ bits, and let the current bit be the first one\;
\For{$K$ rounds}{
 put $v\in V_+$ on the left side if the current bit of its name is $0$, and on the right side if it is $1$\;
 split all candidates with factor $\Lambda$ and weight $d(v)$ on the side of $v$ (\Cref{lem:onesplit})\;
 compute the matrix $J$ of \Cref{lem:pairing}\;
 draw a uniform multiple $\omega$ of $2^{-128\kappa}$ in $[0,1)$\;
 \For{all $v\in V_+$ simultaneously}{
  choose $v'$ with probability $J_{vv'}/\bar d_v$: order the entries of row $v$ with marked $v'$ first, and take the first one at which the partial sum of $J_{vv'}/\bar d_v$ exceeds $\omega$\;
  replace the name of $v$ by the old name of $v'$\;
 }
 replace the candidates by their children\;
 \lIf{$\omega<1/8$ and the current bit is not the last one}{move to the next bit}
}
\end{algorithm}

There are enough names since $n\le2^\kappa$. By \Cref{lem:pairing} the entries of $J$ are multiples of $2^{-64\kappa}/(2R)$, and $\bar d_v\le2^\kappa$ and $R\le2^{5\kappa+1}$ are powers of two. So all partial sums are multiples of $2^{-128\kappa}$, and the choice of $v'$ has exactly the stated probabilities.

\begin{definition}[Distance to constants]\label{def:distance}
For prices $z$ on $V$ and the candidates at some time during the transition from $\mathcal P_i$, let $\mu(z)$ be the minimum of $\sum_vd_i(v)\abs{z_v-c_v}$ over all vectors $c$ that are constant on every candidate.
\end{definition}

\begin{lemma}[One stage]\label{lem:stage}
Consider one stage (\Cref{alg:stage}) in the transition from $\mathcal P_i$ of \Cref{alg:tree}, with $p(\hat z)$ as in \Cref{def:copyprices}. Let $\hat z$ be prices on the nodes of $\mathcal F_i$ that are fixed before the random numbers of the stage are drawn, and let $z$ be their values on $V$. After the stage, $\E\mu(z)\le2\Gamma\,p(\hat z)+\abs z_H$.
\end{lemma}

\begin{proof}
\emph{Distance to the named vertex.} Every name is the original name of some vertex. For $v\in V_+$ let $\phi_j(v)$ be the vertex whose name $v$ carries after $j$ rounds, and let $\Delta_j=\sum_{v\in V_+}\bar d_v\abs{z_v-z_{\phi_j(v)}}$. So $\Delta_0=0$. If $v$ chooses $v'$ in round $j$, then $\phi_j(v)=\phi_{j-1}(v')$ and $\abs{z_v-z_{\phi_j(v)}}\le\abs{z_v-z_{v'}}+\abs{z_{v'}-z_{\phi_{j-1}(v')}}$. Taking the expectation over $\omega$, conditioned on the earlier rounds,
\begin{equation*}
 \E[\Delta_j]\le\sum_{v,v'}J_{vv'}\abs{z_v-z_{v'}}+\sum_{v'}\bar d_{v'}\abs{z_{v'}-z_{\phi_{j-1}(v')}}\le2\Lambda p(\hat z)+\Delta_{j-1} .
\end{equation*}
Here we used that the columns of $J$ sum to $\bar d_{v'}$, and \Cref{lem:pairing}(d). So $\E\Delta_K\le2K\Lambda p(\hat z)=2\Gamma p(\hat z)$.

\emph{Agreement.} Suppose $\omega<1/8$ in some round. By \Cref{lem:pairing}(c) and the order of the entries, every $v\in V_+$ chooses a marked partner in its own child. In a high child the marked vertices were on the right side, so all names in this child now have current bit $1$. In a low child they all have current bit $0$. Later rounds copy names only inside candidates, so the names in a candidate keep agreeing on this bit. If $\omega<1/8$ in at least $\kappa$ rounds, then the names in each candidate agree on all $\kappa$ bits, so they are equal. In this case let $c_v=z_{\phi_K(v)}$ on every candidate that meets $V_+$. This is constant on candidates, so $\mu(z)\le\sum_vd(v)\abs{z_v-z_{\phi_K(v)}}\le\Delta_K$.

\emph{Failure.} The events $\omega<1/8$ are independent with probability exactly $1/8$. Let $\Omega$ be the number of rounds in which they happen. Then
\begin{equation*}
 \Pr[\Omega<\kappa]\le2^\kappa\E2^{-\Omega}=2^\kappa\Bigl(\frac{15}{16}\Bigr)^{64\kappa}\le2^{-4\kappa} .
\end{equation*}
In this case we use a constant vector $c$ whose value is the price of one vertex. The graph $H$ is connected and its weights are at least one, so all prices differ by at most $\abs z_H$. Hence $\mu(z)\le d(V)\abs z_H\le2W\abs z_H$. Since $2W\cdot2^{-4\kappa}\le1$, the claim follows by adding the two cases.
\end{proof}

\subsection{The last split}\label{sec:lastsplit}

After the rounds, the prices inside each candidate are close to a common value on average. But the candidates may cut too many edges at some vertices. The last split repairs this. It moves vertices whose crossing degree $t$ is too large into the low part, and there we keep the old partition. We analyze lines~\ref{line:lastsplit} and~\ref{line:newpartition} of \Cref{alg:tree}. The left weights are $16t$, the right weights are $d=d_i$, and $\tau=16$. The hypotheses of \Cref{def:network} hold because $t(V)\le2W$ and $d(V)\le2W$.

\begin{lemma}\label{lem:copylast}
In the last split of a transition of \Cref{alg:tree}, which follows $m$ rounds that start from the single candidate $V$, we have $\mathcal G(\hat z)\le16\,p_\Lambda(\hat z)$ for all prices $\hat z$ on the nodes of $\mathcal F_i$.
\end{lemma}

\begin{proof}
The edges of $H$ contribute at most $16\abs z_H$. Consider the link above a group $C$ in $\mathcal F_i$. An edge of $H[T]$ that leaves $C\cap T$ is an edge of $\partial C$. So the capacities of the copies of this link, before the division by $R$, sum to at most
\begin{equation*}
 16w(\partial C)+16t(C)+d(C)\le(17+80m)w(\partial C)\le2\Lambda w(\partial C) .
\end{equation*}
Here we used \Cref{lem:rounddegree} with $m'=m$, \eqref{eq:degree}, and $\Lambda=512m$. After the division by $R=2Q_0$, the copies have total capacity at most $\Lambda w(\partial C)/Q_0$. Suppression in a copy joins links of the same capacity, so it does not increase the variation. Hence the links contribute at most $\Lambda\abs{\hat z}_{\mathcal F_i}/Q_0$.
\end{proof}

\begin{lemma}\label{lem:laststep}
Consider the last split of the transition from $\mathcal P_i$ to $\mathcal P_{i+1}$ in \Cref{alg:tree}.
\begin{enumerate}[label=(\alph*)]
\item Let $\zeta\ge0$ be prices on the nodes of the split network. Then
\begin{equation*}
 \sum_{v\in\Vhi}d_{i+1}(v)\zeta_v\le\frac18\sum_{v\in\Vhi}d_i(v)\zeta_v+\frac3{16}\,\mathcal G(\zeta) .
\end{equation*}
\item We have $d_{i+1}(V)\le\frac12d_i(V)$. So \Cref{alg:tree} makes fewer than $\kappa_0$ transitions.
\end{enumerate}
\end{lemma}

\begin{proof}
For part (a), let $v$ be a high vertex, and let $vv'$ be an edge that crosses $\mathcal P_{i+1}$. If $v$ and $v'$ are in different candidates, the edge is counted in $t(v)$. If they are in the same candidate $T$, then $v'$ is not high, since otherwise both would be in the block $T\cap\Vhi$. So the edge is in $E_{\mathrm{cut}}$. Hence the left side of the first inequality in \Cref{lem:balance} is at least $\frac34\cdot16\sum_{v\in\Vhi}d_{i+1}(v)\zeta_v$. The right side is at most $\frac54(\sum_{v\in\Vhi}d_i(v)\zeta_v+\mathcal G(\zeta))$. Dividing by $12$ gives the coefficients $\frac5{48}\le\frac18$ and $\frac5{48}\le\frac3{16}$.

For part (b), use all prices equal to one, so that $\mathcal G(\zeta)=0$. Part (a) gives $d_{i+1}(\Vhi)\le\frac18d_i(V)$. The second inequality of \Cref{lem:balance} gives $\frac34d_i(\Vlo)\le\frac54\cdot16\,t(\Vlo)$, so $d_i(\Vlo)\le27\,t(V)$. By \Cref{lem:rounddegree}, $t(V)\le2md_i(V)/\Lambda\le d_i(V)/128$. An edge that crosses $\mathcal P_{i+1}$ and has two low ends also crosses $\mathcal P_i$. An edge that crosses $\mathcal P_{i+1}$ and has a high end is counted at most twice in $d_{i+1}(V)$ and at least once in $d_{i+1}(\Vhi)$. So
\begin{equation*}
 d_{i+1}(V)\le d_i(\Vlo)+2d_{i+1}(\Vhi)\le\Bigl(\frac{27}{128}+\frac28\Bigr)d_i(V)<\frac12d_i(V) .
\end{equation*}
We have $d_1(V)=2W$, and $d_i(V)$ is an integer. If transition $i$ is made, then $1\le d_i(V)\le2W/2^{i-1}$, so $i\le2+\log_2W<\kappa_0$.
\end{proof}

\Cref{def:network} asks for at most $\kappa$ partitions. This holds in every transition of \Cref{alg:tree}. Indeed, the bound $i<\kappa_0\le\kappa$ for transition $i$ follows from \Cref{lem:laststep}(b) for the earlier transitions, whose networks satisfy the definition by induction.

The next lemma measures how the degrees grow when we pass to the new partition, in a way that will telescope.

\begin{definition}[New degrees]\label{def:newdegree}
For the transition from $\mathcal P_i$ to $\mathcal P_{i+1}$ and $v\in V$, let $\dnew_i(v)$ be the total weight of the edges at $v$ that cross $\mathcal P_{i+1}$ but not $\mathcal P_i$.
\end{definition}

\begin{lemma}\label{lem:growth}
Consider the transition from $\mathcal P_i$ to $\mathcal P_{i+1}$ in \Cref{alg:tree}. For all prices $\hat z\ge0$ on the nodes of $\mathcal F_i$, with values $z$ on $V$,
\begin{equation*}
 (\dnew_i+d_{i+1}-d_i)^\top z\le14\,p_\Lambda(\hat z) .
\end{equation*}
\end{lemma}

\begin{proof}
Let $\zhi$ be equal to $z$ on $\Vhi$ and zero on $\Vlo$. Consider the edges that cross $\mathcal P_{i+1}$ and have a high end. If $v$ is a high end of such an edge and $v'$ is the other end, then $z_{v'}\le z_v+\abs{z_v-z_{v'}}$. So the sum of $w_{vv'}(z_v+z_{v'})$ over these edges is at most $2d_{i+1}^\top\zhi+\abs z_H$.

Every edge that is counted in $\dnew_i$ has a high end, because an edge with two low ends that crosses $\mathcal P_{i+1}$ also crosses $\mathcal P_i$. So $(\dnew_i)^\top z\le2d_{i+1}^\top\zhi+\abs z_H$. An edge that is counted in $d_{i+1}$ either has a high end, or it has two low ends and crosses $\mathcal P_i$. So $d_{i+1}^\top z\le d_i^\top(z-\zhi)+2d_{i+1}^\top\zhi+\abs z_H$. Adding both bounds and subtracting $d_i^\top z$ gives
\begin{equation*}
 (\dnew_i+d_{i+1}-d_i)^\top z\le4d_{i+1}^\top\zhi+2\abs z_H-d_i^\top\zhi .
\end{equation*}
By \Cref{lem:laststep}(a) for the prices $\hat z$ on the copies and by \Cref{lem:copylast}, $d_{i+1}^\top\zhi\le\frac18d_i^\top\zhi+3p_\Lambda(\hat z)$. So the right side is at most $12p_\Lambda(\hat z)+2\abs z_H\le14p_\Lambda(\hat z)$.
\end{proof}

\subsection{The extension of a fixed price vector}\label{sec:onecut}

We now define the extension rule. A block that consists of low vertices keeps the price of its old top. A block of high vertices gets the average of the original prices in its candidate.

\begin{definition}[Extended prices]\label{def:fprices}
Let $z$ be prices on $V$. Define vectors $f_1,f_2,\ldots$ on $V$, where $f_i$ is constant on every block of $\mathcal P_i$, as follows. Let $f_1=z$. In the transition from $\mathcal P_i$ to $\mathcal P_{i+1}$, let $f_{i+1}(v)=f_i(v)$ for $v\in\Vlo$. For $v\in\Vhi$ in the candidate $T$ of the last split, let $f_{i+1}(v)$ be the average $\sum_{v'\in T}d_i(v')z_{v'}/d_i(T)$, or the price $z_{v'}$ of the first vertex $v'$ of $T$ if $d_i(T)=0$.

If $f_j$ is constant on a set $C$, we write $f_j[C]$ for this constant. The node of $\mathcal F_i$ that belongs to a group $C$ at level $j\le i$ gets the price $f_j[C]$. We write $\hat z_i$ for these prices on $\mathcal F_i$ and $\mathcal C_i=\abs{\hat z_i}_{\mathcal F_i}$ for their variation.

If \Cref{alg:tree} stops with $\mathcal P_i$ for some $i<\kappa_0$, we repeat this partition until the index is $\kappa_0$, and we call all vertices low in the added transitions. So $\mathcal P_i$, $f_i$, and $\mathcal C_i$ are defined for all $i\le\kappa_0$.
\end{definition}

The prices on $\mathcal F_i$ are well defined, since a group at level $j$ is contained in a block of $\mathcal P_j$. The next lemma reduces our goal to a bound on $\mathcal C_{\kappa_0}$.

\begin{lemma}\label{lem:fixedindex}
For every outcome of \Cref{alg:tree}, its output has an extension rule $\mathcal E$ such that $\abs{\mathcal Ez}_{\mathcal T}\le\mathcal C_{\kappa_0}$ for every price vector $z$, with $\mathcal C_{\kappa_0}$ as in \Cref{def:fprices} for this $z$.
\end{lemma}

\begin{proof}
Let the algorithm stop with $\mathcal P_i$. For fixed partitions the prices $\hat z_i$ are linear in $z$, and they agree with $z$ at the leaves because $f_1=z$. Suppression only removes nodes. So the prices on the remaining nodes form an extension rule for the output, and their variation is at most $\mathcal C_i$. An added transition changes no price, and it adds a node with the same price and the same leaf set $V$ above the root. The new link has weight $w(\partial V)=0$. So $\mathcal C_{\kappa_0}=\mathcal C_i$.
\end{proof}

It remains to bound $\E\mathcal C_{\kappa_0}$. A first idea is to bound the cost of each new layer separately. This fails, because later partitions cut old groups into smaller ones and add new boundary to old links. We control this effect by a potential that remembers how far the price has moved on each leaf path.

\begin{definition}[Potential]\label{def:potential}
For fixed prices $z$ and the vectors of \Cref{def:fprices}, let $y_i(v)=\abs{z_v-f_{i+1}(v)}$ for the high vertices $v$ of the last split in the transition from $\mathcal P_i$ to $\mathcal P_{i+1}$, and let $y_i(v)=0$ for the low ones. For $v\in V$ let
\begin{equation*}
 \rho_i(v)=\abs{z_v-f_i(v)},\qquad Y_i(v)=\sum_{j<i}y_j(v),\qquad\ell_i(v)=\sum_{j<i}\abs{f_{j+1}(v)-f_j(v)} .
\end{equation*}
The \emph{potential} is $\Phi_i=\mathcal C_i+d_i^\top(\rho_i+2Y_i)$.
\end{definition}

So $\ell_i(v)$ is the length of the leaf path of $v$ in $\mathcal F_i$, measured in prices, and $\rho_i(v)$ is the cost of closing this path at the original price of $v$. We first bound $y_i$ by numbers that we already control. The bounds hold for every outcome of the random numbers, so that \Cref{sec:all} can use them too.

\begin{lemma}\label{lem:yi}
Let $z$ be prices on $V$ and let $i<\kappa_0$. For every outcome of \Cref{alg:tree}, let $\mu_i$ be the number $\mu(z)$ after the rounds of the transition from $\mathcal P_i$, or zero if this is an added transition. Then
\begin{enumerate}[label=(\alph*)]
\item $d_i^\top y_i\le2\mu_i$,
\item $d_{i+1}^\top y_i\le\frac18d_i^\top y_i+3\,p_\Lambda(\hat z_i)$, and
\item $\abs{y_i}_H\le\abs z_H+d_{i+1}^\top y_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
In an added transition all vertices are low, so $y_i=0$. So consider an actual transition.

(a) On a candidate $T$ with $d_i(T)>0$, let $c_T$ be the average in \Cref{def:fprices}. For every number $c$ we have $d_i(T)\abs{c_T-c}\le\sum_{v\in T}d_i(v)\abs{z_v-c}$, so $\sum_{v\in T}d_i(v)\abs{z_v-c_T}\le2\sum_{v\in T}d_i(v)\abs{z_v-c}$. Now sum over the candidates.

(b) In the copy of $\mathcal F_i$ for a candidate $T$ of the last split, give each node the price $\abs{\hat z-f_{i+1}[T\cap\Vhi]}$, where $\hat z$ is its price under $\hat z_i$. If $T\cap\Vhi$ is empty, use any constant in place of $f_{i+1}[T\cap\Vhi]$. These prices are nonnegative, and their values on $\Vhi$ are $y_i$. Taking absolute differences from a constant does not increase price differences inside a copy. So their variation in the network is at most $\mathcal G(\hat z_i)\le16p_\Lambda(\hat z_i)$ by \Cref{lem:copylast}. Now \Cref{lem:laststep}(a) gives the claim, because $y_i$ is zero on $\Vlo$.

(c) If both ends $v,v'$ of an edge are in the same block of $\mathcal P_{i+1}$, then $\abs{y_i(v)-y_i(v')}\le\abs{z_v-z_{v'}}$, because both are low, or both are high in the same candidate. Otherwise the edge crosses $\mathcal P_{i+1}$ and $\abs{y_i(v)-y_i(v')}\le y_i(v)+y_i(v')$. Summing over all edges gives the claim.
\end{proof}

The next lemma bounds the change of the potential in one transition.

\begin{lemma}\label{lem:potential}
For all prices $z$ on $V$, every $i<\kappa_0$, and every outcome of \Cref{alg:tree},
\begin{enumerate}[label=(\alph*)]
\item $\abs{f_{i+1}-f_i}+\rho_{i+1}\le\rho_i+2y_i$ and $\ell_i+\rho_i\le2Y_i$ at every vertex, and
\item $\Phi_{i+1}-\Phi_i\le2(\dnew_i+d_{i+1}-d_i)^\top Y_i+2(d_i+2d_{i+1})^\top y_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
For part (a), if $v\in\Vlo$, then $f_{i+1}(v)=f_i(v)$ and the first claim holds with equality. If $v\in\Vhi$, then $\abs{f_{i+1}(v)-f_i(v)}\le y_i(v)+\rho_i(v)$ and $\rho_{i+1}(v)=y_i(v)$. This is the first claim. The second claim holds for $i=1$, where both sides are zero. Since $\ell_{i+1}+\rho_{i+1}=\ell_i+\abs{f_{i+1}-f_i}+\rho_{i+1}\le\ell_i+\rho_i+2y_i$, it follows by induction.

For part (b), write $\mathcal C_i$ as a sum over vertices. For $j<i$ let $D_{i,j}(v)$ be the weight of the edges at $v$ that leave the group at level $j$ of $\mathcal F_i$ that contains $v$. The weight $w(\partial C)$ of the link above a group $C$ is the sum of $D_{i,j}(v)$ over $v\in C$. So
\begin{equation*}
 \mathcal C_i=\sum_{v\in V}\sum_{j<i}D_{i,j}(v)\abs{f_{j+1}(v)-f_j(v)} .
\end{equation*}
Now pass from $\mathcal F_i$ to $\mathcal F_{i+1}$. The group of $v$ at level $j<i$ changes from $C$ to $C\cap B$, where $B$ is the block of $\mathcal P_{i+1}$ that contains $v$. An edge at $v$ that leaves $C\cap B$ but not $C$ has both ends in $C$, so it does not cross $\mathcal P_i$, and it crosses $\mathcal P_{i+1}$. So $D_{i+1,j}\le D_{i,j}+\dnew_i$ for $j<i$. At level $i$ the group of $v$ in $\mathcal F_{i+1}$ is the intersection of its blocks in $\mathcal P_i$ and $\mathcal P_{i+1}$. So $D_{i+1,i}\le d_i+\dnew_i$. This gives
\begin{equation*}
 \mathcal C_{i+1}\le\mathcal C_i+(\dnew_i)^\top\ell_i+(d_i+\dnew_i)^\top\abs{f_{i+1}-f_i} .
\end{equation*}
Also $d_{i+1}\le d_i+\dnew_i$. Hence, using part (a) twice,
\begin{align*}
 \mathcal C_{i+1}+d_{i+1}^\top\rho_{i+1}
 &\le\mathcal C_i+(\dnew_i)^\top\ell_i+(d_i+\dnew_i)^\top\bigl(\abs{f_{i+1}-f_i}+\rho_{i+1}\bigr)\\
 &\le\mathcal C_i+(\dnew_i)^\top\ell_i+(d_i+\dnew_i)^\top(\rho_i+2y_i)\\
 &\le\mathcal C_i+d_i^\top\rho_i+2(\dnew_i)^\top Y_i+2(d_i+\dnew_i)^\top y_i .
\end{align*}
Add $2d_{i+1}^\top Y_{i+1}=2d_{i+1}^\top(Y_i+y_i)$ on both sides, subtract $\Phi_i$, and use $\dnew_i\le d_{i+1}$. This gives part (b).
\end{proof}

To use \Cref{lem:potential}(b) we need a bound on the term with $Y_i$. We get it from \Cref{lem:growth}, after we extend $Y_i$ to the forest.

\begin{lemma}\label{lem:increment}
For every outcome of \Cref{alg:tree}, all prices $z$ on $V$, and every $i<\kappa_0$, the potential of \Cref{def:potential} satisfies
\begin{equation*}
 \Phi_{i+1}-\Phi_i\le28\Bigl(\sum_{j<i}\abs{y_j}_H+\frac{\Lambda(i-1)}{Q_0}\mathcal C_i\Bigr)+2(d_i+2d_{i+1})^\top y_i .
\end{equation*}
\end{lemma}

\begin{proof}
In an added transition all degrees in \Cref{lem:potential}(b) are zero, so $\Phi_{i+1}\le\Phi_i$. So consider an actual transition. By \Cref{lem:potential}(b) it suffices to bound $(\dnew_i+d_{i+1}-d_i)^\top Y_i$.

We extend $Y_i$ to the nodes of $\mathcal F_i$. For $j<i$, extend $y_j$ as follows. A node of $\mathcal F_i$ at a level $l\le j$ with group $C$ lies below a group at level $j+1$. This upper group is contained in a block of $\mathcal P_{j+1}$, so it consists of high vertices or of low vertices of transition $j$. In the first case the node gets the price $\abs{f_l[C]-f_{j+1}[C]}$, and in the second case it gets zero. All nodes at levels above $j$ get the price zero. On $V$, at level $1$, this is $y_j$. On a link between the levels $l$ and $l+1$ with $l\le j$ and lower group $C$, the price difference is at most $\abs{f_{l+1}[C]-f_l[C]}$. For $l<j$ both ends lie below the same group at level $j+1$. So they are in the same case and have the same value of $f_{j+1}$, and the bound follows from the triangle inequality. For $l=j$ it holds because the upper node has price zero. So the variation of this extension on $\mathcal F_i$ is at most $\mathcal C_i$.

Let $\hat Y$ be the sum of these extensions over $j<i$. It is nonnegative, equals $Y_i$ on $V$, and has variation at most $(i-1)\mathcal C_i$ on $\mathcal F_i$. So $p_\Lambda(\hat Y)\le\sum_{j<i}\abs{y_j}_H+\Lambda(i-1)\mathcal C_i/Q_0$. Now \Cref{lem:growth} for $\hat Y$ gives $(\dnew_i+d_{i+1}-d_i)^\top Y_i\le14p_\Lambda(\hat Y)$.
\end{proof}

\begin{lemma}\label{lem:variation}
Consider \Cref{alg:tree} with $m=K$. For all fixed prices $z$ on $V$ and every $i\le\kappa_0$, the variation $\mathcal C_i$ of \Cref{def:fprices} satisfies $\E\mathcal C_i\le Q_0\abs z_H$.
\end{lemma}

\begin{proof}
We use induction on $i$. For $i=1$ the forest has no links, so $\mathcal C_1=0$. Let $i\ge2$, and suppose the claim holds for all smaller indices.

\emph{Bounds for one transition.} Let $j<i$. By the induction hypothesis, $\E p(\hat z_j)\le2\abs z_H$ and $\E p_\Lambda(\hat z_j)\le(1+\Lambda)\abs z_H$. The prices $\hat z_j$ are determined before the random numbers of transition $j$ are drawn, and there is only one stage. So \Cref{lem:stage}, conditioned on the past, gives the next bound, where $\mu_j=0$ in an added transition. We have $\E\mu_j\le2\Gamma\E p(\hat z_j)+\abs z_H\le(4\Gamma+1)\abs z_H$. With \Cref{lem:yi} and $A=128\Gamma$ we get
\begin{align*}
 \E d_j^\top y_j&\le(8\Gamma+2)\abs z_H\le A\abs z_H,\\
 \E d_{j+1}^\top y_j&\le\bigl(\Gamma+\tfrac14+3+3\Lambda\bigr)\abs z_H\le\tfrac14A\abs z_H,\\
 \E\abs{y_j}_H&\le\bigl(1+\tfrac14A\bigr)\abs z_H\le A\abs z_H .
\end{align*}

\emph{Sum.} We insert these bounds and the induction hypothesis into \Cref{lem:increment}. Since $\Lambda\le A$, for every $j<i$
\begin{equation*}
 \E(\Phi_{j+1}-\Phi_j)\le28(j-1)(A+\Lambda)\abs z_H+3A\abs z_H\le56jA\abs z_H .
\end{equation*}
Since $\mathcal C_1=0$, $\rho_1=0$, and $Y_1=0$, we have $\Phi_1=0$. Hence
\begin{equation*}
 \E\mathcal C_i\le\E\Phi_i\le56A\abs z_H\sum_{j<i}j\le56\kappa^2A\abs z_H\le Q_0\abs z_H,
\end{equation*}
because $i\le\kappa_0\le\kappa$ and $Q_0=1024\kappa^2A$.
\end{proof}

\subsection{Proof of the linear extension lemma}\label{sec:forestproof}

The next lemma collects what we know about the output and the cost of the algorithm. It holds for both choices of $m$ in \Cref{def:treeparams}.

\begin{lemma}\label{lem:treecost}
For every outcome, \Cref{alg:tree} returns a cut tree of $H$ in which every node with children has at least two of them and in which every leaf has at most $\kappa_0$ nonroot nodes above it, including itself. It takes $O(m\sigma\kappa^4Q_0)$ word operations on words of $\Omega(\kappa)$ bits and uses at most $128m\kappa^2$ random bits.
\end{lemma}

\begin{proof}
By \Cref{lem:laststep}(b), the algorithm stops with a partition $\mathcal P_i$ with one block, where $i\le\kappa_0$. After suppression the forest $\mathcal F_i$ is a cut tree in which every node with children has at least two. Every leaf has at most one node per level above it, including itself.

There are at most $\kappa$ transitions, and each has $m+1$ splits. By \Cref{lem:onesplit} each split takes $O(\sigma\kappa^3Q_0)$ word operations. This gives the bound on the time, because the other work is smaller. The groups of $\mathcal F_i$ and the restricted copies are found by bucket sort on pairs of block numbers, level by level from the top and starting with the candidate, in $O(n\kappa)$ time per split. By \Cref{lem:pairing} the matrix $J$ takes $O(\sigma\kappa)$ steps on numbers with $O(\kappa)$ bits, and sampling takes linear time in its number of entries. Each round uses $128\kappa$ random bits, and there are at most $m\kappa$ rounds.
\end{proof}

\begin{proof}[Proof of \Cref{lem:forest}]
Run \Cref{alg:tree} with $m=K=64\kappa$. \Cref{lem:treecost} gives the properties of the tree and the number $O(\kappa^3)$ of random bits. Since $Q_0=2^{38}\kappa^4$, it also gives the time bound $O(m\sigma\kappa^4Q_0)=O(\sigma\kappa^9)$. The extension rule is the one of \Cref{lem:fixedindex}. By \Cref{lem:variation} for $i=\kappa_0$, the expectation of its variation is at most $Q_0\abs z_H$.
\end{proof}

The algorithm does not need the extension rule, but the rule can also be written down in $O(n\kappa)$ space. For every transition we store, for each candidate, the list of its vertices with the weights of the average in \Cref{def:fprices}. The price of a low block is a pointer to the price of its old top.

\appendix
\section{Cuts for All Demands at Once}\label{sec:all}

The main algorithm needs tests that work in expectation for one fixed price vector. In this appendix we show that a longer version of the same construction works for all price vectors at once with high probability. By duality the leaf sets of the tree then form a congestion approximator. This gives the guarantees of Wice's static congestion approximator~\cite[Theorem~A.1 and Lemma~3.2]{Wice2026}. Only \Cref{cor:weights} is used later, in \Cref{sec:inter}. The main theorem does not depend on this appendix.

The change to the algorithm is small. Every transition now makes $K$ stages instead of one, so that each transition fails for a fixed price vector only with probability $2^{-K}$. The harder step is to go from one fixed price vector to all of them, because there are infinitely many. We show that whenever the extension rule is bad for some price vector, it is also bad for the indicator vector of a set from a short fixed list.

\begin{theorem}\label{thm:all}
Let $H$ be a graph with parameters as in \Cref{def:treeparams} with $m=K^2$. So $\Lambda=512K^2$ and $Q_0=2^{44}\kappa^5$. Let $q=64\kappa Q_0=2^{50}\kappa^6$. Then \Cref{alg:tree} computes a cut tree $\mathcal T$ of $H$ in $\sigma\kappa^{O(1)}$ bit operations such that every node with children has at least two of them and every leaf has at most $\kappa_0$ nonroot nodes above it, including itself. For every outcome let $\mathcal E$ be an extension rule as in \Cref{lem:fixedindex}. With probability at least $1-2^{-10\kappa}$ it satisfies $\abs{\mathcal Ez}_{\mathcal T}\le q\abs z_H$ for all price vectors $z$ simultaneously.
\end{theorem}

All lemmas of \Cref{sec:static} hold for both choices of $m$ in \Cref{def:treeparams}, except for \Cref{lem:variation,lem:forest}, which are stated for $m=K$. In particular, the properties of the tree in \Cref{thm:all} follow from \Cref{lem:treecost}. With words of $\Theta(\kappa)$ bits, a word operation takes $O(\kappa)$ bit operations. So \Cref{lem:treecost} with $m=2^{12}\kappa^2$ and $Q_0=2^{44}\kappa^5$ also gives the time bound $O(\sigma\kappa^{12})$. It remains to bound the failure probability. We do this in three steps.

\subsection{One fixed price vector}\label{sec:allone}

\begin{lemma}\label{lem:allfixed}
Let $z$ be a fixed price vector. In the setting of \Cref{thm:all}, $\abs{\mathcal Ez}_{\mathcal T}\le Q_0\abs z_H$ holds with probability at least $1-\kappa2^{-K}$.
\end{lemma}

\begin{proof}
Consider the transition from $\mathcal P_i$ and the number $\mu(z)$ of \Cref{def:distance}. It does not increase from stage to stage, because $d_i$ is fixed during the transition and candidates are only refined. By \Cref{lem:stage}, the expectation of $\mu(z)$ after a stage, conditioned on the past, is at most $2\Gamma p(\hat z_i)+\abs z_H\le3\Gamma p(\hat z_i)$. By Markov's inequality, it exceeds $16\Gamma p(\hat z_i)$ with conditional probability at most $1/2$. So after $K$ stages, $\mu(z)>16\Gamma p(\hat z_i)$ holds with probability at most $2^{-K}$. There are at most $\kappa$ transitions. So with probability at least $1-\kappa2^{-K}$, the number $\mu_i$ of \Cref{lem:yi} is at most $16\Gamma p(\hat z_i)$ for every $i<\kappa_0$. We assume this from now on.

We show $\mathcal C_i\le Q_0\abs z_H$ for all $i\le\kappa_0$ by induction on $i$. This gives the claim by \Cref{lem:fixedindex}. For $i=1$ we have $\mathcal C_1=0$. Let $i\ge2$, and suppose the bound holds for all smaller indices. Let $j<i$. Then $p(\hat z_j)\le2\abs z_H$ and $p_\Lambda(\hat z_j)\le(1+\Lambda)\abs z_H$. By \Cref{lem:yi},
\begin{align*}
 d_j^\top y_j&\le2\cdot32\Gamma\abs z_H\le A\abs z_H,\\
 d_{j+1}^\top y_j&\le(8\Gamma+3+3\Lambda)\abs z_H\le\tfrac14A\abs z_H,\\
 \abs{y_j}_H&\le\bigl(1+\tfrac14A\bigr)\abs z_H\le A\abs z_H .
\end{align*}
With \Cref{lem:increment} and $\Lambda\le A$ we get $\Phi_{j+1}-\Phi_j\le28(j-1)(A+\Lambda)\abs z_H+3A\abs z_H\le56jA\abs z_H$. Since $\Phi_1=0$, summing over $j<i$ gives $\mathcal C_i\le\Phi_i\le56\kappa^2A\abs z_H\le Q_0\abs z_H$.
\end{proof}

\subsection{A short list of sets}\label{sec:alllist}

The next lemma turns a random price vector into a combination of indicator vectors from a fixed list. It uses the random partitions of C{\u{a}}linescu, Karloff, and Rabani~\cite{CKR2005} and of Fakcharoenphol, Rao, and Talwar~\cite{FRT2004}. We include the proof, since we need a statement about boundaries of cells. The list is used only in the analysis.

\begin{lemma}\label{lem:cells}
Let $H$ be as in \Cref{thm:all}, and let $z$ be a random price vector that takes finitely many values and always satisfies $\abs z_H=1$. Then there is a fixed list of at most $n^3$ nonempty vertex sets with the following property. With probability greater than $1/2$, the vector $z$ is a constant vector plus $\sum_X\alpha_X\ind X$, where the sum is over the sets $X$ of the list, and $\sum_X\abs{\alpha_X}w(\partial X)\le64\kappa$.
\end{lemma}

\begin{proof}
Let $\dist(u,v)=\E\abs{z_u-z_v}$. This function is symmetric, satisfies the triangle inequality, and $\sum_{uv}w_{uv}\dist(u,v)=\E\abs z_H=1$, where the sum is over the edges of $H$. If $\dist(u,v)=0$, then $z_u=z_v$ holds for all values of $z$.

\emph{Random maps.} Independently of $z$, order the vertices by a uniformly random permutation. For every integer $j$ choose a radius $r_j$ uniformly from $[2^j,2^{j+1})$, all independent. Let $g_j(v)$ be the first vertex $x$ in the order with $\dist(x,v)\le r_j$. We use the integers $j$ from $j_-$ to $j_+$, where $2^{j_-+1}$ is below all positive distances and $2^{j_+}$ is at least all distances. Then $\dist(g_{j_-}(v),v)=0$ for every $v$, and $g_{j_+}$ is constant.

\emph{Separation.} We claim that for all $u,v$
\begin{equation}\label{eq:separation}
 \sum_j2^j\Pr[g_j(u)\ne g_j(v)]\le\kappa\,\dist(u,v) .
\end{equation}
For a vertex $x$ let $I_x$ be the interval from the smaller to the larger one of $\dist(u,x)$ and $\dist(v,x)$, without its larger end. Its length is at most $\dist(u,v)$. Number the vertices $x_1,\ldots,x_n$ such that the smaller of the two distances is nondecreasing. If $g_j(u)\ne g_j(v)$, let $x_l$ be the first vertex in the random order that is within distance $r_j$ of $u$ or $v$. It is within this distance of only one of them, since otherwise $g_j(u)=g_j(v)=x_l$. So $r_j\in I_{x_l}$. The smaller of the two distances is at most $r_j$ for $x_l$, and it is no larger for $x_1,\ldots,x_{l-1}$. So these vertices are also within distance $r_j$ of $u$ or $v$, and $x_l$ comes before them in the order. This has probability at most $1/l$, independently of $r_j$. The probability of $r_j\in I_{x_l}$ is the length of $I_{x_l}\cap[2^j,2^{j+1})$ divided by $2^j$. So for fixed $l$ and $j$, the probability that $x_l$ is this first vertex is at most $1/l$ times this quotient. The intervals $[2^j,2^{j+1})$ are disjoint. So if we multiply by $2^j$ and sum over $j$, we get at most $\dist(u,v)/l$ for each $l$. Since $\sum_{l=1}^n1/l\le\kappa$, the claim follows.

\emph{Cells.} For every $v$ we have $z_v=z_{g_{j_-}(v)}$, and therefore
\begin{equation*}
 z_v=z_{g_{j_+}(v)}+\sum_{j=j_-}^{j_+-1}\bigl(z_{g_j(v)}-z_{g_{j+1}(v)}\bigr) .
\end{equation*}
The first term is the same for all $v$. For fixed $j$, the term in the sum depends only on the pair $(g_j(v),g_{j+1}(v))$. The nonempty sets of vertices with a common pair are called \emph{cells} of level $j$. So $z$ is a constant plus a combination of the indicator vectors of cells, and a cell with pair $(x,x')$ has coefficient $z_x-z_{x'}$. We omit levels with $g_j=g_{j+1}$. The map $g_j$ depends only on the order and on the set of pairs with distance at most $r_j$. This set grows with $j$, so there are at most $n^2$ levels at which the map changes. Each level has at most $n$ cells. So there are at most $n^3$ cells.

\emph{Cost.} Fix the maps, and take the expectation over $z$. The coefficient of a cell with pair $(x,x')$ has expected magnitude $\dist(x,x')$. For any $v$ in the cell this is at most $\dist(x,v)+\dist(v,x')\le r_j+r_{j+1}\le6\cdot2^j$. The boundaries of the cells of level $j$ have total weight equal to twice the weight of the edges whose ends lie in different cells. The ends $u,v$ of such an edge are separated by $g_j$ or by $g_{j+1}$. Now take the expectation over the maps as well. By \eqref{eq:separation} the total expected cost is at most
\begin{equation*}
 \sum_{uv}w_{uv}\sum_j12\cdot2^j\bigl(\Pr[g_j(u)\ne g_j(v)]+\Pr[g_{j+1}(u)\ne g_{j+1}(v)]\bigr)\le12\Bigl(1+\frac12\Bigr)\kappa\sum_{uv}w_{uv}\dist(u,v)=18\kappa .
\end{equation*}
So there are fixed maps for which the expected cost over $z$ is at most $18\kappa$. The list consists of the cells of these maps. By Markov's inequality the cost exceeds $64\kappa$ with probability at most $18/64<1/2$.
\end{proof}

\subsection{All price vectors}\label{sec:allall}

\begin{proof}[Proof of \Cref{thm:all}]
Let $\beta$ be the probability that $\abs{\mathcal Ez}_{\mathcal T}>q\abs z_H$ for some $z$, and suppose $\beta>0$. The algorithm uses a bounded number of random bits, so there are finitely many outcomes. For every bad outcome choose one such vector $z$ by a fixed rule. It satisfies $\abs z_H>0$. Indeed, if $\abs z_H=0$, then $z$ is constant because $H$ is connected. Then all prices in \Cref{def:fprices} are equal, so $\mathcal C_{\kappa_0}=0$ and $\abs{\mathcal Ez}_{\mathcal T}=0$ by \Cref{lem:fixedindex}. So we may scale the chosen vector such that $\abs z_H=1$.

Under the distribution conditioned on a bad outcome, $z$ is a random vector as in \Cref{lem:cells}. Take the list of this lemma. Consider a bad outcome for which $z$ has the stated representation. If $\abs{\mathcal E\ind X}_{\mathcal T}\le Q_0w(\partial X)$ for all sets $X$ of the list, then by linearity of $\mathcal E$, by the triangle inequality, and since the extension of a constant vector has variation zero,
\begin{equation*}
 \abs{\mathcal Ez}_{\mathcal T}\le\sum_X\abs{\alpha_X}\,\abs{\mathcal E\ind X}_{\mathcal T}\le Q_0\sum_X\abs{\alpha_X}w(\partial X)\le64\kappa Q_0=q .
\end{equation*}
This contradicts the choice of $z$. So some set $X$ of the list violates its bound. Since $\abs{\ind X}_H=w(\partial X)$, \Cref{lem:allfixed} says that a fixed $X$ violates it with probability at most $\kappa2^{-K}$. The list is fixed, so $\beta/2\le n^3\kappa2^{-K}$. Since $n\le2^{\kappa-16}$ and $K=64\kappa$, we get $\beta\le2n^3\kappa2^{-K}\le2^{-10\kappa}$.
\end{proof}

\subsection{Congestion approximators}\label{sec:approximator}

\begin{definition}[Congestion approximator]\label{def:approximator}
Let $H$ be a connected graph with vertex set $V$ and edge weights $w$. A \emph{demand} is a vector $e$ on $V$ with $e(V)=0$. A family $\mathcal X$ of nonempty proper vertex sets is a \emph{$q$-congestion approximator} if the following holds for every demand $e$ with $\abs{e(X)}\le w(\partial X)$ for all $X\in\mathcal X$. There is a flow in $H$ with net inflow $e(v)$ at every vertex $v$ whose amount on every edge $uv$ is at most $q\,w_{uv}$ in magnitude.
\end{definition}

\begin{corollary}\label{cor:approximator}
Whenever the bound of \Cref{thm:all} holds for all $z$, the leaf sets $C_x$ of the nonroot nodes $x$ of $\mathcal T$ form a $q$-congestion approximator. This family is laminar, which means that any two of its sets are disjoint or one contains the other. It contains all sets with one vertex, and has at most $\kappa_0$ sets that contain any given vertex.
\end{corollary}

\begin{proof}
Every node of $\mathcal T$ with children has at least two of them, and $n\ge2$. So every $C_x$ with $x$ nonroot is a nonempty proper subset of $V$, and every leaf is a nonroot node. The claims about the family follow, because the sets are the leaf sets of the nodes of a tree and every leaf has at most $\kappa_0$ nonroot nodes above it. For the first claim, let $e$ be a demand with $\abs{e(C_x)}\le w(\partial C_x)$ for all nonroot nodes $x$. Let $X$ be a vertex set and $\hat z=\mathcal E\ind X$, and write $x'$ for the parent of a nonroot node $x$. For every vertex $v$ the price differences along the path from the root to $v$ add up to the price of $v$ minus the price of the root. Since $e(V)=0$, the price of the root does not contribute, and
\begin{equation*}
 \abs{e(X)}=\Bigl\lvert\sum_ve(v)(\ind X)_v\Bigr\rvert=\Bigl\lvert\sum_x(\hat z_x-\hat z_{x'})e(C_x)\Bigr\rvert\le\abs{\hat z}_{\mathcal T}\le q\,w(\partial X) .
\end{equation*}

This condition for all $X$ implies that a flow exists, by the max-flow min-cut theorem~\cite[Section~1]{FordFulkerson1956}. To see this, replace each edge of $H$ by two opposite arcs of capacity $q$ times its weight. Add a source with an arc of capacity $-e(v)$ to every $v$ with $e(v)<0$, and a sink with an arc of capacity $e(v)$ from every $v$ with $e(v)>0$. Let $\Sigma$ be the sum of $-e(v)$ over all $v$ with $e(v)<0$. The cut formed by the source and a set $X\subseteq V$ has capacity $\Sigma+e(X)+q\,w(\partial X)\ge\Sigma$. So there is a flow of value $\Sigma$. It uses all arcs at the source and at the sink fully. After we cancel opposite amounts on each edge, it has the required net inflows and magnitudes.
\end{proof}

If $H$ has only one vertex, then there are no nonzero demands, and no sets are needed. For the second application we allow weights that are not integral, and we state the result in terms of tests.

\begin{corollary}\label{cor:weights}
Let $h\ge64$ and $N=2^h$. Let a connected graph of size $\sigma\le N$ with at least two vertices and with incidence matrix $\Bs$ be given. Let $a$ be positive edge weights in $[N^{-21},N^{21}]$ that are multiples of $N^{-c}$ for an integer constant $c\ge21$. Let $\kappa$ be the least power of two with $\kappa\ge(c+23)h$, and let $q=2^{50}\kappa^6$. In $\sigma h^{O(1)}$ bit operations one can compute vertex sets $S_1,S_2,\ldots$ with nonempty boundaries, the numbers $a(\partial S_j)$, for every vertex the list of the sets that contain it, and for every edge the list of the sets whose boundary contains it. There are fewer than twice as many sets as vertices, and every vertex lies in at most $\kappa$ of them. With probability at least $1-N^{-10}$, for every price vector $\chi$ there is a vector $\pi$ such that
\begin{equation*}
 \chi-\sum_j\frac{\pi_j}{a(\partial S_j)}\ind{S_j}\text{ is constant}\qquad\text{and}\qquad\norm\pi_1\le q\norm{a\,\Bs^\top\chi}_1 .
\end{equation*}
\end{corollary}

\begin{proof}
Remove loops, and let $H$ be the resulting graph with the integral weights $w=N^ca$. Their total is at most $N^{c+22}$, so $\kappa_0\le17+\log_2(N+N^{c+22})\le(c+23)h\le\kappa$, where we used $h\ge64$. Hence we can apply \Cref{thm:all} with this $\kappa$, which gives a cut tree $\mathcal T$ and an extension rule $\mathcal E$. The failure probability is at most $2^{-10\kappa}\le N^{-10}$, and the bit operations are $\sigma\kappa^{O(1)}=\sigma h^{O(1)}$. The sets are the leaf sets $C_x$ of the nonroot nodes $x$. Every node with children has at least two of them. So there are fewer than twice as many sets as vertices, every set is nonempty and proper, and its boundary is nonempty because $H$ is connected. Every vertex lies in at most $\kappa_0\le\kappa$ sets. The lists of the edges are found by comparing the lists of their ends, and the numbers $a(\partial S_j)$ by adding over these lists, with $O(\sigma\kappa)$ additions.

Let $\hat\chi=\mathcal E\chi$, and let $\pi_x=a(\partial C_x)(\hat\chi_x-\hat\chi_{x'})$ for the parent $x'$ of $x$. For a vertex $v$, the sum of $\pi_x/a(\partial C_x)$ over the sets $C_x$ that contain $v$ telescopes along the path from the root to $v$. It equals $\chi_v$ minus the price of the root, which is the same for all $v$. Moreover, $\norm\pi_1=N^{-c}\abs{\hat\chi}_{\mathcal T}\le N^{-c}q\abs\chi_H=q\norm{a\,\Bs^\top\chi}_1$.
\end{proof}

\section{Reciprocal Refinement}\label{sec:inter}

Wice's algorithm is built around a subroutine that he calls potential refinement~\cite[Theorem~5.1]{Wice2026}. There the flow on an edge is the reciprocal of a potential difference plus an offset, and the subroutine reduces a symmetric error by a constant factor. Our main algorithm does not need this subroutine. In this appendix we show that our deterministic price calculation solves the same problem. The proof follows \Cref{sec:phase}. It is simpler in one respect, because the row rule can use an exact reciprocal pair. In \Cref{sec:tangent} we also relate the result to the convex objective in Wice's reduction~\cite[Theorems~3.1 and~4.1]{Wice2026}.

\subsection{The refinement theorem}\label{sec:refine}

\begin{definition}[Reciprocal flow and symmetric error]\label{def:reciprocal}
Let a connected directed graph with incidence matrix $\Bs$ and offsets $\eta$ on its edges be given. For prices $P$ with $\eta-\Bs^\top P>0$ let $X(P)=1/(\eta-\Bs^\top P)$. Let $P_*$ be prices with $\eta-\Bs^\top P_*>0$, and let $y=X(P_*)$ and $d=\Bs y$. For $x>0$ let $j_0(x)=x+1/x-2=(x-1)^2/x$. The \emph{symmetric error} of $P$ is
\begin{equation*}
 J_1(P)=\sum_ej_0\Bigl(\frac{y_e}{X_e(P)}\Bigr) .
\end{equation*}
\end{definition}

The function $j_0$ is convex on the positive numbers and satisfies $j_0(x)=j_0(1/x)$.

\begin{theorem}\label{thm:refine}
Let $h\ge64$ and $N=2^h$. In the setting of \Cref{def:reciprocal}, let $D\le N$ be a power of four that is at least the size of the graph, and let $G\in[N^{-110},D]$ be a power of four. Let $\eta$ be rational and let $P_0$ and $d$ be dyadic, all with $h^{O(1)}$ bits per entry. Suppose $\eta-\Bs^\top P_0>0$ and $J_1(P_0)\le G$, and all entries of $X(P_0)$ and $y$ lie in $[N^{-20},N^{20}]$. Given the graph, $h$, $\eta$, $d$, $P_0$, $D$, and $G$, one can compute dyadic prices $\bar P$ with $h^{O(1)}$ bits per entry in $Dh^{O(1)}$ bit operations such that, with probability at least $1-N^{-10}$, $\eta-\Bs^\top\bar P>0$ and $J_1(\bar P)<G/2048$.
\end{theorem}

Wice's bound is $J_1(\bar P)\le G/4$ with probability at least $1-h^{-6}$ in $Dh^{O(1)}$ work. His theorem also grounds the prices at a fixed vertex. This changes neither $\Bs^\top\bar P$ nor the error, so we may do the same. The bounds on $y$ are part of his setting, and our proof does not need them.

\begin{definition}[Data for the refinement]\label{def:refinedata}
In the setting of \Cref{thm:refine}, suppose the graph has at least two vertices. Let $X_0=X(P_0)$ and $t=\sqrt{G/D}$, which is a power of two with $t\le1$. Let $a_e$ be the largest power of two that is at most $X_{0,e}$. Compute the sets $S_j$ and the numbers $\kappa$ and $q$ from \Cref{cor:weights} for the weights $a$, with $c=21$. Let $V_j=2^{16}\up{a(\partial S_j)}$, and let $M$ be the test matrix of \Cref{def:tests}. Let
\begin{equation*}
 Q=2^{20}q,\qquad\alpha=2^{-16},\qquad\delta=2^{-21},\qquad\eps=\frac\delta{128Q},\qquad r_j=\frac{(d-\Bs X_0)(S_j)}{tV_j} .
\end{equation*}
The \emph{reciprocal rule} of an edge maps a real number $z$ to the pair
\begin{equation*}
 u=\frac{x-X_0}{ta},\qquad w=\frac a{tQ}\Bigl(\frac1{X_0}-l\Bigr),\qquad\text{with }l=\frac1x,
\end{equation*}
where $x>0$ is the number for which $u+w=z$. \Cref{lem:reciprocal} shows that it exists.

Finally, run the algorithm of \Cref{lem:compare} on $M$, $r$, the reciprocal rules, and $\eps$, with $2D$ in place of $D$ and $256h$ in place of $h$. If it returns a vector $\bar v$, let $\bar\pi=(1-\alpha)tQ\bar v$ and $\bar P=P_0+\sum_j(\bar\pi_j/V_j)\ind{S_j}$.
\end{definition}

\begin{lemma}\label{lem:reciprocal}
The number $x$ in \Cref{def:refinedata} exists and is unique, and the reciprocal rule is a row rule. Let $u_*=(y-X_0)/(ta)$ and $q_*=a(1/X_0-1/y)/t$. Then $M^\top u_*=r$ and $q_*=a\,\Bs^\top(P_*-P_0)/t$, and $\norm{u_*}_1\le4D$, $\norm{q_*}_1\le2D$, and $\sum_ey_e/X_{0,e}\le3D$. For every edge and every $z$,
\begin{equation*}
 t^2Q(u-u_*)\Bigl(w-\frac{q_*}Q\Bigr)=j_0(yl) .
\end{equation*}
\end{lemma}

\begin{proof}
Both $u$ and $w$ increase with $x$, and their sum increases from $-\infty$ to $\infty$ on the positive numbers. So $x$ exists and is unique. Both $u$ and $w$ are zero at $x=X_0$, so they always have the same sign. Hence $\abs u\le\abs z$, and the rule is a row rule.

By \Cref{def:reciprocal}, $1/X_0=\eta-\Bs^\top P_0$ and $1/y=\eta-\Bs^\top P_*$. This gives the formula for $q_*$. The entry of $M^\top u_*$ at $S_j$ is $(\Bs(y-X_0))(S_j)/(tV_j)=r_j$, since $\Bs y=d$.

For the norms, $\abs{y_e/X_{0,e}-1}=\sqrt{j_0(y_e/X_{0,e})}\sqrt{y_e/X_{0,e}}$ by the definition of $j_0$. The graph has at most $D$ edges, so $\sum_e(y_e/X_{0,e}+X_{0,e}/y_e)=J_1(P_0)+\sum_e2\le G+2D\le3D$. Since $X_{0,e}/2<a_e\le X_{0,e}$, the Cauchy--Schwarz inequality gives
\begin{equation*}
 \norm{u_*}_1\le\frac2t\sum_e\Bigl\lvert\frac{y_e}{X_{0,e}}-1\Bigr\rvert\le\frac{2\sqrt{3DG}}t=2\sqrt3\,D\le4D .
\end{equation*}
In the same way, $\norm{q_*}_1\le\frac1t\sum_e\abs{1-X_{0,e}/y_e}\le\sqrt{3DG}/t\le2D$.

Finally, $u-u_*=(x-y)/(ta)$ and $w-q_*/Q=a(1/y-l)/(tQ)$. So the left side of the last formula is $(x-y)(1/y-1/x)=(x-y)^2/(xy)=j_0(y/x)=j_0(yl)$.
\end{proof}

\begin{lemma}\label{lem:refinestep}
In the setting of \Cref{def:refinedata} and with $q_*$ from \Cref{lem:reciprocal}, suppose that the sets $S_j$ satisfy the last claim of \Cref{cor:weights} for every $\chi$. Then there is a vector $\pi_*$ with $M\pi_*=q_*$ and $\norm{\pi_*}_1\le QD$, the algorithm of \Cref{lem:compare} returns a vector $\bar v$, and the prices $\bar P$ satisfy $X(P_0)(\eta-\Bs^\top\bar P)\ge\frac{15}{16}\alpha$ on every edge and $J_1(\bar P)<G/2048$.
\end{lemma}

\begin{proof}
For $\chi=(P_*-P_0)/t$, \Cref{cor:weights} gives a vector which we multiply by $V_j/a(\partial S_j)\le2^{17}$ in every coordinate $j$. By \Cref{lem:reciprocal}, the result is a vector $\pi_*$ with $M\pi_*=q_*$ and $\norm{\pi_*}_1\le2^{17}q\cdot2D\le QD$.

We check the hypotheses of \Cref{lem:compare}. The matrix $M$ has at most $D$ rows and at most $2D$ columns. By \Cref{cor:weights} its rows have at most $L=2\kappa$ nonzero entries. Since $\kappa\le88h$ and $Q=2^{70}\kappa^6$, both $L\le2^{256h}$ and $\eps=2^{-28}/Q\ge2^{-1024h}$ hold. By \Cref{lem:reciprocal}, the pair $(u_*,\pi_*/Q)$ satisfies the norm conditions of a witness. The numbers $J(z)$ are nonnegative, since every row contributes $j_0(yl)/(t^2Q)\ge0$. So it is a witness. By \Cref{lem:compare}(a) the algorithm returns a vector $\bar v$, and there is a row average such that
\begin{equation}\label{eq:refinebounds}
 \sum_e\overline{j_0(y_el_e)}=t^2Q\,\overline J\le t^2Q\cdot128\eps\cdot2D=2\delta G\qquad\text{and}\qquad
 \Bigl\lVert\frac{X_0}aQ(\bar w-M\bar v)\Bigr\rVert_\infty\le128Q\eps=\delta .
\end{equation}

\emph{The new prices.} By \Cref{def:tests}, $\eta-\Bs^\top\bar P=1/X_0-(M\bar\pi)/a$. By \Cref{def:refinedata}, $tQ\bar w/a=1/X_0-\bar l$. Let $\zeta=-(1-\alpha)(X_0/a)Q(\bar w-M\bar v)/\alpha$. Then
\begin{equation}\label{eq:newdenominator}
 \eta-\Bs^\top\bar P=\frac1{X_0}-(1-\alpha)\Bigl(\frac1{X_0}-\bar l\Bigr)+\frac{(1-\alpha)tQ}a(\bar w-M\bar v)=(1-\alpha)\bar l+\alpha\,\frac{1-t\zeta}{X_0} .
\end{equation}
By \eqref{eq:refinebounds}, $\norm\zeta_\infty\le\delta/\alpha=2^{-5}\le1/16$. Since $t\le1$ and $\bar l>0$, this gives $X_0(\eta-\Bs^\top\bar P)\ge\alpha(1-t\zeta)\ge\frac{15}{16}\alpha$.

\emph{The error.} We have $J_1(\bar P)=\sum_ej_0(y_e(\eta-\Bs^\top\bar P)_e)$. Let $\omega=y/X_0$. By \eqref{eq:newdenominator} and convexity of $j_0$,
\begin{equation*}
 J_1(\bar P)\le(1-\alpha)\sum_e\overline{j_0(y_el_e)}+\alpha\sum_ej_0\bigl(\omega_e(1-t\zeta_e)\bigr) .
\end{equation*}
The first sum is at most $2\delta G$ by \eqref{eq:refinebounds}. For the second sum we use, for $\abs s\le1/16$ and $x>0$,
\begin{equation*}
 j_0(x(1-s))=\frac{(x-1-xs)^2}{x(1-s)}\le\frac{16}{15}\cdot\frac{2(x-1)^2+2x^2s^2}x\le3\bigl(j_0(x)+xs^2\bigr) .
\end{equation*}
The sum of $j_0(\omega_e)$ is $J_1(P_0)\le G$, and $\sum_e\omega_e\le3D$ by \Cref{lem:reciprocal}. So the second sum is at most $3(G+3Dt^2/256)\le4G$. In total, $J_1(\bar P)\le(2\delta+4\alpha)G=(2^{-20}+2^{-14})G<G/2048$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:refine}]
If the graph has one vertex, then $\Bs=0$ and $J_1(P_0)=0$, and we return $P_0$. Otherwise we compute $\bar P$ as in \Cref{def:refinedata}. The weights $a$ are powers of two in $[N^{-20},N^{20}]$. So \Cref{cor:weights} applies, and with probability at least $1-N^{-10}$ its last claim holds for every $\chi$. In this case \Cref{lem:refinestep} gives the claimed properties of $\bar P$. It remains to bound the work.

 The rule of an edge asks for the positive root of a quadratic equation, since $u+w=z$ is equivalent to
\begin{equation*}
 x-\frac{a^2}{Qx}=X_0+taz-\frac{a^2}{QX_0} .
\end{equation*}
The coefficients are rational with $h^{O(1)}$ bits and have magnitude $2^{O(h)}$, and $ta\ge2^{-O(h)}$. So $u$ can be computed to the precision required by \Cref{lem:compare}(b) with one square root in $h^{O(1)}$ bit operations. Every vertex and every edge contributes to $O(h)$ entries of $r$. So the entries of $r$ have $O(Dh)$ rational summands in total. A single entry $r_j$ has at most one summand for every vertex and every edge, which is at most $D$. We round each summand to a multiple of $\eps/(1024D)$, which gives every $r_j$ up to an error of $\eps/512$. This spacing is a power of two that is at least $2^{-O(h)}$. By \Cref{lem:reciprocal}, $\norm r_\infty=\norm{M^\top u_*}_\infty\le4D$, so the rounded entries have $O(h)$ bits. Now $\tau=h^{O(1)}$ in \Cref{lem:compare}(b), and $L=O(h)$ and $1/\eps=h^{O(1)}$. With words of $\Theta(h)$ bits, the calculation takes $Dh^{O(1)}$ bit operations. The numbers $1-\alpha$, $t$, $Q$, and $\bar v_j$ are dyadic with $O(h)$ bits, $V_j$ is a power of two with $O(h)$ bits, and every vertex lies in $O(h)$ sets. So $\bar P$ is dyadic with $h^{O(1)}$ bits per entry. If the calculation reports failure, return $P_0$.
\end{proof}

\subsection{Objective gap and tangent error}\label{sec:tangent}

Wice obtains potential refinement from a convex objective $f$ on cut coordinates. He shows that the symmetric error is controlled by the sum of an objective gap and a tangent error with respect to a comparison point $U$~\cite[Theorem~3.1]{Wice2026}, and his stochastic method makes this sum at most $G/64$~\cite[Theorem~4.1]{Wice2026}. We show that the output of our calculation has the same property.

\begin{definition}[Objective in cut coordinates]\label{def:objective}
In the setting of \Cref{def:refinedata} and \Cref{lem:reciprocal}, for a vector $v$ on the tests let $P(v)=P_0+\sum_j(v_j/V_j)\ind{S_j}$ and $p(v)=(X_0/a)Mv$. On the domain $\{v:p(v)<\one\}$ let
\begin{equation*}
 f(v)=-\sum_e\ln(1-p_e(v))-d^\top(P(v)-P_0) .
\end{equation*}
Assume that there is a vector $\pi_*$ with $M\pi_*=q_*$, and fix one. Let $v_*=t\pi_*$, $\sigma=2^{-22}h^{-12}$, and $U=(1-\sigma)v_*$. If $\pi_*$ is the vector of \Cref{lem:refinestep}, then $\norm U_1\le\norm{v_*}_1\le tQD=Q\sqrt{DG}$. For $v$ in the domain let $D_f(U,v)=f(U)-f(v)-\nabla f(v)^\top(U-v)$.
\end{definition}

Here $p_e(v)=X_{0,e}(\Bs^\top(P(v)-P_0))_e$, so $1-p(v)=X_0/X(P(v))$. The domain consists of the vectors for which all denominators are positive. The prices $P(v_*)$ and $P_*$ differ by a constant, so $1-p(v_*)=X_0/y$. The function $f$ is convex, and its minimum is at $v_*$, because the net inflows $\Bs X(P(v_*))$ equal $d$. Wice's objective has an additional penalty term, which is zero together with its derivative wherever $p\le1-\sigma$ holds on every edge~\cite[Section~3.3]{Wice2026}. His $\sigma$ has the same value. The next theorem shows that the penalty is zero at both points that matter.

\begin{theorem}\label{thm:tangent}
In the setting of \Cref{def:objective}, the following holds.
\begin{enumerate}[label=(\alph*)]
\item We have $f(0)-f(v_*)\le G$ and $f(U)-f(v_*)\le\sigma G$.
\item For every $v$ in the domain, $J_1(P(v))\le3\bigl(f(v)-f(v_*)+D_f(U,v)\bigr)$.
\item Suppose the sets $S_j$ satisfy the last claim of \Cref{cor:weights} for every $\chi$. Then the vector $\bar\pi$ of \Cref{def:refinedata} satisfies $f(\bar\pi)-f(v_*)+D_f(U,\bar\pi)\le G/64$, and $p(\bar\pi)\le1-\sigma$ and $p(U)\le1-\sigma$ hold on every edge.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\psi(x)=x-1-\ln x$ for $x>0$. This function is nonnegative.

\emph{Formulas on one edge.} Write $p=p(v)$ and $p_*=p(v_*)$, and let $s=(1-p)/(1-p_*)$. Then $s=y/X(P(v))$, so $J_1(P(v))=\sum_ej_0(s_e)$. Since $d=\Bs y$ and $y=X_0/(1-p_*)$, we have $d^\top(P(v)-P(v_*))=\sum_e(p-p_*)_e/(1-p_*)_e=\sum_e(1-s_e)$. So
\begin{equation}\label{eq:gapformula}
 f(v)-f(v_*)=\sum_e\bigl(-\ln s_e-(1-s_e)\bigr)=\sum_e\psi(s_e) .
\end{equation}
Let $\beta=1+\sigma p_*/(1-p_*)$. Then $1-p(U)=1-(1-\sigma)p_*=(1-p_*)\beta$. The linear part of $f$ does not contribute to $D_f$, and the function $-\ln$ contributes $\ln(1-p)-\ln(1-p(U))+(1-p(U))/(1-p)-1$. So
\begin{equation}\label{eq:tangentformula}
 D_f(U,v)=\sum_e\psi\Bigl(\frac{\beta_e}{s_e}\Bigr) .
\end{equation}
We have $\beta>1-\sigma$, because $p_*/(1-p_*)=1/(1-p_*)-1>-1$.

\emph{Part (a).} At $v=0$ we have $s=y/X_0$. Since $j_0(x)-\psi(x)=1/x-1+\ln x=\psi(1/x)\ge0$, \eqref{eq:gapformula} gives $f(0)-f(v_*)\le J_1(P_0)\le G$. The point $U$ is the convex combination $(1-\sigma)v_*+\sigma\cdot0$. So convexity gives the second bound.

\emph{Part (b).} By \eqref{eq:gapformula} and \eqref{eq:tangentformula} it suffices to show $j_0(s)\le3(\psi(s)+\psi(\beta/s))$ on every edge. Both terms on the right are nonnegative.

If $s\ge1$, then $\psi(s)\ge\frac12j_0(s)$. Both sides are zero at $s=1$, and the derivative $1-1/s$ of the left side is at least the derivative $\frac12(1-1/s)(1+1/s)$ of the right side.

If $\frac12\le s\le1$, we use $-\ln s\ge2(1-s)/(1+s)$. Both sides are zero at $s=1$, and the derivative of their difference is $-(1-s)^2/(s(1+s)^2)\le0$. Then $\psi(s)\ge(1-s)(\frac2{1+s}-1)=\frac{(1-s)^2}{1+s}\ge\frac{(1-s)^2}{3s}=\frac13j_0(s)$, since $1+s\le3s$.

If $s<\frac12$, then $\beta/s\ge1$, and the first case gives $\psi(\beta/s)\ge\frac12j_0(\beta/s)=(\beta-s)^2/(2s\beta)$. For $\beta>s$ the number $(\beta-s)^2/\beta$ increases with $\beta$, so it is at least $(1-\sigma-s)^2/(1-\sigma)\ge(1-s-\sigma)^2\ge(1-2\sigma)^2(1-s)^2$. The last step uses $1-s\ge\frac12$. Since $3(1-2\sigma)^2\ge2$, we get $\psi(\beta/s)\ge(1-s)^2/(3s)=\frac13j_0(s)$.

\emph{Part (c).} Let $v=\bar\pi$, so that $P(v)$ is the vector $\bar P$ of \Cref{def:refinedata}. By \Cref{lem:refinestep}, $1-p=X_0(\eta-\Bs^\top\bar P)\ge\frac{15}{16}\alpha\ge\sigma$. Also $p(U)=(1-\sigma)p_*<1-\sigma$ because $p_*<1$. This is the last claim.

From the definition of $\psi$, on every edge
\begin{equation*}
 \psi(s)+\psi\Bigl(\frac\beta s\Bigr)=s+\frac\beta s-2-\ln\beta=j_0(s)+\psi(\beta)+(\beta-1)\Bigl(\frac1s-1\Bigr) .
\end{equation*}
We sum the three terms over the edges. The first gives $J_1(P(v))\le G/2048$ by \Cref{lem:refinestep}. At $U$ the number $s$ equals $\beta$, so by \eqref{eq:gapformula} the second gives $f(U)-f(v_*)\le\sigma G$. For the third, $\beta-1=\sigma p_*/(1-p_*)$ and $\abs{1/s-1}=\sqrt{j_0(s)}/\sqrt s$. By the Cauchy--Schwarz inequality, its sum is at most
\begin{equation*}
 \sigma\Bigl(\sum_e\frac{p_{*,e}^2}{(1-p_{*,e})^2s_e}\Bigr)^{1/2}J_1(P(v))^{1/2} .
\end{equation*}
The number $p_*$ can have either sign, but $1-p_*=X_0/y$ is positive. We have $p_*^2/((1-p_*)^2s)=p_*^2/((1-p_*)(1-p))\le\sigma^{-1}p_*^2/(1-p_*)$. Moreover, $p_*^2/(1-p_*)=j_0(1-p_*)=j_0(X_0/y)=j_0(y/X_0)$. So the sum in the first factor is at most $J_1(P_0)/\sigma\le G/\sigma$, and the third term is at most $\sqrt{\sigma GJ_1(P(v))}\le\sqrt\sigma\,G$. Altogether the sum is at most $(2^{-11}+\sigma+\sqrt\sigma)G\le G/64$.
\end{proof}

\paragraph{Using other cuts.}
The proofs in this appendix use only the statement of \Cref{cor:weights}. So one can also use the cuts of Wice's Lemma~3.2~\cite{Wice2026}, with his polynomial factor in place of $q$ and with $L=O(h^2)$, if $h$ is large enough that $\eps\ge2^{-1024h}$ and $L\le2^{256h}$ still hold. If $q$ is not a power of two, let $Q$ be the least power of two that is at least $2^{20}q$. The number of columns is $Dh^{O(1)}$, which is at most $L\cdot2D$ since every column is crossed by some edge. The coordinates in his normalization are $v_ja(\partial S_j)/V_j$, which are again dyadic if $v_j$ is. The prices and the objective do not change.

\needspace{10\baselineskip}
\paragraph{AI Use Statement.}
This work resulted from extensive interaction between the authors and OpenAI Astra 6.3, with the authors providing suggestions and critically checking Astra's responses through iterative exchanges. OpenAI Astra 6.3 and Claude Opus 5.6 were also used in writing and revising the manuscript through detailed prompts from the authors, with Gemini Neon assisting in some parts. Lean files formalizing the main theorem are available on GitHub at \url{https://github.com/mahdi-jfri/MinCostFlowRandomizedNearLinear}.

\clearpage
\printbibliography

\end{document}